\documentclass[11pt,a4paper]{article}
\usepackage{authblk}
\usepackage[T1]{fontenc}
\usepackage{lmodern,array,amsmath,amssymb,amsthm,geometry,microtype,enumitem}
\usepackage{xcolor}
\definecolor{navy}{RGB}{20,67,94}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}
\hypersetup{pdftitle={Hypertransitive operators: holomorphic germs, prescribed spectra and inverses}}
\setlist{topsep=4pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{main}{Theorem}

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\alg}{\mathcal A}
\newcommand{\nn}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Hol}{\operatorname{Hol}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\ess}{\mathrm{ess}}
\newcommand{\DD}{\mathcal D}          
\newcommand{\ES}{\mathcal E}          
\newcommand{\GER}{\mathfrak H}        
\newcommand{\EXP}{\mathfrak E}        
\newcommand{\QQ}{\mathcal Q}          
\newcommand{\Id}{\mathcal I}          
\title{Hypertransitive operators: holomorphic germs, prescribed spectra and inverses}
\author{Catalin Badea}
\affil{%
Department of Mathematics and Statistics, University of Reading, United Kingdom,\\
and UMR 8524 -- Laboratoire Paul Painlev\'e, Universit\'e de Lille, France\\
\texttt{c.badea@reading.ac.uk} \quad  \texttt{cbadea@univ-lille.fr}\\
\url{https://www.reading.ac.uk/maths-and-stats/staff/catalin-badea}
}
\date{}

\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
An operator on a Hilbert space is hypertransitive if every non-zero vector
has a dense orbit. We describe the spectra of these operators: they are
exactly the compact connected subsets of the closed unit disc which meet
the unit circle. If the inverse is required to be hypertransitive as well,
the spectra are exactly the non-empty closed connected subsets of the unit
circle. We also construct invertible hypertransitive operators whose
inverses have non-trivial closed invariant subspaces. Their spectrum can be
a closed annulus, or the union of its inner circle and a radial segment
joining the two circles. All these operators are obtained from one
construction with finite matrices. In the quasinilpotent case it gives a
matrix \(Q\) whose entries decay very rapidly away from the main diagonal,
such that the operators in the norm-closed unital algebra generated by
\(Q\) are strong-\(*\) limits of powers of \(h(Q)\), with optimal control
of the norms, for countably many prescribed non-constant holomorphic germs
\(h\) with \(\abs{h(0)}=1\). This cannot hold for all such germs: already
for the polynomials \(h(z)=1+az+bz^2\) the admissible parameters \((a,b)\)
form a set of Hausdorff dimension at most three.
\end{abstract}

\section{Introduction and main results}\label{intro}

The first Hilbert space counterexample to the \emph{invariant subset
problem} was recently constructed by the author, Calderaro, Noor and
Reis~\cite{BCNR}, by adapting the coupled-block construction introduced by
Claude (Anthropic)~\cite{Claude} in its solution to the invariant subspace
problem. Such a counterexample is an operator on a Hilbert space with no
non-trivial closed invariant subset. In~\cite{JKP} the invariant subset
problem is called the hypertransitive operator problem, and we call these
operators \emph{hypertransitive}. Further hypertransitive operators on
Hilbert spaces were constructed in~\cite{Badea3,W,WA}, and operators with
no non-trivial closed invariant subspace in~\cite{Badea,Badea2,BO,BO3}. On
\(\ell^1\) a hypertransitive operator was constructed by
Read~\cite{Read}.

In this paper we continue the study of hypertransitive operators on
Hilbert spaces. We first characterise the possible spectra of
hypertransitive operators on Hilbert space. We show that these are
precisely the compact connected subsets of the closed unit disc that
intersect the unit circle. If we require both the operator and its inverse
to be hypertransitive, the possible spectra are exactly the non-empty
closed connected subsets of the unit circle (Theorem~\ref{mG}).

We also construct invertible hypertransitive operators whose inverses
admit non-trivial closed invariant subspaces. The spectrum of such an
operator can be a closed annulus, or the union of its inner boundary
circle with a radial segment joining the inner and outer boundary circles
(Theorem~\ref{mF}).

All these examples arise from a single construction based on finite
matrices, which develops the coupled-block constructions
of~\cite{Claude,Badea,BO,BCNR} and the constructions of
Walmsley~\cite{W,WA}. In the quasinilpotent case, this construction yields
a matrix \(Q\) whose entries decay very rapidly away from the main
diagonal. We show that, for any prescribed countable family of
non-constant holomorphic germs \(h\) satisfying \(\abs{h(0)}=1\), every
operator in the norm-closed unital algebra generated by \(Q\) can be
approximated in the strong-\(*\) operator topology by powers of \(h(Q)\),
with optimal control of their norms (Theorem~\ref{mD}).

Finally, we establish a limitation on this approximation property: it
cannot hold simultaneously for all such holomorphic germs. Indeed, already
for the quadratic polynomials \(h(z)=1+az+bz^2\), the set of admissible
parameters \((a,b)\) has Hausdorff dimension at most three
(Theorem~\ref{mE}).

We state the theorems in the order in which they are proved, so that the
description of the spectra comes last.

\subsection{Definitions and notation}\label{ss:defs}

All Hilbert spaces in this paper are complex and separable, and inner
products are linear in the first variable. Operators are bounded and
linear. The spectrum and the spectral radius of an operator \(S\) are
denoted by \(\sigma(S)\) and \(r(S)\). We write \(\N=\{1,2,\ldots\}\),
\(\N_0=\{0,1,\ldots\}\), \(\D=\{\zeta\in\C:\abs\zeta<1\}\) and
\(\mathbb T=\{\zeta\in\C:\abs\zeta=1\}\).

The \emph{orbit} of a vector \(x\) under an operator \(S\) is the set
\(\{S^nx:n\ge0\}\). The vector \(x\) is \emph{cyclic} for \(S\) if its
orbit has dense linear span, and \emph{hypercyclic} if the orbit itself
is dense. This paper is about operators for which \emph{all} non-zero
vectors have one of these properties.
\begin{itemize}
\item An operator is \emph{transitive} if every non-zero vector is
cyclic. Equivalently, it has no non-trivial closed invariant subspace.
\item An operator is \emph{hypertransitive} if every non-zero vector is
hypercyclic. Equivalently, it has no non-trivial non-empty closed
invariant subset.
\end{itemize}
Here \(\{0\}\) and the whole space are the trivial ones. The adjoint of a
transitive operator is transitive, since the orthogonal complement of an
invariant subspace is invariant under the adjoint. The orbits of a
hypertransitive operator are unbounded, so its norm is greater than one,
and by a theorem of Jung, Ko and Pearcy its spectral radius is equal to
one~\cite[Theorem~2.1]{JKP}.

\smallskip\noindent\emph{Notation.} The letters \(i,j,k,l,m,n\) and
\(c,d\) denote integers. An orbit is written as \((S^nx)_{n\ge0}\), and
the exponents along which powers of an operator converge are denoted by
\(k_j\). In the construction, \(n\) is the index of the step, \(c\) and
\(c_n\) are the exponents which are chosen there, and \(d\) and
\(\ell_n\) are sizes of matrices. Real exponents are denoted by \(r\),
\(t\) and \(u\).
Polynomials are denoted by \(p\) and \(q\), and holomorphic functions and
germs by \(f\), \(g\) and \(h\). The letter \(\tau\) is reserved for the
finite nilpotent matrices from which the operators are built, and
\(\omega\) for weights. Fraktur letters are used only for the two
countable families \(\GER\) and \(\EXP\) in Theorem~\ref{mD}. Calligraphic
letters denote algebras of operators, sets, and the weighted sums of
Section~\ref{matrix}, for instance \(\alg(S)\) and \(\DD_s\).

\subsection{A quasinilpotent matrix and holomorphic germs}\label{matrix}

The spectrum of a hypertransitive operator can be a single point of the
unit circle. Walmsley~\cite{W} constructed a quasinilpotent operator \(D\)
such that \(\e^D\), its inverse and both adjoints are hypertransitive. Our
first theorem gives quasinilpotent matrices \(Q\) with rapidly decaying
entries such that \(h(Q)\) is hypertransitive for countably many
prescribed functions \(h\), and it describes the limits of the powers of
\(h(Q)\).

For an operator \(S\), let \(\alg(S)\) be the norm-closed unital algebra
it generates. Strong-\(*\) convergence means strong convergence of both
the operators and their adjoints.

We identify operators on \(\ell^2(\N_0)\) with their matrices in the
standard basis \((e_k)_{k\ge0}\). For a finite or infinite matrix \(X\) and
\(k\in\mathbb Z\) let
\begin{equation}\label{sigmak}
 \sigma_k(X)=\sup_{i-j=k}\abs{X_{ij}}
\end{equation}
be the supremum of the moduli of the entries on the \(k\)-th diagonal,
where an empty supremum is zero. Positive \(k\) correspond to the
diagonals below the main diagonal. The \(k\)-th diagonal, acting on its
own, is a weighted shift of norm \(\sigma_k(X)\). By a \emph{weight} we
mean any function \(\omega:\mathbb Z\to[1,\infty)\). We do not impose
any condition on the growth of \(\omega\). For \(s>0\) we put
\begin{equation}\label{Ds}
 \DD_s(X)=\sum_{k\in\mathbb Z}\e^{sk^2}\sigma_k(X),\qquad
 \DD_s^\omega(X)=\sum_{k\in\mathbb Z}\omega(k)\,\e^{sk^2}\sigma_k(X).
\end{equation}
In particular \(\nn X\le\sum_k\sigma_k(X)\le\DD_s(X)\le
\DD_s^\omega(X)\).

A \emph{holomorphic germ at zero} is a function which is holomorphic on
some neighbourhood of zero, considered up to equality near zero. If
\(Q\) is quasinilpotent, then \(h(Q)\) is defined for every such germ
\(h\) by the Taylor series of \(h\), which converges in operator norm by
the spectral radius formula. Moreover \(\sigma(h(Q))=\{h(0)\}\).

For \(m\ge1\) we denote by \(Y^{(m)}=\one_m\otimes Y\) the direct sum
of \(m\) copies of \(Y\), where \(\one_m\) is the identity matrix of
size \(m\).

\begin{main}\label{mD}
Let \(s_0,\eps>0\), let \(\omega\) be a weight, let \(\GER\) be a countable
family of non-constant holomorphic germs at zero with \(\abs{h(0)}=1\)
for \(h\in\GER\), and let \(\EXP\) be a countable family of infinite
subsets of \(\N\). There is a matrix \(Q\), which defines a
quasinilpotent and transitive operator on \(\ell^2(\N_0)\), with the
following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Decay.} \(\DD_{s_0}^\omega(Q)<\eps\), and
\(\DD_s^\omega(Q)<\infty\) for every \(s>0\).
\item \emph{Powers.} Let \(W=h(Q)\) with \(h\in\GER\), let
\(E\in\EXP\) and let \(X\in\alg(Q)\). There is a strictly increasing
sequence \((k_j)\) of elements of \(E\) such that
\begin{gather}
 W^{k_j}\longrightarrow X\ \text{ strongly-\(*\)},\qquad
 \lim_{j\to\infty}\nn{W^{k_j}}=\max\{1,\nn X\},\label{opt}\\
 \lim_{j\to\infty}\nn{Q(W^{k_j}-X)}=0.\label{mult}
\end{gather}
\item \emph{Real powers.} Let \(W=(I+Q)^r=\exp(r\log(I+Q))\) with a real
number \(r\ne0\), and let \(X\in\alg(Q)\). There is a strictly increasing
sequence \((k_j)\) of positive integers with~\eqref{opt}
and~\eqref{mult}.
\end{enumerate}
In both \textup{(ii)} and \textup{(iii)}, the sequence \((k_j)\) can be
chosen so that, in addition,
\begin{equation}\label{simopt}
 \lim_{j\to\infty}\nn{L(W^{k_j})^{(m)}L^{-1}}
 =\max\{1,\nn{LX^{(m)}L^{-1}}\}
\end{equation}
simultaneously for all \(m\ge1\) and all invertible operators \(L\) in
\(M_m(\mathrm C^*(I,Q))\), where \(\mathrm C^*(I,Q)\) is the
\(\mathrm C^*\)-algebra generated by \(I\) and \(Q\).

Consequently the operators \(h(Q)\), \(h\in\GER\), and \((I+Q)^r\),
\(r\in\R\setminus\{0\}\), and all their adjoints are hypertransitive.
More precisely, for \(x\ne0\), \(h\in\GER\) and \(E\in\EXP\) the sets
\(\{h(Q)^kx:k\in E\}\) and \(\{(h(Q)^*)^kx:k\in E\}\) are dense in
\(\ell^2(\N_0)\).
\end{main}

The matrix \(Q\) is chosen after \(s_0\), \(\eps\), \(\omega\), \(\GER\)
and \(\EXP\) have been specified, and the sequence \((k_j)\) may depend
on \(h\), \(E\) and \(X\). We may always adjoin \(\N\) to \(\EXP\).
The last assertions follow from the others. Indeed, let \(x\ne0\).
By~(ii) the closure of \(\{h(Q)^kx:k\in E\}\)
contains the vectors \(p(Q)x\) for all polynomials \(p\), and these are
dense because \(Q\) is transitive. The closure of
\(\{(h(Q)^*)^kx:k\in E\}\) contains the vectors \(p(Q)^*x\), which are
dense because \(Q^*\) is transitive. The same argument applies
to~(iii).

The limit of the norms in~\eqref{opt} is the best possible, even if one
requires only strong convergence. The spectrum of \(W\) is a point of
modulus one, so every power of \(W\) has norm at least one, and
\(\nn X\le\liminf_j\nn{W^{k_j}}\) by strong convergence. Therefore
\begin{equation}\label{lowerbound}
 \liminf_{j\to\infty}\nn{W^{k_j}}\ge\max\{1,\nn X\}.
\end{equation}
For \(X=0\) one obtains powers which tend strongly to zero, together with
their adjoints, while their norms tend to one. Walmsley's proof
in~\cite[Theorem~3.2(c), (3.11)]{W} also gives an upper bound for the
norms of the powers of \(\e^{\pm D}\) which approximate a polynomial
in \(D\) with coefficients in \(\mathbb Q+\ii\mathbb Q\) and
non-zero constant term.

A similarity preserves strong-\(*\) convergence, but in general it changes
the norms. By~\eqref{simopt}, one sequence gives the best possible limit of
the norms simultaneously for all similarities which come from
\(\mathrm C^*(I,Q)\). 

For instance, let \(\GER\) consist of the germs \((1+z^m)^{\pm1}\),
\(m\ge1\). Then all the operators \(I+Q^m\) and their inverses are
hypertransitive for the same matrix \(Q\), and all the powers \(Q^m\) are
transitive. By~(ii), even \(Q\) itself is a strong-\(*\) limit of powers
of \(I+Q^m\). Another possible choice
consists of the germs \(\exp(\pm z^m)\), \(m\ge1\). One can also impose
countably many decay conditions at the same time. Given weights
\(\omega_1,\omega_2,\ldots\), let
\(\omega(k)=\max\{\omega_j(k):1\le j\le\abs k+1\}\). For each \(j\) this
weight dominates \(\omega_j\) except on a finite set, and hence
\(\DD_s^{\omega_j}(Q)<\infty\) for all \(s>0\).

\subsection{How many germs?}

Can one choose a single \(Q\) in Theorem~\ref{mD} which works for
\emph{every} non-constant holomorphic germ \(h\) with \(\abs{h(0)}=1\)?
Already the polynomials \(1+az+bz^2\) give a negative answer.

\begin{main}\label{mE}
Given the data of Theorem~\ref{mD}, one can choose \(Q\) as in that
theorem so that the set of pairs \((a,b)\in\C^2\) for which
\eqref{opt}, \eqref{mult} and~\eqref{simopt} hold with
\(W=I+aQ+bQ^2\), for every \(X\in\alg(Q)\) and every
\(E\in\EXP\cup\{\N\}\) with \(k_j\in E\), is a dense \(G_\delta\)
in \(\C^2\). This set has Hausdorff dimension at most \(3\), and
hence Lebesgue measure zero.

In fact, for \emph{any} injective quasinilpotent operator \(Q\) on a
complex Banach space and any fixed \(x\ne0\), the set of \((a,b)\) for which
some strictly increasing sequence \((k_j)\) satisfies
\[
  (I+aQ+bQ^2)^{k_j}x\longrightarrow x
\]
has Hausdorff dimension at most \(3\).
\end{main}

In Section~\ref{secparams} we also give the corresponding results for
spaces of holomorphic functions and for families with several complex
parameters. The obstruction persists if we prescribe any finite number of
initial Taylor coefficients. 

For invariant subspaces the situation is different. Kmita and
Lizama~\cite[Theorem~B]{KL} constructed a transitive quasinilpotent
operator \(Q\) on a Hilbert space such that \(f(Q)\) and \(Q\) generate the
same norm-closed unital algebra, for every non-constant holomorphic germ
\(f\) at zero. In particular all these operators \(f(Q)\) are transitive. On
\(\ell^1\) a quasinilpotent operator with the latter property was
constructed by Gallardo-Guti\'errez and Read~\cite{GR}. So one operator can
serve all germs as far as invariant subspaces are concerned, but not for
invariant subsets.

\subsection{The inverse of a hypertransitive operator}\label{ss:introinverse}

We call an operator \emph{intransitive} if it is not transitive, that is,
if it has a non-trivial closed invariant subspace. Let \(A\) be an
invertible hypertransitive operator. For the operators \((I+Q)^r\) of
Theorem~\ref{mD} the inverse is hypertransitive as well.
Jung, Ko and Pearcy~\cite[Problem~4.7]{JKP} asked whether this is always
the case. Walmsley~\cite{WA} gave a negative answer. In his
example some non-zero vector is not hypercyclic for \(A^{-1}\), so
\(A^{-1}\) has a non-trivial closed invariant subset. In that example
\(A^{-1}\) is still transitive. Indeed, the operator in the proof
of~\cite[Theorem~1.1]{WA} is \((1-\alpha)I+\alpha T\), where
\(\alpha>0\) and \(\alpha\nn T<1-\alpha\). Its spectrum is contained in
a closed disc missing zero, so the operator and its inverse generate the
same norm-closed unital algebra, as explained below. The following
theorem shows that the inverse can even be intransitive.

We denote by
\(\alg(A,A^{-1},Q)\) the norm-closed unital algebra generated by
\(A,A^{-1}\) and \(Q\).

\begin{main}\label{mF}
Let \(0<\varrho<1\), \(s_0,\eps>0\), and let \(\omega\) be a weight.
Let \(\Sigma\) be a compact connected set such that
\begin{equation}\label{prescribe}
 \varrho\mathbb T\subseteq\Sigma\subseteq
 \{\zeta\in\C:\varrho\le\abs\zeta\le1\},\qquad
 \Sigma\cap\mathbb T\ne\varnothing .
\end{equation}
There is an invertible operator \(A\) on \(\ell^2(\N_0)\) with the
following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Spectrum and norms.}
\(\sigma(A)=\sigma_{\ess}(A)=\Sigma\),
\(\nn A\le1+\eps\) and \(\nn{A^{-1}}=1/\varrho\).
For each \(\lambda\in\Sigma\) there is an orthonormal sequence
\((v_j)\) such that
\[
 \nn{Av_j-\lambda v_j}+\nn{A^*v_j-\overline\lambda v_j}\longrightarrow0 .
\]
\item \emph{Powers.} There is a quasinilpotent and transitive operator
\(Q\) which commutes with \(A\) and satisfies the decay conditions of
Theorem~\ref{mD}(i). For every
\(X\in\alg(A,A^{-1},Q)\) there is a strictly increasing sequence
\((k_j)\) of positive integers such that
\begin{gather*}
 A^{k_j}\longrightarrow X\ \text{ strongly-\(*\)},\qquad
 \lim_{j\to\infty}\nn{A^{k_j}}=\max\{1,\nn X\},\\
 \lim_{j\to\infty}\nn{Q(A^{k_j}-X)}=0 ,
\end{gather*}
and such that every positive integer divides \(k_j\) for all large \(j\).
The same sequence satisfies~\eqref{simopt} with \(W=A\) for all
\(m\ge1\) and all invertible \(L\in M_m(\mathrm C^*(I,A,Q))\).
In particular \(A^k\) and its adjoint are hypertransitive for every
\(k\ge1\).
\item \emph{The inverse.} The operator \(A^{-1}\) is intransitive, and so
are all the powers \(A^{-k}\), \(k\ge1\). The contraction
\(C=\varrho A^{-1}\) satisfies \(C^n\to0\) and \((C^*)^n\to0\) strongly.
\end{enumerate}
\end{main}

Here \(\sigma_{\ess}\) denotes the spectrum modulo the compact
operators. We may take for \(\Sigma\) the whole closed annulus, or
even the set \(\varrho\mathbb T\cup[\varrho,1]\), which has empty
interior. When no condition is imposed on the inverse, the same method
gives a characterisation of the possible spectra
(Theorem~\ref{mG} below). We shall also identify the weak
operator closed algebra generated by the inverse with
\(H^\infty(\D)\), even in the example with empty interior
(Proposition~\ref{inverseH}).

The third problem in Halmos' list~\cite{Halmos} asks whether the inverse
of an invertible intransitive operator is intransitive. For recent
negative answers we refer to~\cite{BO3,Li} and the references therein. The
operator in~\cite[Theorem~I]{BO3} has the same spectrum as the operator
\(A\) above in the annular case, its positive powers are transitive, and
its negative powers are intransitive. In Theorem~\ref{mF} the positive
powers are even hypertransitive.

The conditions in~(i) are natural. The outer radius has to be one,
because every hypertransitive operator on a Hilbert space has spectral
radius one~\cite[Theorem~2.1]{JKP}. If zero belonged to the unbounded
component of \(\C\setminus\sigma(A)\), the same would be true for
\(\sigma(A^{-1})\), since inversion on the Riemann sphere interchanges
zero and infinity. Runge's theorem would then give both
\(A^{-1}\in\alg(A)\) and \(A\in\alg(A^{-1})\). Indeed, in each case
one takes a compact neighbourhood of the spectrum disjoint from a path
from zero to infinity, approximates \(1/z\) there by polynomials and
uses the holomorphic functional calculus. Thus
\(\alg(A)=\alg(A^{-1})\), so the inverse would be transitive.
The spectrum must therefore separate zero from infinity. Finally,
\(1+\eps\) cannot be replaced by \(1\), since every orbit of a
contraction is bounded. Brown, Chevreau and
Pearcy~\cite[Corollary~1.2]{BCP} proved that a contraction on a Hilbert
space whose spectrum contains the unit circle is intransitive. Applied
to \(\varrho A^{-1}\), their result gives the intransitivity in~(iii).

\subsection{The spectrum of a hypertransitive operator}
\label{ss:introspectra}

The construction which proves Theorem~\ref{mF} also shows which sets are
spectra of hypertransitive operators. Jung, Ko and Pearcy proved that a
hypertransitive operator on a Hilbert space has spectral radius
one~\cite[Theorem~2.1]{JKP}, and they asked whether its spectrum is always
contained in the unit circle~\cite[Problem~4.9]{JKP}. This is not the
case, as was observed in~\cite{W,WA}: the spectrum of the operator \(T\)
of~\cite{BCNR} is the closed unit disc. If, on the other hand, \(A\) and
\(A^{-1}\) are both hypertransitive, then \(\sigma(A)\subseteq\mathbb T\)
by the result just quoted, and in the examples of~\cite{W} and of
Theorem~\ref{mD} the spectrum is a single point. The following theorem
describes all the possibilities in both situations.

\begin{main}\label{mG}
Let \(\Sigma\) be a subset of \(\C\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\Sigma\) is the spectrum of a hypertransitive operator on a
separable infinite-dimensional complex Hilbert space if and only if
\(\Sigma\) is a compact connected subset of \(\overline\D\) which meets
\(\mathbb T\).
\item \(\Sigma\) is the spectrum of an invertible operator \(A\) on such a
space for which \(A\) and \(A^{-1}\) are both hypertransitive if and only
if \(\Sigma\) is a non-empty closed connected subset of \(\mathbb T\),
that is, a point, a closed arc or \(\mathbb T\) itself.
\end{enumerate}
More precisely, let \(\Sigma\) be as in~\textup{(a)} or as
in~\textup{(b)}, let \(s_0,\eps>0\), and let \(\omega\) be a weight. There
are an operator \(A\) on \(\ell^2(\N_0)\) with
\[
 \sigma(A)=\sigma_{\ess}(A)=\Sigma,\qquad\nn A\le1+\eps ,
\]
and a quasinilpotent and transitive operator \(Q\) which commutes with
\(A\) and satisfies the decay conditions of Theorem~\ref{mD}(i), with the
following properties. In case~\textup{(b)} the operator \(A\) is
invertible and \(\nn{A^{-1}}\le1+\eps\). Let \(\mathcal B\) be the
norm-closed unital algebra generated by \(A\) and \(Q\) in
case~\textup{(a)}, and by \(A\), \(A^{-1}\) and \(Q\) in
case~\textup{(b)}. For every \(X\in\mathcal B\) there is a strictly
increasing sequence \((k_j)\) of positive integers such that
\[
 A^{k_j}\longrightarrow X\ \text{ strongly-\(*\)},\qquad
 \lim_{j\to\infty}\nn{A^{k_j}}=\max\{1,\nn X\},
\]
and such that every positive integer divides \(k_j\) for all large \(j\).
In case~\textup{(b)} there is also such a sequence with \(A^{-k_j}\) in
place of \(A^{k_j}\). In particular \(A^k\) and its adjoint are
hypertransitive for every \(k\ge1\), and in case~\textup{(b)} for every
non-zero integer \(k\).
\end{main}

For instance, the segment \([0,1]\) and the unit circle are spectra of
hypertransitive operators, and there is an invertible operator \(A\) with
\(\sigma(A)=\mathbb T\) such that \(A\) and \(A^{-1}\) are hypertransitive.
For the operators in~(b) whose spectrum is not a single point, the norms of
the powers are bounded along suitable sequences of exponents, but they
cannot grow regularly. Indeed, by a theorem of Wermer~\cite{Wermer}, an
invertible operator \(A\) whose spectrum contains more than one point has a
non-trivial closed invariant subspace if
\(\sum_{n\in\mathbb Z}\log\nn{A^n}/(1+n^2)<\infty\). So this series
diverges for these operators.

Theorem~\ref{mG}(a) should be compared with the description of the spectra
of the transitive contractions, which is due to
Li~\cite[Theorem~1.1]{Li}: a subset of \(\C\) is the spectrum of a
transitive contraction on a separable infinite-dimensional Hilbert space if
and only if it is a non-empty compact connected subset of \(\overline\D\)
which does not contain \(\mathbb T\). Here the whole circle is excluded by
the theorem of Brown, Chevreau and Pearcy which was quoted in
Section~\ref{ss:introinverse}. For the subsets of \(\mathbb T\), which are
the single points and the proper closed arcs, this description was also
obtained by Kmita and Lizama~\cite[Theorem~D]{KL}. A hypertransitive
operator has unbounded orbits, so it is not a contraction, and by
Theorem~\ref{mG}(a) the spectra of the hypertransitive operators are the
compact connected subsets of \(\overline\D\) which meet \(\mathbb T\). So
the unit circle plays opposite roles in the two descriptions. The spectrum
of a transitive contraction may lie in the open disc, and it never contains
\(\mathbb T\). The spectrum of a hypertransitive operator always meets
\(\mathbb T\), and it may contain \(\mathbb T\). For instance, by
Theorem~\ref{mG}(b), for every \(\eps>0\) there is an invertible operator
\(A\) with
\[
 \sigma(A)=\mathbb T,\qquad\nn A\le1+\eps,\qquad\nn{A^{-1}}\le1+\eps,
\]
such that \(A\) and \(A^{-1}\) are hypertransitive. So the theorem of Brown,
Chevreau and Pearcy does not extend from contractions to operators of norm
at most \(1+\eps\), even if the inverse satisfies the same bound.

If \(a\ne0\), then \(aA+bI\) has the same invariant subspaces as \(A\).
Hence every non-empty compact connected subset \(\Sigma_0\) of \(\C\) is the
spectrum of a transitive operator on a Hilbert space, and conversely the
spectrum of a transitive operator is connected. This follows from the
theorem of Li, because an affine image of \(\Sigma_0\) lies in \(\D\). It also
follows from Theorem~\ref{mG}(a), because \(\Sigma_0=a\Sigma+b\) with
\(a\ne0\), where \(\Sigma\) is a compact connected subset of
\(\overline\D\) which meets \(\mathbb T\).

There is a similar contrast for one-parameter semigroups.
In~\cite[Theorem~E]{KL} there is a contraction semigroup
\((\e^{tG})_{t\ge0}\) with a bounded generator \(G\) whose operators are
transitive for \(0<t<t_0\) and intransitive for \(t\ge t_0\), where
\(t_0\) is the first time at which the spectrum of \(\e^{tG}\) is the
whole unit circle. For the operators of Theorem~\ref{mG}(b) whose spectrum
is a proper closed arc there is no such transition. If \(G\) is the
logarithm of \(A\) given by the holomorphic functional calculus, then
\(\e^{tG}\) is hypertransitive for every real \(t\ne0\), although its
spectrum is the whole unit circle when \(\abs t\) is large
(Corollary~\ref{groups}).

Theorems~\ref{mF} and~\ref{mG} give the following picture for an
invertible hypertransitive operator \(A\) on a Hilbert space with spectrum
\(\Sigma\). The inverse can be hypertransitive only if
\(\Sigma\subseteq\mathbb T\), and every non-empty closed connected subset
of \(\mathbb T\) occurs in this way. If \(\Sigma\) does not separate zero
from infinity, then \(A^{-1}\) is transitive. If \(\Sigma\) separates zero
from infinity, then \(A^{-1}\) can be intransitive, at least when the
component of \(\C\setminus\Sigma\) which contains zero is a disc centred
at zero.

\subsection{Plan of the paper}\label{plan}

Section~\ref{steps} contains the two constructions with finite matrices on
which Theorem~\ref{mD} is based, the separation step and the conversion
step. In Section~\ref{limit} we pass to the limit and prove
Theorem~\ref{mD}. That section also contains complements on similarities,
on essential norms and on exponential weights. Theorem~\ref{mE} is proved
in Section~\ref{secparams}. Section~\ref{inverse} introduces a third
construction, the extension step, and contains the proofs of
Theorems~\ref{mF} and~\ref{mG}, together with a description of the weakly
closed algebra generated by the inverse in Theorem~\ref{mF}.

\section{Two constructions with finite matrices}\label{steps}

In this section and the next we prove Theorem~\ref{mD}. We may and
shall assume that the germs \(1+z\) and \((1+z)^{-1}\) belong to
\(\GER\), and that \(\N\) belongs to \(\EXP\). The weight \(\omega\) is
fixed.

\subsection{Outline of the proof}\label{outline}

The operator \(Q\) is the limit in norm of a sequence of block-diagonal
operators \(\widehat\tau_n\) on \(\ell^2(\N_0)\). Each
\(\widehat\tau_n\) consists of copies of one finite nilpotent matrix
\(\tau_n\), which we call a block, and of zero matrices. The blocks are
constructed by induction, starting with the \(1\times1\) matrix
\(\tau_0=0\), and two kinds of steps alternate.
\begin{itemize}
\item A \emph{separation step} (Lemma~\ref{sep}) replaces a block
\(\tau\) by a block \(S\) which is close to a direct sum of many copies
of \(\tau\). The copies are coupled so weakly that polynomials in \(S\)
can act independently on two distinguished copies, and so that powers of
\(S\) move vectors from one of these copies to the other. The old space
is embedded diagonally into the sum of the two distinguished copies. The
separation steps make every non-zero vector cyclic for \(Q\). This is the
coupled-block mechanism of~\cite{Claude,Badea,BO} in the form used
in~\cite{BCNR}.
\item A \emph{conversion step} (Lemma~\ref{conv}) replaces \(\tau\) by a
block \(S\) which is close to \(\tau\oplus0\), and for which a power of
\(h(S)\) is close to a prescribed polynomial \(q(\tau)\) on the old
space. The idea is the following. One adds to \(\tau\) a small diagonal
matrix, in a basis in which \(\tau\) is triangular, such that the
resulting eigenvalues \(\zeta\) satisfy \(h(\zeta)^c=q(\zeta)\) for a
large integer \(c\). The new matrix is not nilpotent. Therefore one
replaces each eigenvalue \(\zeta\) by a large nilpotent matrix which has
\(\zeta\) as an approximate eigenvalue. The conversion steps produce the
powers in Theorem~\ref{mD}(ii). Here we adapt the constructions of
Walmsley~\cite{W,WA}.
\end{itemize}
To obtain the decay of the entries we have to control the matrices in a
fixed basis. The two steps differ in this respect. In the separation step
the dimension is fixed before the perturbation is made small. In the
conversion step the dimension must remain free to increase after the
exponent \(c\) has been chosen. We therefore construct a band matrix
whose width does not depend on the dimension, and make a further small
perturbation in fixed dimension only at the end.

The following elementary estimates explain why this is sufficient. We
have
\begin{equation}\label{normD}
 \nn X\le\DD_s^\omega(X)\le\DD_{s'}^\omega(X)\qquad(0<s\le s').
\end{equation}
A matrix \(X\) has \emph{bandwidth} at most \(l\) if \(X_{ij}=0\) for
\(\abs{i-j}>l\). In this case
\begin{equation}\label{band}
 \DD_s^\omega(X)\le \Omega_s(l)\,\nn X,\qquad
 \Omega_s(l)=\sum_{\abs k\le l}\omega(k)\e^{sk^2}.
\end{equation}
Only the finiteness of \(\Omega_s(l)\) will be used.

\subsection{Blocks and tests}\label{ss:blocks}

We write \(e_0,\ldots,e_{d-1}\) also for the standard basis of \(\C^d\).
Let \(N_d\) be the nilpotent shift on \(\C^d\), that is,
\(N_de_i=e_{i+1}\) for \(i<d-1\) and \(N_de_{d-1}=0\).

\begin{defn}\label{block}
A \emph{block} of size \(d\ge1\) is a \(d\times d\) matrix \(\tau\) with
\(\nn\tau<1/4\) which is nilpotent of order exactly \(d\), that is,
\(\tau^d=0\) and \(\tau^{d-1}\ne0\). A \emph{test} of the block \(\tau\)
is a matrix \(p(\tau)\) with \(\nn{p(\tau)}\le1\), where \(p\) is a
polynomial which is divisible by \(z^2\). We denote by \(\Id(\tau)\) the
set of all the tests of \(\tau\).
\end{defn}

A \(d\times d\) matrix \(\tau\) is nilpotent of order exactly \(d\) if
and only if \(\tau=C^{-1}N_dC\) for some invertible matrix \(C\). The
\(1\times1\) zero matrix is a block, and its only test is \(0\).

Let \(\tau\) be a block of size \(d\). Since \(I,\tau,\ldots,\tau^{d-1}\)
are linearly independent and \(\tau^d=0\), every test of \(\tau\) has a
unique representation \(p(\tau)\) with
\(p(z)=\sum_{k=2}^{d-1}p_kz^k\). We call \(p\) the \emph{reduced
polynomial} of the test. The reduced polynomials of the tests form a
bounded set in a finite-dimensional space, so the number
\[
 \Lambda(\tau)=\max\Bigl\{1,\ \sup\sum_{k=2}^{d-1}k\abs{p_k}\Bigr\}
\]
is finite, where the supremum is taken over the reduced polynomials of
all the tests of \(\tau\). If \(X\) and \(Y\) are contractions on the
same Hilbert space, then \(\nn{X^k-Y^k}\le k\nn{X-Y}\), and so
\begin{equation}\label{lip}
 \nn{p(X)-p(Y)}\le \Lambda(\tau)\,\nn{X-Y}
\end{equation}
for the reduced polynomial \(p\) of every test of \(\tau\).

\subsection{The separation step}\label{sec:sep}

For a \(d\times d\) matrix \(X\) and an integer \(m\ge1\) we write
\(\diag(X,\ldots,X)\) for the block-diagonal matrix of size \(2md\) with
\(2m\) diagonal blocks equal to \(X\).

\begin{lem}[Separation]\label{sep}
Let \(\tau\) be a block of size \(d\), and let \(s,\delta,\nu>0\). There
are an integer \(m>d+2\), a block \(S\) of size \(2md\) and two
isometries \(V_-,V_+\colon\C^d\to\C^{2md}\) with orthogonal ranges which
have the following properties. Put \(\Psi(X)=\diag(X,\ldots,X)\) for
every \(d\times d\) matrix \(X\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The inclusion \(V\colon\C^d\to\C^{2md}\) onto the first \(d\)
coordinates is equal to \((V_-+V_+)/\sqrt2\).
\item \(\DD_s^\omega\bigl(S-\Psi(\tau)\bigr)<\delta\).
\item \emph{Merging.} For all \(B_-,B_+\in\Id(\tau)\) there is
\(B\in\Id(S)\) with
\(\nn{B-V_-B_-V_-^*-V_+B_+V_+^*}<\nu\).
\item \emph{Reaching.} There is \(\mu>0\) such that for all vectors
\(x,y\in\C^{2md}\) with \(\nn x\le2\), \(\nn y\le2\),
\(\nn{V_-^*x}\ge1/4\) and \(\nn{V_+^*y}\ge1/4\) there is
\(B\in\Id(S)\) with \(\re\ip{Bx}{y}\ge\mu\).
\end{enumerate}
\end{lem}

In~(c) a single test of \(S\) approximates two prescribed tests of
\(\tau\) on the ranges of \(V_-\) and \(V_+\), and is close to zero on
the orthogonal complement. In~(d) the bound \(\mu\) depends on \(S\) but
not on the vectors.

\begin{proof}
We work in \(\C^{2m}\otimes\C^d\), where \(m>d+2\) will be chosen below.
A vector \(x\) in this space is written as
\(x=\sum_{j=0}^{2m-1}e_j\otimes x_{[j]}\) with \(x_{[j]}\in\C^d\). We
call \(x_{[j]}\) the component of \(x\) in the \emph{slot} \(j\). Let
\(\Pi_j\) be the orthogonal projection onto the slot \(j\), and let
\(\Delta=\Pi_m-\Pi_0\).

\smallskip\noindent\emph{Step 1. The matrices.} Write
\(\tau=C^{-1}N_dC\). On \(\C^{2m}\) let \(N=N_{2m}\), and let \(J\) be
the weighted backward shift with \(Je_0=0\) and
\(Je_j=w_je_{j-1}\) for \(1\le j<2m\), where
\[
 w_j=1-\frac jm\quad(1\le j<m),\qquad w_m=0,\qquad
 w_{m+j}=-\Bigl(1-\frac jm\Bigr)\quad(1\le j<m).
\]
Thus \(\nn J\le1\). For parameters \(\alpha>1\) and \(0<\xi<1\) we put
\[
 \widetilde C=I\otimes C,\qquad \Gamma=I+\alpha\,J\otimes N_d,\qquad
 Z=I\otimes N_d+\xi\,N\otimes e_0e_{d-1}^*,
\]
where \(e_0e_{d-1}^*\) is the \(d\times d\) matrix which maps
\(e_{d-1}\) to \(e_0\) and the other basis vectors to \(0\), and
\[
 S=\widetilde C^{-1}\,\Gamma^{-1}Z\,\Gamma\,\widetilde C .
\]
The matrix \(Z\) is a weighted shift along the \emph{chain}
\[
 e_0\otimes e_0,\ \ldots,\ e_0\otimes e_{d-1},\
 e_1\otimes e_0,\ \ldots,\ e_1\otimes e_{d-1},\ \ldots,\
 e_{2m-1}\otimes e_{d-1}.
\]
It maps every vector of the chain to the next one, with the weight \(1\)
inside a slot and the weight \(\xi\) from the end of a slot to the
beginning of the next slot, and it maps the last vector to \(0\). All
the weights are non-zero, so \(Z\) is nilpotent of order exactly
\(2md\), and the same is true for the similar matrix \(S\). Since \(d\)
consecutive steps along the chain contain exactly one step of weight
\(\xi\),
\begin{equation}\label{Zd}
 Z^d=\xi\,N\otimes I .
\end{equation}
The matrix \(J\otimes N_d\) is nilpotent of order at most \(d\), so
\(\Gamma\) is invertible and
\begin{equation}\label{Gammainv}
 \Gamma^{-1}=\sum_{k=0}^{d-1}(-\alpha)^kJ^k\otimes N_d^k,\qquad
 \nn{\Gamma^{-1}}\le d\,\alpha^{d-1},\qquad\nn\Gamma\le1+\alpha .
\end{equation}
The bound for \(\Gamma^{-1}\) does not depend on \(m\).

\smallskip\noindent\emph{Step 2. \(S\) is close to a direct sum of
copies of \(\tau\).} Let \(X=I\otimes\tau\). The matrix \(\Gamma\)
commutes with \(I\otimes N_d\), and
\(\widetilde C^{-1}(I\otimes N_d)\widetilde C=X\). Hence
\(S-X=\xi\,\widetilde C^{-1}\Gamma^{-1}(N\otimes e_0e_{d-1}^*)\Gamma
\widetilde C\), and with \(\kappa=\nn C\nn{C^{-1}}\) we get
\begin{equation}\label{Sx}
 \nn{S-X}\le\xi\,\kappa\,d\,\alpha^{d-1}(1+\alpha).
\end{equation}

\smallskip\noindent\emph{Step 3. A multiple of \(S^d\) separates the
slots \(0\) and \(m\).} By~\eqref{Zd},
\[
 Y:=\frac{S^d}{\alpha\xi}
 =\frac1\alpha\,\widetilde C^{-1}\Gamma^{-1}(N\otimes I)\Gamma
 \widetilde C .
\]
We have
\((N\otimes I)\Gamma-\Gamma(N\otimes I)=\alpha\,(NJ-JN)\otimes N_d\).
With \(w_0=w_{2m}=0\), the matrix \(NJ-JN\) is the diagonal
matrix with the entries \(w_j-w_{j+1}\), \(0\le j<2m\). By
the choice of the weights these are
\[
 -1+\frac1m\ \ (j=0),\qquad \frac1m\ \ (1\le j<m),\qquad
 1-\frac1m\ \ (j=m),\qquad -\frac1m\ \ (m<j<2m).
\]
Let \(\Delta'\) be the diagonal matrix on \(\C^{2m}\) with the entries
\(1\) for \(j<m\) and \(-1\) for \(j\ge m\). Then
\((NJ-JN)\otimes I=\Delta+\frac1m\,\Delta'\otimes I\), and therefore
\[
 \Gamma^{-1}(N\otimes I)\Gamma=N\otimes I
 +\alpha\,\Gamma^{-1}(I\otimes N_d)\Delta
 +\frac\alpha m\,\Gamma^{-1}(\Delta'\otimes N_d).
\]
Moreover \(\Gamma^{-1}(I\otimes N_d)\Delta=(I\otimes N_d)\Delta\). Indeed
\(\Gamma^{-1}\) commutes with \(I\otimes N_d\), and
\(\Gamma^{-1}\Delta=\Delta\) by~\eqref{Gammainv}, because \(Je_0=0\) and
\(Je_m=w_me_{m-1}=0\). Since \(\widetilde C\) commutes with
\(N\otimes I\) and with \(\Delta\), we obtain
\[
 Y=X\Delta+\frac1\alpha\,N\otimes I
 +\frac1m\,\widetilde C^{-1}\Gamma^{-1}(\Delta'\otimes N_d)\widetilde C ,
\]
and consequently
\begin{equation}\label{ySigma}
 \nn{Y-X\Delta}\le\frac1\alpha+\frac{\kappa\,d\,\alpha^{d-1}}m .
\end{equation}
The matrix \(X\Delta\) acts as \(-\tau\) on the slot \(0\), as
\(+\tau\) on the slot \(m\), and as \(0\) on the other slots, as shown in
Figure~\ref{fig:slots}.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(142,25)
\put(0,12){\makebox(20,8)[l]{slot}}
\put(0,2){\makebox(20,8)[l]{\(X\Delta\)}}
\put(22,12){\framebox(14,8){\(0\)}}
\put(36,12){\framebox(14,8){\(1\)}}
\put(50,12){\makebox(14,8){\(\cdots\)}}
\put(64,12){\framebox(14,8){\(m-1\)}}
\put(78,12){\framebox(14,8){\(m\)}}
\put(92,12){\framebox(14,8){\(m+1\)}}
\put(106,12){\makebox(14,8){\(\cdots\)}}
\put(120,12){\framebox(18,8){\(2m-1\)}}
\put(22,2){\makebox(14,8){\(-\tau\)}}
\put(36,2){\makebox(14,8){\(0\)}}
\put(50,2){\makebox(14,8){\(\cdots\)}}
\put(64,2){\makebox(14,8){\(0\)}}
\put(78,2){\makebox(14,8){\(+\tau\)}}
\put(92,2){\makebox(14,8){\(0\)}}
\put(106,2){\makebox(14,8){\(\cdots\)}}
\put(120,2){\makebox(18,8){\(0\)}}
\put(31,22){\vector(1,0){10}}
\put(73,22){\vector(1,0){10}}
\put(87,22){\vector(1,0){10}}
\end{picture}
\caption{The \(2m\) slots of the new block. The arrows show the action of
\(Z^d\), which maps each slot to the next one and the last one to zero.
After the conjugation by \(\Gamma\), the multiple
\(Y=S^d/(\alpha\xi)\) of \(S^d\) is close to \(X\Delta\).}
\label{fig:slots}
\end{figure}

\smallskip\noindent\emph{Step 4. The choice of the parameters and of the
basis.} Let
\[
 \vartheta=\min\Bigl\{\frac18,\ \frac\nu{7\Lambda(\tau)}\Bigr\}.
\]
We first choose \(\alpha>2/\vartheta\), then \(m>d+2\) so large that the
second term in~\eqref{ySigma} is less than \(\vartheta/2\), and finally
\(\xi\) so small that the right-hand side of~\eqref{Sx} is less than
\[
 \vartheta'=\min\Bigl\{\vartheta,\ \frac14-\nn\tau,\
 \frac\delta{\Omega_s(2md)}\Bigr\},
\]
where \(\Omega_s(2md)\) is the constant in~\eqref{band}. Then
\begin{equation}\label{close}
 \nn{Y-X\Delta}<\vartheta,\qquad\nn{S-X}<\vartheta'\le\vartheta ,
\end{equation}
and \(\nn S<\nn X+1/4-\nn\tau=1/4\). So \(S\) is a block.

We now fix an orthonormal basis of \(\C^{2m}\otimes\C^d\). Let
\[
 g_0=\frac{e_0+e_m}{\sqrt2},\qquad g_1=\frac{e_0-e_m}{\sqrt2},
\]
and let \(g_2,\ldots,g_{2m-1}\) be the vectors \(e_j\) with
\(j\notin\{0,m\}\), in increasing order. We identify
\(\C^{2m}\otimes\C^d\) with \(\C^{2md}\) by means of the basis
\(g_k\otimes e_i\), ordered lexicographically with \(k\) first. The
matrix \(S\) in the statement and the quantity \(\DD_s^\omega\) refer to
this basis. Then \(Vv=g_0\otimes v\) for \(v\in\C^d\), and
\(I\otimes X_0=\Psi(X_0)\) for every \(d\times d\) matrix \(X_0\). In
particular \(X=\Psi(\tau)\). We define
\[
 V_-v=e_0\otimes v,\qquad V_+v=e_m\otimes v\qquad(v\in\C^d).
\]
These are isometries whose ranges are the slots \(0\) and \(m\), so the
ranges are orthogonal, and~(a) holds. The matrix \(S-\Psi(\tau)\) has
size \(2md\), so~(b) follows from~\eqref{band} and~\eqref{close}.

\smallskip\noindent\emph{Step 5. Merging.} Let
\(B_-,B_+\in\Id(\tau)\), and write their reduced polynomials as
\(z^2p_-(z)\) and \(z^2p_+(z)\). Let \(Y_0=X\Delta\). Since \(\Delta\)
commutes with \(X\) and \(\Delta^2=\Pi_0+\Pi_m\), we have
\(\frac12(Y_0^2-XY_0)=X^2\Pi_0\) and
\(\frac12(Y_0^2+XY_0)=X^2\Pi_m\). As \(V_-B_-V_-^*\) and
\(V_+B_+V_+^*\) are the matrices \(B_-\) and \(B_+\) placed in the slots
\(0\) and \(m\),
\[
 V_-B_-V_-^*+V_+B_+V_+^*
 =\tfrac12(Y_0^2-XY_0)\,p_-(X)+\tfrac12(Y_0^2+XY_0)\,p_+(X).
\]
We replace \(Y_0\) by \(Y\) and \(X\) by \(S\), and consider
\[
 B_0=\tfrac12(Y^2-SY)\,p_-(S)+\tfrac12(Y^2+SY)\,p_+(S).
\]
Since \(Y\) is a multiple of \(S^d\), this is a polynomial in \(S\) which
is divisible by \(S^{d+1}\), hence by \(S^2\). All the matrices
\(X,Y_0,S,Y\) have norm less than \(1/2\) by~\eqref{close}. Hence
\(\nn{Y^2-Y_0^2}\le\vartheta\) and \(\nn{SY-XY_0}\le\vartheta\). The
coefficients of \(p_\pm\) satisfy
\(\sum_{k\ge0}(k+2)\abs{(p_\pm)_k}\le \Lambda(\tau)\), because \(z^2p_\pm\) is
reduced. Thus \(\nn{p_\pm(S)-p_\pm(X)}\le \Lambda(\tau)\vartheta\) and
\(\nn{p_\pm(S)}\le \Lambda(\tau)\). The two factors
\(\frac12(Y_0^2\pm XY_0)\) have norm at most \(1/4\), and each changes by
at most \(\vartheta\). It follows that \(B_0\) differs from
\(V_-B_-V_-^*+V_+B_+V_+^*\) by at most \(3\Lambda(\tau)\vartheta\). The latter
matrix is an orthogonal direct sum of two contractions and of zero, so
\(\nn{B_0}\le1+3\Lambda(\tau)\vartheta\). The matrix
\(B=B_0/\max\{1,\nn{B_0}\}\) is a test of \(S\), and it differs from
\(V_-B_-V_-^*+V_+B_+V_+^*\) by at most \(6\Lambda(\tau)\vartheta<\nu\).

\smallskip\noindent\emph{Step 6. Reaching.} Let \(\mathcal K\) be the
compact set of all pairs \((x,y)\) as in~(d). We show that for every
\((x,y)\in\mathcal K\) there is an integer \(k\) with \(2\le k<2md\) and
\(\ip{S^kx}{y}\ne0\). Let
\[
 x'=\Gamma\widetilde Cx,\qquad
 y'=\bigl((\Gamma\widetilde C)^{-1}\bigr)^*y,
\]
so that \(\ip{S^kx}{y}=\ip{Z^kx'}{y'}\) for all \(k\). We number the
vectors of the chain from \(0\) to \(2md-1\). The vector
\(e_j\otimes e_i\) has the number \(jd+i\).

The component of \(\widetilde Cx=\Gamma^{-1}x'\) in the slot \(0\) is
\(Cx_{[0]}\), and \(x_{[0]}=V_-^*x\ne0\). By~\eqref{Gammainv} this
component is equal to
\(\sum_{k<d}(-\alpha)^kw_1\cdots w_k\,N_d^kx'_{[k]}\), which
involves only the slots \(0,\ldots,d-1\) of \(x'\). Hence \(x'\) has a
non-zero coordinate along the chain with a number less than \(d^2\). Let
\(i_0\) be the smallest number of a non-zero coordinate of \(x'\).

Next, \(\Gamma(e_m\otimes v)=e_m\otimes v\) for \(v\in\C^d\), because
\(Je_m=0\). Hence
\[
 \ip{e_m\otimes v}{y}=\ip{\Gamma\widetilde C(e_m\otimes v)}{y'}
 =\ip{Cv}{y'_{[m]}}\qquad(v\in\C^d),
\]
that is, \(C^*y'_{[m]}=y_{[m]}=V_+^*y\ne0\). So \(y'\) has a non-zero
coordinate with a number at least \(md\). Let \(j_0\) be the largest
number of a non-zero coordinate of \(y'\), and let \(k=j_0-i_0\). Then
\(k\ge md-d^2+1\ge2\), because \(m>d+2\).

The matrix \(Z^k\) maps the vector number \(i\) of the chain to a
non-zero multiple of the vector number \(i+k\), or to \(0\) if
\(i+k\ge2md\). In the expansion of \(\ip{Z^kx'}{y'}\) along the chain, a
non-zero term requires \(i\ge i_0\) and \(i+k\le j_0\), that is,
\(i=i_0\). Thus \(\ip{Z^kx'}{y'}\) consists of a single non-zero term.

The function \((x,y)\mapsto\max_{2\le k<2md}\abs{\ip{S^kx}{y}}\) is
continuous and positive on \(\mathcal K\). Let \(\mu>0\) be its minimum.
For \((x,y)\in\mathcal K\) we choose \(k\) with
\(\abs{\ip{S^kx}{y}}\ge\mu\) and a number \(\zeta\) of modulus one with
\(\zeta\ip{S^kx}{y}\ge\mu\). Then \(B=\zeta S^k\) is a test of \(S\),
because \(k\ge2\) and \(\nn S\le1\), and \(\re\ip{Bx}{y}\ge\mu\).
\end{proof}

\subsection{The conversion step}\label{sec:conv}

We first record a Lipschitz estimate for the holomorphic functional
calculus. The germs in \(\GER\) may be defined only in very small discs.

\begin{lem}\label{local}
Let \(\tau\) be a nilpotent matrix, and let \(f\) be holomorphic near
zero. There are \(\rho>0\) and \(M>0\), depending only on \(\tau\) and
\(f\), with the following property. If \(Y\) is a finite or countable
orthogonal direct sum of copies of \(\tau\) and of zero matrices, and if
\(\nn{X-Y}<\rho\) and \(\nn{X'-Y}<\rho\), then \(f(X)\) and \(f(X')\) are
defined and
\begin{equation}\label{Lambda}
 \nn{f(X)-f(X')}\le M\,\nn{X-X'}.
\end{equation}
\end{lem}
\begin{proof}
Let \(d\) be the size of \(\tau\), and take \(r>0\) such that \(f\) is
holomorphic near \(\{\abs z\le r\}\). For \(\abs z\ge r\) the finite
expansion of the resolvent gives
\[
 \nn{(zI-Y)^{-1}}\le\varkappa:=\sum_{k=0}^{d-1}r^{-k-1}\nn{\tau^k}.
\]
With \(\rho=1/(2\varkappa)\) the Neumann series bounds the resolvents of
\(X\) and \(X'\) by \(2\varkappa\) for \(\abs z\ge r\). The resolvent
identity and the Cauchy integral on \(\abs z=r\) give~\eqref{Lambda}
with \(M=1+4r\varkappa^2\max_{\abs z=r}\abs{f(z)}\).
\end{proof}

The number \(\rho\) in this proof depends only on \(\tau\) and \(r\). So
it can be chosen independently of \(c\) if the lemma is applied to the
powers \(f=h^c\) of one germ \(h\).

\begin{lem}[Conversion]\label{conv}
Let \(\tau\) be a block of size \(d\), let \(q\) be a polynomial with
\(q(0)\ne0\), and let \(h\) be a non-constant holomorphic germ at zero
with \(\abs{h(0)}=1\). Let \(s,\delta,\nu,\eta>0\), and put
\(q_*=\max\{1,\abs{q(0)}\}\). There is \(c_*\) such that for every
integer \(c\ge c_*\) there are an integer \(K\ge2\) and a block \(S\) of
size \(dK\) with the following properties. For every \(d\times d\) matrix
\(X\) let \(\Psi(X)=\diag(X,0)\) be the matrix of size \(dK\) with \(X\)
in the upper left corner and zeros elsewhere.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\DD_s^\omega\bigl(S-\Psi(\tau)\bigr)<\delta\).
\item There is a matrix \(Y\) of size \(d(K-1)\) with
\(\nn Y\le q_*+\eta\) and
\[
 \bigl\|h(S)^c-\diag\bigl(q(\tau),Y\bigr)\bigr\|<\eta .
\]
\item For every \(B\in\Id(\tau)\) there is \(B'\in\Id(S)\) with
\(\nn{B'-\Psi(B)}<\nu\).
\end{enumerate}
\end{lem}

By~(b), the actions of \(h(S)^c\) and of its adjoint on the old space are
within \(\eta\) of \(q(\tau)\) and \(q(\tau)^*\), respectively. The bound
on the complementary space involves only the constant term of \(q\).

\begin{proof}
\smallskip\noindent\emph{Step 1. Interpolation at \(d\) points.} On a
neighbourhood of a sufficiently small closed disc
\(\{\abs z\le r_0\}\) we have
\[
 h(z)=h(0)\,\e^{f(z)},\qquad f(z)=z^mg(z),\qquad q(z)=\e^{\phi(z)},
\]
where \(f,g,\phi\) are holomorphic, \(m\ge1\), and \(g\) has no zeros
there. Indeed, we take the logarithm of \(h/h(0)\) vanishing at zero and
use that \(h\) is not constant. For \(c\in\N\) choose
\(\theta_c\in[-\pi,\pi]\) with \(\e^{\ii\theta_c}=h(0)^{-c}\). Choose
\(R_0>0\) so large that
\[
 R_0^m\min_{\abs z\le r_0}\abs{g(z)}
 >\max_{\abs z\le r_0}\abs{\phi(z)}+\pi+2\pi d ,
\]
and put \(\eps_c=R_0c^{-1/m}\). For all \(c\ge c_1\) we have
\(\eps_c<r_0/2\). For each \(j=1,\ldots,d\) the equation
\[
 cf(z)=\phi(z)+\ii\theta_c+2\pi\ii j
\]
has \(m\) solutions, counted with multiplicity, in \(\abs z<\eps_c\), by
Rouch\'e's theorem on \(\abs z=\eps_c\). Choose one of them,
\(\zeta_j\). The numbers \(\zeta_1,\ldots,\zeta_d\) are distinct, and
\begin{equation}\label{zetas}
 \abs{\zeta_j}\le\eps_c,\qquad h(\zeta_j)^c=q(\zeta_j).
\end{equation}

\smallskip\noindent\emph{Step 2. A diagonalisable perturbation of
\(\tau\).} Let \(U_0\) be a unitary matrix such that
\(U_0^*\tau U_0\) is strictly upper triangular, and let
\[
 S_0=\tau+U_0\,\diag(\zeta_1,\ldots,\zeta_d)\,U_0^* .
\]
Then \(U_0^*S_0U_0\) is upper triangular with the distinct diagonal
entries \(\zeta_j\). Hence there is an invertible matrix \(C\) with
\[
 S_0=C\,\diag(\zeta_1,\ldots,\zeta_d)\,C^{-1},
\]
and we normalise \(C\) by a scalar so that \(\nn C=1\).
By~\eqref{zetas},
\begin{equation}\label{S0}
 \nn{S_0-\tau}\le\eps_c,\qquad h(S_0)^c=q(S_0).
\end{equation}
We will replace each \(\zeta_j\) by a nilpotent matrix which has
\(\zeta_j\) as an approximate eigenvalue.

\smallskip\noindent\emph{Step 3. An auxiliary polynomial.} We claim that
for every \(\kappa>0\) there is a polynomial
\(\varpi(z)=\sum_{k=1}^l\varpi_kz^k\) with
\begin{equation}\label{rho}
 \varpi_k\ge0,\qquad\sum_{k=1}^l\varpi_k=1,\qquad
 \dist\bigl(\varpi(z),[0,1]\bigr)<\kappa\quad(\abs z\le1).
\end{equation}
Indeed, for \(0<r<1\) consider the function
\(\log\frac1{1-rz}\big/\log\frac1{1-r}\). Its Taylor coefficients are
non-negative, and it has the values \(0\) and \(1\) at \(z=0\) and
\(z=1\). For \(\abs z\le1\) the number \(1-rz\) has positive real part
and modulus between \(1-r\) and \(2\), so \(\log\frac1{1-rz}\) has real
part between \(-\log2\) and \(\log\frac1{1-r}\) and imaginary part of
modulus less than \(\pi/2\). Hence the values of our function on the
closed unit disc have distance less than \(\kappa/2\) from \([0,1]\) if
\(r\) is close to \(1\). We take for \(\varpi\) a partial sum of its
Taylor series of sufficiently high degree, divided by the sum of the
coefficients.

Let \(\varpi\) be such a polynomial, let \(\abs z\le1\), write
\(\beta=\varpi(z)\), and choose \(v\in[0,1]\) with
\(\abs{\beta-v}<\kappa\). We have \(\abs\beta\le1\) and
\(\abs{\beta^m-v^m}\le m\kappa\). Since
\(c\abs{\zeta_j}^m\le R_0^m\), it follows for \(c\ge c_1\) that
\[
 c\,\abs{f(\zeta_j\beta)-v^mf(\zeta_j)}
 \le R_0^m\bigl(m\kappa\max\abs g+2\eps_c\max\abs{g'}\bigr)
 \le R_1(\kappa+\eps_c),
\]
where the maxima are taken over \(\abs z\le r_0\), and \(R_1\) does not
depend on \(c\) and \(\varpi\). Taking real parts and using
\(c\re f(\zeta_j)=\log\abs{q(\zeta_j)}\) we obtain
\begin{equation}\label{hbound0}
 \bigl|h(\zeta_j\varpi(z))^c\bigr|\le
 \max\{1,\abs{q(\zeta_j)}\}\,\e^{R_1(\kappa+\eps_c)}\qquad(\abs z\le1).
\end{equation}
Choose \(\kappa>0\) with \(q_*\e^{R_1\kappa}<q_*+\eta/8\), and then
choose \(\varpi\) as in~\eqref{rho}. Its degree \(l\) is now fixed.
Since \(q(\zeta_j)\to q(0)\) as \(c\to\infty\), uniformly in \(j\), there
is \(c_2\ge c_1\) such that for \(c\ge c_2\)
\begin{equation}\label{hbound}
 \sup_{\abs z\le1}\bigl|h(\zeta_j\varpi(z))^c\bigr|\le q_*+\frac\eta8
 \qquad(1\le j\le d).
\end{equation}

\smallskip\noindent\emph{Step 4. The choice of \(c\).} Let
\(l'=(2l+1)d\), and let \(\Omega_s(l')\) be the constant in~\eqref{band}.
Let \(\rho\) be the radius of Lemma~\ref{local} for \(\tau\) and the
functions \(h^c\), chosen independently of \(c\). By~\eqref{S0} there is
\(c_*\ge c_2\) such that for every \(c\ge c_*\)
\begin{equation}\label{choicec}
 \nn{q(S_0)-q(\tau)}<\frac\eta8,\qquad
 2\eps_c<\min\Bigl\{\rho,\ \frac\delta{2\Omega_s(l')},\
 \frac\nu{4\Lambda(\tau)},\ \frac12\Bigl(\frac14-\nn\tau\Bigr)\Bigr\}.
\end{equation}
We now fix any such \(c\). The constant \(M\) of Lemma~\ref{local} for
\(\tau\) and \(h^c\) may depend on \(c\).

\smallskip\noindent\emph{Step 5. Nilpotent models of the eigenvalues.}
Let \(K>l+2\) be an integer, which will be chosen large. On \(\C^K\) let
\[
 Z_j=\zeta_j\,\varpi(N_K)\quad(1\le j\le d),\qquad
 u_0=K^{-1/2}\sum_{i=0}^{K-1}e_i .
\]
We need three facts.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \(Z_j\) is nilpotent, and
\(\nn{Z_j}\le\abs{\zeta_j}\le\eps_c\).
\item \(\nn{h(Z_j)^c}\le q_*+\eta/8\). Indeed, \(N_K\) is the compression
of the unilateral shift on \(H^2(\D)\) to the space of the polynomials of
degree less than \(K\), which is invariant under the adjoint of the
shift. Hence \(\nn{f(N_K)}\le\sup_{\abs z\le1}\abs{f(z)}\) for every
function \(f\) which is holomorphic near the closed unit disc. We apply
this to \(f(z)=h(\zeta_j\varpi(z))^c\) and use~\eqref{hbound}.
\item \(\nn{Z_ju_0-\zeta_ju_0}\) and
\(\nn{Z_j^*u_0-\overline{\zeta_j}u_0}\) are at most
\(\eps_c\sqrt{l/K}\). Indeed
\(\nn{N_K^ku_0-u_0}=\nn{(N_K^*)^ku_0-u_0}=\sqrt{k/K}\) for
\(k\le K\), and \(\sum_k\varpi_k=1\).
\end{enumerate}
Let \(Z_j'\) be the compression of \(Z_j\) to the orthogonal complement
of \(u_0\). By~(3), with respect to the decomposition
\(\C^K=\C u_0\oplus u_0^\perp\),
\begin{equation}\label{model}
 \bigl\|Z_j-\diag(\zeta_j,Z_j')\bigr\|\le2\eps_c\sqrt{\frac lK} .
\end{equation}
Both matrices in~\eqref{model} have norm at most \(\eps_c<\rho\). By~(2)
and~\eqref{Lambda} with \(Y=0\), we have
\(\nn{h(Z_j')^c}\le q_*+\eta/4\) if \(K\) is large enough.

\smallskip\noindent\emph{Step 6. A nilpotent matrix close to
\(\diag(S_0,\ast)\), and a basis in which it is banded.} We extend
\(u_0\) to an orthonormal basis \(u_0,u_1,\ldots,u_{K-1}\) of \(\C^K\), which
is obtained by the Gram--Schmidt process from the first \(K\) vectors of
the list
\[
 u_0,\ e_0,\ e_{K-1},\ e_1,\ e_{K-2},\ e_2,\ \ldots,
\]
which are linearly independent. We claim that the matrix of \(N_K\) in
the basis \((u_k)\) has bandwidth at most \(2\). For \(1\le k<K\) let
\(\mathcal V_k\) be the span of \(u_0,\ldots,u_{k-1}\), that is, the span
of \(u_0\) and of the first \(k-1\) coordinate vectors of the list, and
let \(\mathcal V_k=\C^K\) for \(k\ge K\). Let \(\Theta\) be the cyclic
permutation \(e_i\mapsto e_{i+1}\), \(e_{K-1}\mapsto e_0\). Both
\(\Theta\) and \(\Theta^*\) fix \(u_0\). For \(1\le k\le K-2\) the
coordinate vectors used in the definition of \(\mathcal V_k\) form two
lists \(e_0,\ldots,e_{i-1}\) and \(e_{K-i'},\ldots,e_{K-1}\) with
\(i+i'=k-1\), where a list may be empty. The next two coordinate vectors
are \(e_i\) and \(e_{K-i'-1}\), in some order. Hence
\(\Theta\mathcal V_k\) and \(\Theta^*\mathcal V_k\) are contained in
\(\mathcal V_{k+2}\). For \(k\ge K-1\) this is trivial. Thus \(\Theta\)
has bandwidth at most \(2\). Moreover \(N_K=\Theta-e_0e_{K-1}^*\), and
\(e_0,e_{K-1}\in\mathcal V_3\). This proves the claim. Consequently the
matrix of \(Z_j=\zeta_j\varpi(N_K)\) in the basis \((u_k)\) has
bandwidth at most \(2l\).

Now consider the direct sum of \(d\) copies of \(\C^K\), with the bases
\((u^{(j)}_k)_k\), \(1\le j\le d\). We order the union of these bases as
\[
 u^{(1)}_0,\ldots,u^{(d)}_0,\ u^{(1)}_1,\ldots,u^{(d)}_1,\ u^{(1)}_2,\
 \ldots
\]
and identify the direct sum with \(\C^{dK}\) by means of this ordered
basis. The first \(d\) vectors are the \(d\) copies of \(u_0\). They
span the subspace \(\C^d\) of \(\C^{dK}\). Let
\(Z_\oplus=\bigoplus_jZ_j\), and let \(Z'\) be the compression of
\(Z_\oplus\) to the last \(d(K-1)\) coordinates. It is unitarily
equivalent to \(\bigoplus_jZ_j'\). By~\eqref{model},
\(Z_\oplus\) is close to
\(\diag\bigl(\diag(\zeta_1,\ldots,\zeta_d),Z'\bigr)\). Let
\[
 S_1=(C\oplus I)\,Z_\oplus\,(C^{-1}\oplus I),
\]
where \(C\) acts on the first \(d\) coordinates. The matrix \(S_1\) is
nilpotent. Since \(\nn C=1\), we have \(\nn{C^{-1}}\ge1\), and conjugation
of~\eqref{model} gives
\begin{equation}\label{S1}
 \bigl\|S_1-\diag(S_0,Z')\bigr\|\le\nn{C^{-1}}\,
 2\eps_c\sqrt{\frac lK} .
\end{equation}
The right-hand side tends to zero as \(K\to\infty\), because \(c\) and
\(C\) are fixed.

We estimate the bandwidth of \(S_1\). In our basis an entry of
\(Z_\oplus\) can be non-zero only if its row and its column belong to the
same copy and their positions in this copy differ by at most \(2l\). In
our ordering their numbers then differ by at most \(2ld\). The
multiplication by \(C\oplus I\) mixes only the first \(d\) rows, and the
multiplication by \(C^{-1}\oplus I\) only the first \(d\) columns. Hence
\(S_1\) has bandwidth at most \(2ld+d-1<l'\), and so has
\(S_1-\Psi(\tau)\). This bound does not depend on \(K\).

We have \(\nn{\diag(S_0,Z')-\Psi(\tau)}\le\eps_c\) by~\eqref{S0}
and~(1). By~\eqref{S1} we can choose \(K\) so large that
\begin{equation}\label{S1bounds}
 \nn{S_1-\Psi(\tau)}<2\eps_c,\qquad
 \bigl\|h(S_1)^c-\diag\bigl(q(\tau),h(Z')^c\bigr)\bigr\|<\frac\eta2,
 \qquad\nn{h(Z')^c}\le q_*+\frac\eta4 .
\end{equation}
For the second inequality we use~\eqref{Lambda} with \(Y=\Psi(\tau)\),
since both matrices in~\eqref{S1} are within \(2\eps_c<\rho\) of
\(\Psi(\tau)\), the identity
\(h(\diag(S_0,Z'))^c=\diag(q(S_0),h(Z')^c)\), which follows
from~\eqref{S0}, and the first inequality in~\eqref{choicec}. By the
band estimate~\eqref{band} and by~\eqref{choicec},
\[
 \DD_s^\omega\bigl(S_1-\Psi(\tau)\bigr)\le \Omega_s(l')\,2\eps_c
 <\frac\delta2 .
\]

\smallskip\noindent\emph{Step 7. A block.} The nilpotent matrix \(S_1\)
need not be a block, because \(S_1^{dK-1}\) may vanish. Let \(U_1\) be a
unitary matrix such that \(U_1^*S_1U_1\) is strictly upper triangular. If
we replace the zero entries on the first superdiagonal of this matrix by
small non-zero numbers and return to the original basis, we obtain
nilpotent matrices of order exactly \(dK\) which are arbitrarily close to
\(S_1\). The size \(dK\) is now fixed, so all norms on matrices of this
size are equivalent. By~\eqref{choicec} and~\eqref{S1bounds} we can
therefore choose such a matrix \(S\) with
\[
 \DD_s^\omega(S-S_1)<\frac\delta2,\qquad\nn S<\frac14,\qquad
 \nn{S-\Psi(\tau)}<\frac\nu{2\Lambda(\tau)},\qquad
 \nn{h(S)^c-h(S_1)^c}<\frac\eta2 .
\]
Then \(S\) is a block, (a) holds, and~(b) holds with \(Y=h(Z')^c\).
For~(c) let \(p\) be the reduced polynomial of \(B\in\Id(\tau)\). Since
\(p(0)=0\) we have \(p(\Psi(\tau))=\Psi(B)\), and
\(\nn{p(S)-\Psi(B)}<\nu/2\) by~\eqref{lip}. The matrix
\(B'=p(S)/\max\{1,\nn{p(S)}\}\) is a test of \(S\) with
\(\nn{B'-\Psi(B)}<\nu\).
\end{proof}

\section{The matrix with Gaussian decay}\label{limit}

In this section we construct \(Q\) and prove Theorem~\ref{mD}.

\subsection{The inductive construction}\label{ss:induction}

Let \(s_0,\eps,\omega,\GER,\EXP\) be as in Theorem~\ref{mD}, with the
additions to \(\GER\) and \(\EXP\) made at the beginning of
Section~\ref{steps}. Let \(\QQ\) be the countable set of the polynomials
with coefficients in \(\mathbb Q+\ii\mathbb Q\) and non-zero constant
term. Fix a sequence \((h_n,q_n,E_n)\), indexed by the odd positive
integers, in which every triple in \(\GER\times\QQ\times\EXP\) occurs
infinitely often.

We construct blocks \(\tau_n\), \(n\ge0\), whose sizes we denote by
\(\ell_n\). We start with the \(1\times1\) matrix \(\tau_0=0\). Suppose
that \(\tau_0,\ldots,\tau_n\) have been constructed. The tolerances for
the next step are
\begin{align*}
 \nu_n&=2^{-n-4}\min\bigl(\{1\}\cup\{\mu_i:\ i<n,\ i\text{ even}\}
 \bigr),\\
 \vartheta_n&=\min\Bigl\{\frac{2^{-n}}{\Lambda(\tau_n)},\
 \frac{\e^{-\ell_n^2}}{\ell_n},\ \frac{\rho_{n-1}}{2},\
 \frac{2^{-n+1}}{1+M_{n-1}}\Bigr\},\\
 \delta_n&=2^{-n-4}\min\{1,\eps,\vartheta_0,\ldots,\vartheta_n\}.
\end{align*}
The numbers \(\mu_i\), \(\rho_{n-1}\) and \(M_{n-1}\) come from earlier
steps, as explained below. The last two terms in the definition of
\(\vartheta_n\) are present only for even \(n\ge2\).
\begin{itemize}
\item If \(n\) is \emph{even}, we apply Lemma~\ref{sep} to the block
\(\tau_n\) with \(s=s_0+n\), \(\delta=\delta_n\) and \(\nu=\nu_n\). We
obtain a block \(\tau_{n+1}=S\), two isometries \(V_{n,-},V_{n,+}\), the
map \(\Psi_n=\Psi\) and a number \(\mu_n=\mu>0\).
\item If \(n\) is \emph{odd}, we apply Lemma~\ref{conv} to the block
\(\tau_n\) with \(q=q_n\), \(h=h_n\), \(s=s_0+n\), \(\delta=\delta_n\),
\(\nu=\nu_n\) and \(\eta=2^{-n}\). We choose the exponent \(c_n\in E_n\)
with \(c_n\ge c_*\) and, if \(n\ge3\), with \(c_n>c_{n-2}\). This is
possible because \(E_n\) is infinite. We obtain a block
\(\tau_{n+1}=S\), a matrix \(Y_n=Y\) and the map \(\Psi_n=\Psi\). After
this step we take for \(\rho_n\) and \(M_n\) the numbers \(\rho\) and
\(M\) of Lemma~\ref{local} for the new block \(\tau_{n+1}\) and the
function \(h_n^{\,c_n}\).
\end{itemize}
Let \(V_n\colon\C^{\ell_n}\to\C^{\ell_{n+1}}\) be the inclusion onto the
first \(\ell_n\) coordinates. In both cases
\begin{equation}\label{step}
 \DD_{s_0+n}^\omega\bigl(\tau_{n+1}-\Psi_n(\tau_n)\bigr)<\delta_n,\qquad
 \Psi_n(X)V_n=V_nX ,
\end{equation}
and \(\Psi_n(X)\) is a block-diagonal matrix whose diagonal blocks are
copies of \(X\) and zero matrices of the same size, the first one being
\(X\). The numbers
\[
 \Delta_n=\sum_{j\ge n}\delta_j
\]
satisfy \(\Delta_n\le\vartheta_n\), because
\(\delta_j\le2^{-j-4}\vartheta_n\) for \(j\ge n\). Clearly
\(\ell_n\to\infty\).

\subsection{Repeated blocks}\label{ss:repeated}

We identify \(\C^{\ell_n}\) with the span of
\(e_0,\ldots,e_{\ell_n-1}\) in \(\ell^2(\N_0)\), and we denote by
\(I_n\) the orthogonal projection onto this subspace. Let \(X\) be an
\(\ell_n\times\ell_n\) matrix. For \(N\ge n\) the matrix
\(\Psi_{N-1}\circ\cdots\circ\Psi_n(X)\) of size \(\ell_N\) is
block-diagonal with diagonal blocks of size \(\ell_n\) equal to \(X\) or
to \(0\), and the matrix for \(N+1\) contains the matrix for \(N\) in its
upper left corner. Hence there is a unique bounded operator
\(\widehat X\) on \(\ell^2(\N_0)\) whose compression to
\(\C^{\ell_N}\) is \(\Psi_{N-1}\circ\cdots\circ\Psi_n(X)\) for every
\(N\ge n\). It is an orthogonal direct sum of copies of \(X\) and of zero
operators, acting on consecutive groups of \(\ell_n\) coordinates, and
the first summand is \(X\). The approximation of the limit operator by
such operators with repeated blocks is taken from Walmsley~\cite{W}. We
shall use the following properties of the map \(X\mapsto\widehat X\).
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item\label{E1} It is linear, multiplicative and compatible with
adjoints, and \(\nn{\widehat X}=\nn X\).
\item\label{E2} \(\widehat{\Psi_n(X)}=\widehat X\), and
\(\DD_s^\omega(\widehat X)=\DD_s^\omega(X)\) for every \(s>0\).
\item\label{E3} \(I_n\) commutes with \(\widehat X\), and
\(\widehat Xx=Xx\) for \(x\in\C^{\ell_n}\).
\item\label{E4} For a function \(f\) which is holomorphic near
\(\sigma(X)\cup\{0\}\), \(f(\widehat X)\) is the orthogonal direct sum of
copies of \(f(X)\) and of the operators \(f(0)I\). In particular
\(p(\widehat X)=\widehat{p(X)}\) for every polynomial \(p\) with
\(p(0)=0\).
\end{enumerate}
In~\ref{E2}, the entries of \(\widehat X\) are those of \(X\), repeated
along the diagonal without changing the difference between the row and
the column. Property~\ref{E4} follows by taking resolvents block by
block. The map \(X\mapsto\widehat X\) does not preserve the identity in
general.

By~\eqref{step}, \ref{E1} and~\ref{E2},
\begin{equation}\label{hatstep}
 \DD_{s_0+n}^\omega\bigl(\widehat\tau_{n+1}-\widehat\tau_n\bigr)<\delta_n
 \qquad(n\ge0).
\end{equation}
By~\eqref{normD} the sequence \((\widehat\tau_n)\) converges in norm. We
define
\begin{equation}\label{Qdef}
 Q=\lim_{n\to\infty}\widehat\tau_n,\qquad\text{so that}\quad
 \nn{Q-\widehat\tau_n}\le\Delta_n\quad(n\ge0).
\end{equation}
Since \(\tau_0=0\), we have \(\nn Q\le\Delta_0\le1/8\).

\subsection{Decay and quasinilpotence}\label{ss:decay}

By~\eqref{hatstep}, by \(\tau_0=0\) and by~\eqref{normD},
\[
 \DD_{s_0}^\omega(Q)\le\sum_{n\ge0}\delta_n\le\frac\eps8<\eps.
\]
Indeed, each matrix entry converges, so the supremum on each diagonal is
lower semicontinuous, and Fatou's lemma applies to the sum over the
diagonals. For any \(s>0\), choose \(n_0\) with \(s_0+n_0\ge s\). The same
argument, starting at \(n_0\) and using~\ref{E2}, gives
\[
 \DD_s^\omega(Q)\le\DD_s^\omega(\tau_{n_0})+\sum_{n\ge n_0}\delta_n
 <\infty ,
\]
because \(\tau_{n_0}\) is a finite matrix. This proves
Theorem~\ref{mD}(i).

By~\ref{E1} we have \(\widehat\tau_n^{\,\ell_n}=0\), and \(Q\) and
\(\widehat\tau_n\) are contractions. So
\[
 \nn{Q^{\ell_n}}=\nn{Q^{\ell_n}-\widehat\tau_n^{\,\ell_n}}
 \le\ell_n\,\Delta_n\le\ell_n\,\vartheta_n\le\e^{-\ell_n^2}.
\]
Hence \(\nn{Q^{\ell_n}}^{1/\ell_n}\le\e^{-\ell_n}\to0\), and \(Q\) is
quasinilpotent.

\subsection{Transitivity}\label{ss:transitive}

We show that every non-zero vector is cyclic for \(Q\). The proof will be
used again in Section~\ref{inverse}, for a construction with three kinds of
steps. For this reason we do not refer to the parity of \(n\). We only use
that infinitely many steps are separation steps, and that all the other steps
have the following property: \(\Psi_n(X)=\diag(X,0)\), and for every
\(B\in\Id(\tau_n)\) there is a test of \(\tau_{n+1}\) within \(\nu_n\)
of \(\Psi_n(B)\). For the conversion steps this is Lemma~\ref{conv}(c).

It is sufficient
to find, for any two unit vectors \(x,y\in\ell^2(\N_0)\), a polynomial
\(p\) with
\begin{equation}\label{nonzero}
 \ip{p(Q)x}{y}\ne0 .
\end{equation}
The proof uses the averaging argument of~\cite{BCNR}; see
also~\cite{W,WA}. Fix \(x\) and \(y\), and choose an integer \(i\)
such that step \(i\) is a separation step and
\[
 \nn{x-I_ix}<\frac1{16},\qquad\nn{y-I_iy}<\frac1{16}.
\]
Let \(x_0=I_ix\) and \(y_0=I_iy\), considered as vectors of
\(\C^{\ell_{i+1}}\). Since step \(i\) is a separation step,
\(V_i=(V_{i,-}+V_{i,+})/\sqrt2\) by Lemma~\ref{sep}(a). Hence
\begin{equation}\label{heads}
 \nn{V_{i,-}^*x_0}=\frac{\nn{I_ix}}{\sqrt2}\ge\frac{15}{16\sqrt2}
 >\frac12,\qquad\nn{V_{i,+}^*y_0}>\frac12 .
\end{equation}

\smallskip\noindent\emph{Copies of \(\C^{\ell_{i+1}}\) in
\(\C^{\ell_N}\).} Let \(N>i+1\). A \emph{path} is a sequence
\(\gamma=(\gamma_j)_{i<j<N}\) with \(\gamma_j\in\{-,+\}\) if step
\(j\) is a separation step and \(\gamma_j=0\) otherwise. In the second
case we put \(V_{j,0}=V_j\). For a path \(\gamma\) let
\[
 V_\gamma=V_{N-1,\gamma_{N-1}}\cdots V_{i+1,\gamma_{i+1}}\colon
 \C^{\ell_{i+1}}\to\C^{\ell_N}.
\]
These maps are isometries, and their ranges are mutually orthogonal.
Indeed, if \(\gamma\ne\gamma'\) and \(j\) is the largest index with
\(\gamma_j\ne\gamma'_j\), then \(V_{j,-}\) and \(V_{j,+}\) have
orthogonal ranges, and the later factors are the same isometries for
\(\gamma\) and \(\gamma'\). Let \(2^k\) be the number of paths, where
\(k\) is the number of separation steps \(j\) with \(i<j<N\). Since
\(V_j=(V_{j,-}+V_{j,+})/\sqrt2\) for these \(j\), the inclusion of
\(\C^{\ell_{i+1}}\) into \(\C^{\ell_N}\) is
\begin{equation}\label{average}
 V_{N-1}\cdots V_{i+1}=2^{-k/2}\sum_\gamma V_\gamma .
\end{equation}

\smallskip\noindent\emph{Most copies see \(x_0\) and \(y_0\).} For a path
\(\gamma\) let
\[
 x_\gamma=2^{k/2}V_\gamma^*I_Nx,\qquad y_\gamma=2^{k/2}V_\gamma^*I_Ny .
\]
In \(\C^{\ell_N}\) the vector \(x_0\) is equal to
\(2^{-k/2}\sum_\gamma V_\gamma x_0\) by~\eqref{average}, and so
\(x_\gamma-x_0=2^{k/2}V_\gamma^*(I_Nx-x_0)\). The ranges of the
isometries \(V_\gamma\) are mutually orthogonal, hence
\[
 2^{-k}\sum_\gamma\nn{x_\gamma-x_0}^2\le\nn{I_Nx-I_ix}^2<\frac1{256},
\]
and the same holds for \(y\). By Chebyshev's inequality, at most
\(2^k/16\) paths satisfy \(\nn{x_\gamma-x_0}>1/4\), and at most
\(2^k/16\) paths satisfy \(\nn{y_\gamma-y_0}>1/4\). We call the other
paths \emph{good}. There are at least \(\frac78\,2^k\) of them. For a
good path \(\gamma\) we have \(\nn{x_\gamma}\le2\),
\(\nn{y_\gamma}\le2\) and, by~\eqref{heads},
\(\nn{V_{i,-}^*x_\gamma}\ge\frac14\) and
\(\nn{V_{i,+}^*y_\gamma}\ge\frac14\). By Lemma~\ref{sep}(d), applied at
step \(i\), there is a test \(B_\gamma\in\Id(\tau_{i+1})\) with
\[
 \re\ip{B_\gamma x_\gamma}{y_\gamma}\ge\mu_i .
\]
For the paths which are not good we put \(B_\gamma=0\). Let
\(B_*=\sum_\gamma V_\gamma B_\gamma V_\gamma^*\). Then
\begin{equation}\label{Bstar}
 \re\ip{B_*I_Nx}{I_Ny}=2^{-k}\sum_\gamma
 \re\ip{B_\gamma x_\gamma}{y_\gamma}\ge\frac78\,\mu_i .
\end{equation}

\smallskip\noindent\emph{\(B_*\) is almost a test of \(\tau_N\).} We
claim that there is \(B_N\in\Id(\tau_N)\) with
\begin{equation}\label{transfer}
 \nn{B_N-B_*}\le\sum_{j=i+1}^{N-1}\nu_j\le\frac{\mu_i}{16} .
\end{equation}
The second inequality holds because \(\nu_j\le2^{-j-4}\mu_i\) for
\(j>i\). For the first one we go up level by level. Let \(i<l\le N\). We
split every path into its part \(\alpha=(\gamma_j)_{i<j<l}\) below \(l\)
and its part \(\gamma''=(\gamma_j)_{l\le j<N}\) from \(l\) on, and we
write \(\gamma=(\alpha,\gamma'')\). For a fixed \(\gamma''\) let
\[
 A_{\gamma''}=\sum_\alpha V_\alpha B_{(\alpha,\gamma'')}V_\alpha^*,
 \qquad V_\alpha=V_{l-1,\gamma_{l-1}}\cdots V_{i+1,\gamma_{i+1}}\colon
 \C^{\ell_{i+1}}\to\C^{\ell_l}.
\]
We show by induction on \(l\) that for every \(\gamma''\) there is a test
\(B_{\gamma''}\in\Id(\tau_l)\) with
\begin{equation}\label{induct}
 \nn{B_{\gamma''}-A_{\gamma''}}\le\sum_{i<j<l}\nu_j .
\end{equation}
For \(l=i+1\) the part \(\alpha\) is empty, and we can take
\(B_{\gamma''}=A_{\gamma''}=B_\gamma\). Suppose that the assertion holds
for \(l\), and let \(\gamma'''=(\gamma_j)_{l<j<N}\).

If step \(l\) is a separation step, then
\[
 A_{\gamma'''}=V_{l,-}A_{(-,\gamma''')}V_{l,-}^*
 +V_{l,+}A_{(+,\gamma''')}V_{l,+}^* .
\]
By Lemma~\ref{sep}(c) there is a test of \(\tau_{l+1}\) within
\(\nu_l\) of
\(V_{l,-}B_{(-,\gamma''')}V_{l,-}^*+V_{l,+}B_{(+,\gamma''')}V_{l,+}^*\).
The two summands act on orthogonal subspaces. So the norm of the
difference between this matrix and \(A_{\gamma'''}\) is the maximum, and
not the sum, of the two previous errors, and the induction hypothesis
gives~\eqref{induct} for \(l+1\). If step \(l\) is not a separation
step, then \(A_{\gamma'''}=\Psi_l(A_{(0,\gamma''')})\), and there is
a test of \(\tau_{l+1}\) within \(\nu_l\) of
\(\Psi_l(B_{(0,\gamma''')})\). This completes the induction. For
\(l=N\) the part \(\gamma''\) is empty and \(A_{\gamma''}=B_*\), and we
obtain~\eqref{transfer}.

\smallskip\noindent\emph{Conclusion.} Let \(p_N\) be the reduced
polynomial of \(B_N\). By~\eqref{Bstar} and~\eqref{transfer},
\[
 \re\ip{p_N(\tau_N)I_Nx}{I_Ny}\ge\frac{13}{16}\,\mu_i .
\]
By~\ref{E4} and~\ref{E3}, the operator
\(p_N(\widehat\tau_N)=\widehat{B_N}\) is a contraction which commutes
with \(I_N\) and coincides with \(B_N\) on \(\C^{\ell_N}\). Hence
\[
 \re\ip{p_N(\widehat\tau_N)x}{y}\ge\frac{13}{16}\,\mu_i
 -\nn{x-I_Nx}\,\nn{y-I_Ny}.
\]
By~\eqref{lip} and~\eqref{Qdef}, and since
\(\Delta_N\le\vartheta_N\le2^{-N}/\Lambda(\tau_N)\),
\[
 \nn{p_N(Q)-p_N(\widehat\tau_N)}\le \Lambda(\tau_N)\,\nn{Q-\widehat\tau_N}
 \le2^{-N}.
\]
The number \(i\) was fixed before \(N\), and \(\mu_i\) does not depend on
\(N\). So \(\re\ip{p_N(Q)x}{y}>0\) for all large \(N\), and this
proves~\eqref{nonzero}. Thus \(Q\) is transitive, and so is \(Q^*\).

\subsection{Approximation by powers}\label{sec:powers}

We first prove~\eqref{mult} for polynomials \(X=q(Q)\). The
multiplication by \(Q\) has the following effect. In a conversion step
the old block acts as zero on the complementary space, and this removes
the matrix \(Y\) of Lemma~\ref{conv}(b) from the error.

\begin{lem}\label{rational}
Fix \((h,q,E)\in\GER\times\QQ\times\EXP\), and let \(n\) run through the
odd integers for which \((h_n,q_n,E_n)=(h,q,E)\). Then
\begin{align}
 \nn{h(Q)^{c_n}}&\le\max\{1,\nn{q(\tau_n)}\}+3\cdot2^{-n},
       \label{upper}\\
 \nn{Q(h(Q)^{c_n}-q(Q))}&\longrightarrow0,\qquad
 \nn{q(\tau_n)}\longrightarrow\nn{q(Q)}. \label{strongmult}
\end{align}
\end{lem}

\begin{proof}
Since \(\nn{Q-\widehat\tau_{n+1}}\le\Delta_{n+1}\le\vartheta_{n+1}
\le\rho_n/2\), Lemma~\ref{local} with \(Y=\widehat\tau_{n+1}\) gives
\begin{equation}\label{conv1}
 \nn{h(Q)^{c_n}-h(\widehat\tau_{n+1})^{c_n}}\le M_n\,\Delta_{n+1}
 \le M_n\,\vartheta_{n+1}\le2^{-n}.
\end{equation}
By~\ref{E4}, the operator \(h(\widehat\tau_{n+1})^{c_n}\) is an
orthogonal direct sum of copies of \(h(\tau_{n+1})^{c_n}\) and of scalar
operators \(h(0)^{c_n}I\) of norm one. By Lemma~\ref{conv}(b), with
respect to the decomposition
\(\C^{\ell_{n+1}}=\C^{\ell_n}\oplus\C^{\ell_{n+1}-\ell_n}\),
\begin{equation}\label{conv2}
 \bigl\|h(\tau_{n+1})^{c_n}-\diag\bigl(q(\tau_n),Y_n\bigr)\bigr\|
 <2^{-n},\qquad\nn{Y_n}\le\max\{1,\abs{q(0)}\}+2^{-n}.
\end{equation}
Since \(q(0)\) is an eigenvalue of \(q(\tau_n)\), we have
\(\abs{q(0)}\le\nn{q(\tau_n)}\). This proves~\eqref{upper}. For the same
reason \(\nn{q(\tau_n)}=\nn{q(\widehat\tau_n)}\) by~\ref{E4}, and this
tends to \(\nn{q(Q)}\). In particular the powers in~\eqref{upper} are
uniformly bounded.

Now \(\widehat\tau_n=\widehat{\Psi_n(\tau_n)}\) by~\ref{E2}, and
\(\Psi_n(\tau_n)=\diag(\tau_n,0)\) since \(n\) is odd. We have
\[
 \diag(\tau_n,0)\,\diag\bigl(q(\tau_n),Y_n\bigr)
 =\diag(\tau_n,0)\,q\bigl(\diag(\tau_n,0)\bigr),
\]
and \(Y_n\) no longer appears on the right. On the zero summands of the
extension from level \(n+1\) the operator \(\widehat\tau_n\) vanishes.
Consequently~\eqref{conv2} gives
\[
 \bigl\|\widehat\tau_n
  \bigl(h(\widehat\tau_{n+1})^{c_n}-q(\widehat\tau_n)\bigr)\bigr\|
 \le 2^{-n}\nn{\tau_n}.
\]
By~\eqref{conv1} we can replace \(h(\widehat\tau_{n+1})^{c_n}\) by
\(h(Q)^{c_n}\) at the cost of at most \(2^{-n}\nn{\tau_n}\). Since the
powers \(h(Q)^{c_n}\) are uniformly bounded, and since
\(\widehat\tau_n\to Q\) and \(q(\widehat\tau_n)\to q(Q)\) in norm, we
obtain the first part of~\eqref{strongmult}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mD}\textup{(ii)}]
Let \(h\in\GER\), \(E\in\EXP\), \(X\in\alg(Q)\) and \(W=h(Q)\). Choose
\(p_j\in\QQ\) with \(\nn{p_j(Q)-X}\to0\). This is possible by first
approximating \(X\) by polynomials in \(Q\) and then approximating their
coefficients, allowing an arbitrarily small non-zero constant term. By
Lemma~\ref{rational}, applied to \((h,p_j,E)\) for \(j=1,2,\ldots\), we
can choose odd integers \(n_1<n_2<\cdots\) such that
\((h_{n_j},q_{n_j},E_{n_j})=(h,p_j,E)\) and such that the exponents
\(k_j=c_{n_j}\in E\) satisfy
\[
 \nn{Q(W^{k_j}-p_j(Q))}<\frac1j,\qquad
 \nn{W^{k_j}}\le\max\{1,\nn{p_j(Q)}\}+\frac1j .
\]
The integers \(k_j\) increase strictly. This proves~\eqref{mult}, and
\(\limsup_j\nn{W^{k_j}}\le\max\{1,\nn X\}\).

The ranges of \(Q\) and \(Q^*\) are dense, since their closures are
non-zero invariant subspaces of the transitive operators \(Q\) and
\(Q^*\). By~\eqref{mult} and commutativity \(\nn{(W^{k_j}-X)Q}\to0\) and
\(\nn{((W^{k_j})^*-X^*)Q^*}\to0\). Thus the powers and their adjoints
converge strongly on dense subspaces, and hence everywhere by uniform
boundedness. Together with~\eqref{lowerbound} this proves~\eqref{opt}.
\end{proof}

\subsection{The algebra generated by the matrix}\label{sec:algebra}

For the proof of Theorem~\ref{mD}(iii) we need some information about the
algebra \(\alg(Q)\). By spectral mapping \(\abs{p(0)}\le\nn{p(Q)}\) for
every polynomial \(p\). So the map \(p(Q)\mapsto p(0)\) extends to a
character \(\chi\) of \(\alg(Q)\). Let \(\alg_0(Q)\) be the kernel of
\(\chi\). In this subsection and the next one closures are taken in the
operator norm. We have
\[
 \alg_0(Q)=\overline{Q\alg(Q)},
\]
as one sees by subtracting the constant terms from approximating
polynomials. If a sequence \((k_j)\) satisfies~\eqref{opt}
and~\eqref{mult}, then
\begin{equation}\label{ideal}
 \nn{B(W^{k_j}-X)}\longrightarrow0\qquad(B\in\alg_0(Q)),
\end{equation}
first for \(B\in Q\alg(Q)\) by commutativity, and then by density and the
uniform bound for the powers.

\begin{prop}\label{genalg}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\alg(h(Q))=\alg(Q)\) for every \(h\in\GER\). In particular, if
\(1+z^m\) belongs to \(\GER\), then \(\alg(Q^m)=\alg(Q)\).
\item There are contractions \(U_1,U_2,\ldots\) in \(Q\alg(Q)\) such that
\(\nn{BU_j-B}\to0\) for every \(B\in\alg_0(Q)\).
\end{enumerate}
\end{prop}

\begin{proof}
We apply Theorem~\ref{mD}(ii) with \(h(z)=1+z\) and \(X=0\). This gives
powers \(Y_j=(I+Q)^{k_j}\) with \(\nn{Y_j}\to1\) and
\(\nn{QY_j}\to0\).

(a) Since \(I-Y_j\in Q\alg(Q)\) and \(Q(I-Y_j)\to Q\), we have
\(Q\in\overline{Q^2\alg(Q)}\). By multiplication and induction
\(\overline{Q^m\alg(Q)}=\alg_0(Q)\) for every \(m\ge1\).

Let \(h\in\GER\), and write \(h(z)-h(0)=z^mg(z)\) with \(g(0)\ne0\). Then
\(g(Q)\) is invertible in \(\alg(Q)\), with the inverse \((1/g)(Q)\). So
\(B=h(Q)-h(0)I\) satisfies \(\overline{B\alg(Q)}=\alg_0(Q)\). For
\(X\in\alg(Q)\), \eqref{ideal} with \(W=h(Q)\) shows that \(BX\) is a
norm limit of operators \(Bh(Q)^{k_j}\in\alg(h(Q))\). Thus
\(\alg(h(Q))\) contains \(\alg_0(Q)\) and the identity, and it is equal
to \(\alg(Q)\). For \(h(z)=1+z^m\) we have
\(\alg(h(Q))=\alg(Q^m)\).

(b) For \(0<b<1\) put
\[
 \phi_b(z)=\frac{1+b}{2}\cdot\frac{1-z}{1-bz}
          =\frac12\Bigl(1+\frac{b-z}{1-bz}\Bigr).
\]
The spectrum of \(Y_j\) is \(\{1\}\). So \(I-bY_j\) is invertible in
\(\alg(Q)\), and \(\phi_b(Y_j)\in Q\alg(Q)\) because of the factor
\(I-Y_j\). We claim that \(\limsup_j\nn{\phi_b(Y_j)}\le1\) for fixed
\(b\). The operators \(X_j=Y_j/\nn{Y_j}\) are contractions, and
\((bI-X_j)(I-bX_j)^{-1}\) is a contraction by the identity
\[
 (I-bX_j)^*(I-bX_j)-(bI-X_j)^*(bI-X_j)
      =(1-b^2)(I-X_j^*X_j)\ge0 .
\]
Hence \(\nn{\phi_b(X_j)}\le1\). Moreover \(\nn{X_j-Y_j}\to0\), and the
inverses of \(I-bY_j\) are uniformly bounded for all large \(j\) by the
Neumann series. Thus \(\nn{\phi_b(Y_j)-\phi_b(X_j)}\to0\), and the claim
follows.

Since \(\nn{QY_j}\to0\), we have \(Q\phi_b(Y_j)\to\frac{1+b}2Q\) in norm
as \(j\to\infty\). We let \(b\) tend to \(1\), choose \(j\) sufficiently
large for each \(b\), and divide by the maximum of one and the norm. This
gives contractions \(U_j\in Q\alg(Q)\) with \(\nn{QU_j-Q}\to0\). By
commutativity and density \(\nn{BU_j-B}\to0\) for every
\(B\in\alg_0(Q)\).
\end{proof}

\subsection{Real powers}\label{sec:real}

We prove Theorem~\ref{mD}(iii). Let \(r\ne0\) be real, and put
\(t=\abs r\). Let \(S=I+Q\) if \(r>0\) and \(S=(I+Q)^{-1}\) if \(r<0\).
Then \(W=(I+Q)^r=S^t\), where the real powers of \(S\) are defined by
the logarithm of \(I+Q\) with value zero at \(1\). By~\eqref{mult}
the closure of the set \(\{QS^n:n\in\N\}\) contains \(Q\alg(Q)\), so this
set is dense in \(\alg_0(Q)\). Thus \(Q\) is a hypercyclic vector for the
norm-continuous semigroup \(B\mapsto BS^u\), \(u\ge0\), on the separable
Banach space \(\alg_0(Q)\). By the theorem of Conejero, M\"uller and
Peris~\cite[Theorem~2.3]{CMP} the same vector is hypercyclic for the
single operator \(B\mapsto BS^t\). Hence
\begin{equation}\label{time}
 \overline{\{QS^{tm}:m\in\N\}}=\alg_0(Q).
\end{equation}
This gives approximation in norm after multiplication by \(Q\). We still
need the optimal bound for the powers themselves.

\smallskip\noindent\emph{Step 1: \(X=QX_1\) with \(X_1\in\alg(Q)\).}
By part~(ii) of the theorem there are integers \(c'_1<c'_2<\cdots\) such
that~\eqref{opt} and~\eqref{mult} hold for the powers
\(S^{c'_j}\) and for \(X\). Write \(c'_j=tk'_j+\alpha_j\) with
\(k'_j\in\N_0\) and \(0\le\alpha_j<t\). Passing to a subsequence we may
assume that \(\alpha_j\to\alpha\in[0,t]\). Since \(\alg_0(Q)\) has no
isolated points, every tail of the orbit in~\eqref{time} is dense. We can
therefore choose integers \(m_1<m_2<\cdots\) such that
\(QS^{tm_l}\to QS^\alpha\) in norm. Put \(u_l=tm_l-\alpha\). Then
\[
 \nn{Q(S^{u_l}-I)}\to0,\qquad
 \nn{X(S^{u_l}-I)}\le\nn{X_1}\,\nn{Q(S^{u_l}-I)}\to0 .
\]
For each fixed \(l\) we have \(S^{u_l}-I\in\alg_0(Q)\), and we claim that
\[
 \lim_{j\to\infty}
 \bigl\|S^{t(k'_j+m_l)}-S^{c'_j}-X(S^{u_l}-I)\bigr\|=0 .
\]
Indeed \(S^{t(k'_j+m_l)}=S^{c'_j}S^{u_l}S^{\alpha-\alpha_j}\). The last
factor tends to \(I\) in norm while the powers \(S^{c'_j}\) stay bounded,
and \((S^{c'_j}-X)(S^{u_l}-I)\to0\) by~\eqref{ideal}. If \(j=j(l)\)
increases sufficiently fast, then the powers
\[
 W^{k'_{j(l)}+m_l}=S^{t(k'_{j(l)}+m_l)}
\]
differ from \(S^{c'_{j(l)}}\) by a sequence which tends to zero in norm.
So~\eqref{opt} and~\eqref{mult} hold for these powers of \(W\).

\smallskip\noindent\emph{Step 2: the general case.} Let
\(X\in\alg(Q)\), and let \(X_j=XU_j\) with the contractions \(U_j\) of
Proposition~\ref{genalg}(b). Then \(X_j\in Q\alg(Q)\),
\(\nn{X_j}\le\nn X\) and \(\nn{Q(X_j-X)}\to0\). By Step~1 there are
integers \(k_1<k_2<\cdots\) with
\[
 \nn{Q(W^{k_j}-X_j)}<\frac1j,\qquad
 \nn{W^{k_j}}\le\max\{1,\nn X\}+\frac1j .
\]
This gives~\eqref{mult}. As in the proof of part~(ii), the dense ranges
of \(Q\) and \(Q^*\) give strong-\(*\) convergence, and~\eqref{opt}
follows from~\eqref{lowerbound}.

\medskip
The same proof applies to \(S=h(Q)\) for every \(h\in\GER\) with
\(h(0)=1\) and to all \(t>0\), if the real powers are defined by the
logarithm of \(h\) vanishing at zero. For negative powers one includes
\(1/h\) in \(\GER\). The change of exponents in Step~1 need not
preserve a given set \(E\). In Proposition~\ref{lacunary} we show
that the conclusion for all real powers fails in general if the
exponents have to belong to a prescribed infinite set.

\subsection{Optimal norms under similarity}\label{secgraph}

It remains to prove~\eqref{simopt}. For \(m\ge1\) and an invertible
operator \(L\) on the direct sum of \(m\) copies of the space of \(Y\),
we write
\[
 \nn Y_L=\nn{LY^{(m)}L^{-1}}.
\]
We use the same notation for finite matrices.

\begin{proof}[Proof of~\eqref{simopt}]
The lower bound follows as in~\eqref{lowerbound}, since similarity
and finite direct sums of identical copies preserve the spectrum and
strong convergence. For the upper bound fix \(m\ge1\) and take first
\(L=p(Q,Q^*)\), where \(p\) is an \(m\times m\) matrix of polynomials
in two non-commuting variables. Fix \((h,q,E)\) and let \(n\) be as in
Lemma~\ref{rational}. Put
\[
 L_n=p(\widehat\tau_n,\widehat\tau_n^{\,*}),\qquad
 B_n=p(\tau_n,\tau_n^*).
\]
By~\eqref{Qdef}, \(L_n\to L\) in norm, so for all large \(n\) the
operators \(L_n\) are invertible and \(L_n^{-1}\to L^{-1}\).
On each copy of \(\tau_{n+1}\) in \(\widehat\tau_{n+1}\) we have
\(\widehat\tau_n=\diag(\tau_n,0)\) by~\ref{E2}. Grouping the \(m\)
copies of each summand together gives
\(L_n=\diag(B_n,p(0,0)\otimes I)\) there. On the zero summands
\(L_n=p(0,0)\otimes I\). In particular \(B_n\) and the \(m\times m\)
matrix \(p(0,0)\) are invertible.

After taking \(m\) copies in~\eqref{conv2}, conjugation by \(L_n\)
takes \(q(\tau_n)^{(m)}\) to \(B_nq(\tau_n)^{(m)}B_n^{-1}\) and
leaves \(Y_n^{(m)}\) unchanged, since this operator commutes with
\(p(0,0)\otimes I\). By spectral mapping
\(\abs{q(0)}\le\nn{q(\tau_n)}_{B_n}\), so
\eqref{conv1} and~\eqref{conv2} give
\[
 \nn{h(Q)^{c_n}}_{L_n}
 \le\max\{1,\nn{q(\tau_n)}_{B_n}\}+O(2^{-n}).
\]
Here the factors \(\nn{L_n}\,\nn{L_n^{-1}}\) are bounded. By~\ref{E4}
and the same spectral bound,
\(\nn{q(\tau_n)}_{B_n}=\nn{q(\widehat\tau_n)}_{L_n}\to\nn{q(Q)}_L\).
Moreover the powers \(h(Q)^{c_n}\) are bounded by~\eqref{upper}, so
replacing \(L_n\) by \(L\) on the left changes the norm by \(o(1)\).

For each \(m\) choose a countable dense set in the invertible group
of \(M_m(\mathrm C^*(I,Q))\) consisting of such matrices of polynomials
in \(Q,Q^*\). This is possible since invertibility is open. Enumerate
the union of these sets as \(L_1',L_2',\ldots\), with \(L_1'=I\) at
level \(m=1\).
In the proof of Theorem~\ref{mD}(ii) we may now choose \(n_j\) so large
that in addition
\[
 \nn{W^{k_j}}_{L_i'}\le\max\{1,\nn{p_j(Q)}_{L_i'}\}+1/j
 \qquad(1\le i\le j).
\]
This gives~\eqref{simopt} for each \(L_i'\), and hence for all \(L\)
by density at each fixed \(m\). Indeed, as \(L'\to L\) the norms
\(\nn Y_{L'}\) tend to \(\nn Y_L\) uniformly for \(Y\) in bounded sets.

In Step~1 of Section~\ref{sec:real} we choose \(c'_j\) with~\eqref{simopt}
for every \(L\). The difference between the two powers at the end of
that step tends to zero in norm, hence also after every fixed
similarity. In Step~2 we claim that the contractions \(U_j\) satisfy
\(\nn{LU_j-U_jL}\to0\) for every \(L\in\mathrm C^*(I,Q)\).
Indeed, \(U_jQ=QU_j\to Q\), and by contractivity
\[
 \nn{(I-U_j^*)Q}^2\le 2\nn Q\,\nn{(I-U_j)Q}\longrightarrow0 ,
\]
as is seen by expanding \(\nn{(I-U_j^*)Qx}^2\) for unit vectors \(x\).
Applying the same estimate to \(U_j^*,Q^*\) gives
\(\nn{(I-U_j)Q^*}\to0\). Thus both \(Q^*U_j\) and \(U_jQ^*\) tend
to \(Q^*\), and the claim follows by polynomial approximation.
Applying this entry by entry gives
\(\nn{LU_j^{(m)}-U_j^{(m)}L}\to0\) for \(L\in M_m(\mathrm C^*(I,Q))\).
Consequently \(\limsup_j\nn{U_j}_L\le1\) for each such invertible \(L\).
With \(X_j=XU_j\) we may choose \(k_j\) in Step~2 so that also
\[
 \nn{W^{k_j}}_{L_i'}\le\max\{1,\nn{X_j}_{L_i'}\}+1/j
 \qquad(1\le i\le j).
\]
Since \(\limsup_j\nn{X_j}_L\le\nn X_L\), the same density argument
proves~\eqref{simopt} in part~(iii). This completes the proof of
Theorem~\ref{mD}.
\end{proof}

\subsection{Essential norms}

We add a consequence of the repetition of the blocks. For an operator
\(X\) on \(\ell^2(\N_0)\) let \(\nn X_{\ess}\) be the essential norm,
that is, the distance from \(X\) to the compact operators.

\begin{prop}\label{essential}
Every operator \(X\) in the \(\mathrm C^*\)-algebra generated by \(I\)
and \(Q\) satisfies
\[
 \nn X_{\ess}=\nn X,\qquad \nn{I_nX-XI_n}\longrightarrow0 .
\]
In particular, the norms in~\eqref{opt} can be replaced by essential
norms.
\end{prop}

\begin{proof}
For each \(n\) the operator \(\widehat\tau_n\) is a direct sum of
infinitely many copies of \(\tau_n\) and of infinitely many zero blocks
of the same size. Indeed every later separation step repeats the entire
preceding matrix, and every conversion step adds zero blocks. Let \(p\)
be a polynomial in two non-commuting variables. Then
\(p(\widehat\tau_n,\widehat\tau_n^*)\) is a direct sum of infinitely many
copies of each of the matrices \(p(\tau_n,\tau_n^*)\) and \(p(0,0)I\).
Take a unit vector on which the matrix with the larger norm attains its
norm, and place it in infinitely many copies of this matrix. We obtain an
orthonormal sequence. Every compact operator maps it to a sequence which
tends to zero in norm, so the distance from
\(p(\widehat\tau_n,\widehat\tau_n^*)\) to the compact operators is equal
to its norm. The first assertion follows by passing to the limit, first
in \(n\) and then in the polynomial approximation of \(X\).

The projection \(I_n\) commutes with \(\widehat\tau_n\) and with its
adjoint, whence \(\nn{I_nQ-QI_n}\le2\nn{Q-\widehat\tau_n}\to0\). The
second assertion follows for polynomials in \(Q\) and \(Q^*\) by the
product rule, and then by approximation in norm.
\end{proof}

The same proof applies to \(M_m(\mathrm C^*(I,Q))\), using matrices
of polynomials and \(I_n^{(m)}\) in place of \(I_n\). Thus the norms
in~\eqref{simopt} can likewise be replaced by essential norms, since
\(LY^{(m)}L^{-1}\) belongs to this matrix algebra for \(Y\in\alg(Q)\).

\subsection{Exponential weights}\label{ss:expweights}

Besides the Gaussian weights we consider, for a matrix \(X\) and
\(s\ge1\), the quantity
\[
 \ES_s(X)=\sum_{k\in\mathbb Z}s^{\abs k}\sigma_k(X),
\]
which corresponds to exponential decay. The definition of matrix
multiplication gives
\begin{equation}\label{convE}
 \sigma_k(XY)\le\sum_{i\in\mathbb Z}\sigma_i(X)\,\sigma_{k-i}(Y),
\end{equation}
and hence \(\ES_s(XY)\le\ES_s(X)\ES_s(Y)\). Moreover
\(\ES_s(X^*)=\ES_s(X)\) and \(\nn X\le\ES_s(X)\). Since
\(s^{\abs k}\le\e^{(\log s)^2/4}\,\e^{k^2}\), we have
\(\ES_s(X)\le\e^{(\log s)^2/4}\DD_1(X)\). In particular
\(\ES_s(Q)<\infty\) for the matrix \(Q\) of Theorem~\ref{mD}. The
following proposition extends this to functions of \(Q\) and \(Q^*\). It
uses the block-diagonal approximants of \(Q\). This subsection is a
complement, and it is not used in the rest of the paper.

\begin{prop}\label{expcalc}
Let \(Q\) be the matrix constructed in Section~\ref{ss:induction}. Let
\(X=p(Q,Q^*)\), where \(p\) is a polynomial in two non-commuting
variables, and let \(f\) be a function which is holomorphic on a
neighbourhood of \(\sigma(X)\). Then \(\ES_s(f(X))<\infty\) for every
\(s\ge1\). In particular, if \(\nn Q<1\), then
\[
 \ES_s\bigl((I-Q^*Q)^{1/2}\bigr)<\infty,\qquad
 \ES_s\bigl((I-Q^*Q)^{-1/2}\bigr)<\infty\qquad(s\ge1).
\]
\end{prop}

\begin{proof}
Fix \(s\ge1\). The matrices of finite \(\ES_s\)-norm form a unital Banach
\(*\)-algebra, by~\eqref{convE} and by the completeness of the weighted
\(\ell^1\)-sum of the diagonal spaces. Put
\(X_n=p(\widehat\tau_n,\widehat\tau_n^{\,*})\), with the operators
\(\widehat\tau_n\) of Section~\ref{ss:repeated}. By~\eqref{hatstep} and
the choice of \(\Delta_n\) in Section~\ref{ss:induction},
\[
 \ES_s(Q-\widehat\tau_n)\le\e^{(\log s)^2/4}\DD_1(Q-\widehat\tau_n)
 \le\e^{(\log s)^2/4}\Delta_n
 \le\e^{(\log s)^2/4}\e^{-\ell_n^2}/\ell_n .
\]
Hence \(\ES_s(X-X_n)=O(\e^{-\ell_n^2})\), with a constant which depends on
\(s\) and \(p\). For \(\zeta\notin\sigma(X)\), the resolvents
\((\zeta I-X_n)^{-1}\) exist for all large \(n\) and are bounded in
operator norm uniformly in \(n\). They are block diagonal with blocks of
size \(\ell_n\), so
\[
 \ES_s\bigl((\zeta I-X_n)^{-1}\bigr)
 \le2\ell_ns^{\ell_n}\nn{(\zeta I-X_n)^{-1}} .
\]
The product of this bound with \(\ES_s(X-X_n)\) tends to zero. The Neumann
series gives \(\ES_s((\zeta I-X)^{-1})<\infty\). So every
\(\zeta\notin\sigma(X)\) belongs to the resolvent set of \(X\) in this
Banach algebra, and Cauchy's integral formula in the algebra proves the
first assertion. For the second one we take \(X=Q^*Q\) and
\(f(z)=(1-z)^{\pm1/2}\).
\end{proof}

\section{Families of holomorphic germs}\label{secparams}

We prove Theorem~\ref{mE}. We first show that the matrix \(Q\) can be
chosen to work for many more germs than those prescribed in
Theorem~\ref{mD}. We then show why it cannot work for all of them.

\subsection{Genericity in spaces of holomorphic functions}

For \(0<\rho\le\infty\) consider the space
\[
 \mathcal U_\rho=\{h\in\Hol(\rho\D):\abs{h(0)}=1,\ h\text{ is non-constant}\}
\]
with the topology of uniform convergence on compact sets. Here
\(\Hol(\rho\D)\) is the space of the holomorphic functions on the disc
\(\rho\D\) of radius \(\rho\), and we put \(\infty\D=\C\). We identify
each function with its germ at zero.

\begin{prop}\label{genericgerms}
The same \(Q\) in Theorem~\ref{mD} can be chosen so that, for every
\(0<\rho\le\infty\), the set of \(h\in\mathcal U_\rho\) for which
\eqref{opt}, \eqref{mult} and~\eqref{simopt} hold with \(W=h(Q)\)
simultaneously for all \(m\ge1\) and all invertible
\(L\in M_m(\mathrm C^*(I,Q))\),
for every \(E\in\EXP\cup\{\N\}\) and \(X\in\alg(Q)\), with
\(k_j\in E\), is a dense \(G_\delta\) in \(\mathcal U_\rho\). The same is true
in the subspace given by \(h(0)=1\), and in the parameter space
\(\C^2\) for the polynomials \(h(z)=1+az+bz^2\).

One can also require the same conclusion in \(\C^d\) for each of
countably many prescribed families
\[
 h_\lambda=h_0+\sum_{j=1}^d\lambda_jg_j,\qquad \lambda\in\C^d,
\]
where \(d\ge1\), \(h_0,g_1,\ldots,g_d\) are holomorphic germs at zero,
\(\abs{h_0(0)}=1\), and the \(g_j\) are linearly independent and
vanish at zero.
\end{prop}

\begin{proof}
Adjoin \(\N\) to \(\EXP\) and adjoin to \(\GER\) all non-constant
polynomials whose constant term belongs to a fixed countable dense
subset of the unit circle containing \(1\), and whose remaining
coefficients belong to \(\mathbb Q+\ii\mathbb Q\). For each prescribed
family adjoin also the \(h_\lambda\) with \(\lambda\in(\mathbb Q+\ii\mathbb Q)^d\),
omitting the at most one parameter giving a constant germ. Apply
Theorem~\ref{mD} once to these two families. By Taylor approximation the
added polynomials are dense in each \(\mathcal U_\rho\). Those with
constant term \(1\) are dense in the corresponding subspace, and
the ones of the form \(1+az+bz^2\) give a dense set of pairs in
\(\C^2\).

To see the \(G_\delta\) assertion, choose a norm-dense sequence
\((X_l)\) in \(\alg(Q)\) and use the dense sequence \((L_i')\) from
Section~\ref{secgraph}, with \(L_1'=I\). For \(E\) in
the enlarged family and \(l,m,N\in\N\), require that there be a
\(k\in E\), \(k\ge N\), with
\[
 \nn{Q(W^k-X_l)}<\frac1m,\qquad
 \nn{W^k}_{L_i'}<\max\{1,\nn{X_l}_{L_i'}\}+\frac1m
 \quad(1\le i\le m).
\]
This is an open condition. Indeed \(h\mapsto h(Q)\) is continuous by
the Cauchy integral formula on any circle about zero of radius less
than \(\rho\), and in the parameter spaces \(h_\lambda(Q)\) depends
affinely on \(\lambda\). The intersection of these countably many open sets
gives exactly the required set. To check sufficiency, choose
\(X_{l_j}\to X\) and apply the conditions with \(m=j\), increasing
\(N\) at each step to exceed the preceding exponent. We obtain
\eqref{mult} and the upper bound in~\eqref{simopt} for each \(L_i'\).
In particular the powers are bounded. As in the proof of
Theorem~\ref{mD}(ii), the dense ranges of \(Q\) and \(Q^*\) give
strong-\(*\) convergence. The lower bound and the passage from the
\(L_i'\) to all invertible \(L\) follow as in Section~\ref{secgraph}.
If one requires~\eqref{simopt} only for a given countable collection
of these similarities, the same argument, retaining \(L_1'=I\) for
\eqref{opt}, gives a dense \(G_\delta\) as well.
For~\eqref{opt} alone, retain the norm bound
with \(L_1'=I\) and replace the condition on \(Q(W^k-X_l)\) by
\[
 \nn{(W^k-X_l)e_i}+\nn{(W^k-X_l)^*e_i}<1/m\qquad(0\le i<m).
\]
The resulting powers are uniformly bounded along the chosen sequence,
so convergence on the basis suffices.
\end{proof}

\subsection{The size of the set of recurrent parameters}

Fix a non-zero vector \(x\). We now ask only that some powers of
\(h(Q)\) take \(x\) arbitrarily close to \(x\) at arbitrarily large
times. For a Hausdorff dimension estimate in the study of common
hypercyclic vectors, see Bayart, Costa Jr.\ and Menet~\cite[Theorem~1.2]{BCM}.
There a separation estimate controls the diameter of the set of
parameters giving a visit at time \(n\). Here we shall cover that set
locally by several balls and count them using polynomials.

\begin{thm}\label{returnset}
Let \(Q\) be any injective quasinilpotent operator on a complex Banach
space \(H\), let \(0\ne x\in H\) and let \(E\subset\N\) be infinite.
Let \(h_0,g_1,\ldots,g_d\) be holomorphic germs at zero, where
\(d\ge1\), \(\abs{h_0(0)}=1\) and \(g_1,\ldots,g_d\) are linearly independent
and vanish at zero. Put
\[
 Q_\lambda=\sum_{j=1}^d\lambda_jg_j(Q),\qquad T_\lambda=h_0(Q)+Q_\lambda
 \qquad(\lambda\in\C^d).
\]
Then the set
\[
 \mathcal R_E(x)=
 \{\lambda\in\C^d:\liminf_{n\in E,\,n\to\infty}\nn{T_\lambda^nx-x}=0\}
\]
has Hausdorff dimension at most
\[
 d+\inf\Bigl\{t>0:\sum_{n\in E}n^{-t}<\infty\Bigr\}\le d+1 .
\]
In particular it has Lebesgue measure zero in \(\C^d\) if \(d\ge2\).
\end{thm}

\begin{proof}
Every \(T_\lambda\) is invertible. For \(v\ne0\) the non-zero germ
\(\sum_jv_jg_j\) is of the form \(z^k\phi(z)\) with \(\phi(0)\ne0\).
Thus \(Q_v=Q^k\phi(Q)\) is injective, since \(\phi(Q)\) is invertible.
In particular the vectors \(g_j(Q)x\) are linearly independent. Fix
\(\lambda_*\in\C^d\). By extending the coordinate functionals on the span of
the vectors \(T_{\lambda_*}^{-1}g_j(Q)x\) by Hahn--Banach we obtain a
bounded linear map \(\Phi:H\to\C^d\) such that
\[
 \Phi T_{\lambda_*}^{-1}Q_vx=v\qquad(v\in\C^d).
\]
Consider the polynomial map \(\pi_n(\lambda)=\Phi(T_\lambda^nx-x)\) of degree at most
\(n\). Near a return at \(\lambda\) we use the variable \(u=n(\lambda'-\lambda)\).
For \(\psi(u)=\pi_n(\lambda+u/n)\) commutativity gives
\[
 \psi'(u)v=\Phi\bigl(I+T_\lambda^{-1}Q_u/n\bigr)^{n-1}T_\lambda^{-1}Q_vT_\lambda^nx .
\]
There are a bounded neighbourhood \(V\) of \(\lambda_*\) and numbers
\(r,\eta>0\), independent of \(n\), such that for \(\lambda\in V\) with
\(\nn{T_\lambda^nx-x}<\eta\) we have
\begin{equation}\label{returnbounds}
 \nn{\psi(0)}<r/4,\qquad \sup_{\nn u\le r}\nn{\psi'(u)-I}<1/4 .
\end{equation}
Indeed, first shrink \(V\) so that \(v\mapsto\Phi T_\lambda^{-1}Q_vx\) is
within \(1/12\) of the identity, with \(\nn{T_\lambda^{-1}}\) bounded on
\(V\). Next choose \(r\) small, using
\(\nn{(I+B/n)^{n-1}-I}\le\e^{\nn B}-1\), and finally choose \(\eta\)
small to allow the replacement of \(x\) by \(T_\lambda^nx\) and to ensure
\(\nn\Phi\,\eta<r/4\).

For each \(n\), replace \(\pi_n\) by
\[
 \widetilde\pi_n(\lambda)=\pi_n(\lambda)+\delta_n(\lambda_1^{n+1},\ldots,\lambda_d^{n+1})
\]
with a sufficiently small non-zero \(\delta_n\). The bounds
in~\eqref{returnbounds} still hold with \(1/4\) replaced by \(1/2\)
for \(\widetilde\psi(u)=\widetilde\pi_n(\lambda+u/n)\), since the perturbation
and its derivative can be made uniformly small on the bounded set of
points \(\lambda+u/n\), \(\lambda\in V\), \(\nn u\le r\). Thus
\(u\mapsto u-\widetilde\psi(u)\) is a contraction of the closed ball of
radius \(r\) about zero into itself. Its fixed point gives a zero of
\(\widetilde\pi_n\) within distance \(r/n\) of \(\lambda\).

There are at most \((n+1)^d\) distinct zeros. Indeed, modulo the ideal
generated by the components of \(\widetilde\pi_n\), each \(\lambda_j^{n+1}\)
can be replaced by a polynomial of total degree at most \(n\).
Induction on total degree shows that the quotient is spanned by the
\((n+1)^d\) monomials with each exponent at most \(n\). Evaluations at
any finite set of distinct common zeros are linearly independent on
this quotient, by polynomial interpolation.

We have thus covered the parameters in \(V\) giving an \(\eta\)-return
at time \(n\) by at most \((n+1)^d\) balls of radius \(r/n\). If
\(\sum_{n\in E}n^{-t}<\infty\), then for every \(N\) these balls with
\(n\in E\), \(n\ge N\), cover \(\mathcal R_E(x)\cap V\), and
\[
 \sum_{\substack{n\in E\\n\ge N}}(n+1)^d(2r/n)^{d+t}
 \longrightarrow0\qquad(N\to\infty).
\]
The \((d+t)\)-dimensional Hausdorff measure is therefore zero. A
countable subcover of \(\C^d\) by such neighbourhoods gives the result.
\end{proof}

Taking \(h_0=1\), \(g_1(z)=z\), \(g_2(z)=z^2\) and \(E=\N\) proves the
dimension bound in Theorem~\ref{mE}. Indeed, strong convergence to
\(I\) along a subsequence implies recurrence of \(x\). Even
\eqref{mult} alone for \(X=I\) implies recurrence of \(Qx\ne0\).
Hypercyclicity of \(x\) also implies its recurrence. Together with
Proposition~\ref{genericgerms} this proves Theorem~\ref{mE}.

In particular, no single quasinilpotent operator works for all
non-constant germs of unimodular constant term. Indeed, hypertransitivity
of \(I+Q\) already forces \(Q\) to be injective.

The same obstruction holds with any prescribed finite Taylor
polynomial at zero, of unimodular constant term, by varying two higher
coefficients. For instance one can use \(1+z+az^2+bz^3\). For the
family \(1+\lambda z\), \(\lambda\ne0\), the estimate gives a null set
of recurrent parameters when \(\sum_{n\in E}1/n<\infty\), by the covering estimate with \(d=t=1\).

\subsection{Real powers and prescribed exponents}

There is also a limitation on Theorem~\ref{mD}(iii), even if we ask
only for recurrence of a single vector.

\begin{prop}\label{lacunary}
Let \(Q\) be injective and quasinilpotent, \(S=I+Q\) and \(x\ne0\).
There is an \(r\in[1,2]\) such that
\[
 \inf_{j\ge1}\nn{S^{r4^j}x-x}>0 .
\]
\end{prop}

\begin{proof}
For \(t>0\) we have \(S^t-I=Qf_t(Q)\), where
\(f_t(z)=((1+z)^t-1)/z\) and \(f_t(0)=t\). Thus \(S^t-I\) is
injective. By continuity
\[
 \mu=\min_{1\le t\le4}\nn{S^tx-x}>0,\qquad
 M=\max_{1\le t\le4}\nn{S^t}<\infty .
\]
Fix \(0<\eta<\mu/(1+M)\). Call \(u\ge0\) a return time if
\(\nn{S^ux-x}<\eta\). Two times \(u,u+t\) with \(1\le t\le4\)
cannot both be return times, since otherwise
\[
 \nn{S^tx-x}\le\nn{S^t}\,\nn{x-S^ux}+\nn{S^{u+t}x-x}<\mu .
\]
In any interval of length four the return times therefore have
diameter at most one, so there is a closed subinterval of length one
containing none of them. Starting with \(I_0=[1,2]\), apply this
observation to \(4^jI_{j-1}\) and choose a closed interval
\(I_j\subset I_{j-1}\) of length \(4^{-j}\) such that \(4^jI_j\)
contains no return time. Any \(r\in\bigcap_j I_j\) gives the lower
bound \(\eta\).
\end{proof}

\section{Prescribed spectra and intransitive inverses}
\label{inverse}

In this section we prove Theorems~\ref{mF} and~\ref{mG}. We use the separation step of
Section~\ref{sec:sep}, the conversion step of Section~\ref{sec:conv} and
the proof of transitivity in Section~\ref{ss:transitive}. There is one new
ingredient, the extension step of Lemma~\ref{ext}. The two theorems are
obtained from the same construction, with different data. We therefore
describe the construction once, in Section~\ref{ss:scheme}, and study the
operator which it produces in Sections~\ref{ss:limitA}
and~\ref{ss:powersA}. The theorems are then proved by specialising the
data, in Sections~\ref{ss:proofF} and~\ref{ss:proofG}.

\subsection{The idea}\label{ss:idea}

In Section~\ref{limit} the operators \(\widehat\tau_n\) converge in norm to
\(Q\), and for a fixed germ \(h\) the operators \(h(\widehat\tau_n)\)
converge in norm to \(h(Q)\), whose spectrum is a single point. We now allow
the function to change during the construction. We consider the operators
\[
 A_n=h_n(\widehat\tau_n),
\]
where the \(h_n\) are polynomials with \(h_n(0)=1\), and there is a third
kind of step. In an \emph{extension step} we replace the block \(\tau_n\) by
a block which is close to \(\tau_n\oplus0\), as in a conversion step, and we
replace \(h_n\) by a polynomial \(h_{n+1}\) such that \(h_{n+1}-h_n\) is
divisible by a high power of \(z\). On the old space almost nothing changes,
because \(\tau_n\) is nilpotent. But on the new summand the operator
\(h_{n+1}(\tau_{n+1})\) has a prescribed approximate eigenvalue
\(\lambda_n\).

The blocks still converge in norm to a quasinilpotent operator \(Q\). The
operators \(A_n\), however, converge to an operator \(A\) only in the
strong-\(*\) sense. This is the reason why the spectrum of \(A\) can be
a prescribed continuum \(\Sigma\) although \(\sigma(A_n)=\{1\}\) for all
\(n\). The approximate eigenvalues \(\lambda_n\) show that the spectrum is
at least \(\Sigma\). To show that it is not larger, we keep uniform bounds
for the resolvents of the operators \(A_n\) on compact subsets of the
complement of \(\Sigma\). The conversion steps give the approximation by
powers, as before.

\subsection{The extension step}

\begin{lem}[Extension]\label{ext}
Let \(\tau\) be a block of size \(d\), and let \(h\) be a polynomial with
\(h(0)=1\). Let \(R'>1\), let \(U\) be a connected open subset of the disc
\(\{\abs z<R'\}\) with \(1\in U\), and let \(\lambda\in U\). Let
\(s,\delta,\nu,\eta>0\). There are an integer \(K\ge2\),
a block \(S\) of size \(dK\) and a polynomial
\(\widetilde h\) with the following properties. As in Lemma~\ref{conv} let
\(\Psi(X)=\diag(X,0)\), a matrix of size \(dK\), for every \(d\times d\)
matrix \(X\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\DD_s^\omega\bigl(S-\Psi(\tau)\bigr)<\delta\).
\item \(\widetilde h-h\) is divisible by \(z^d\). In particular
\(\widetilde h(0)=1\) and \(\widetilde h(\tau)=h(\tau)\).
\item There is a matrix \(Y\) of size \(d(K-1)\) with \(\nn Y<R'\) such
that
\begin{equation}\label{extres}
 \bigl\|\widetilde h(S)-\diag\bigl(h(\tau),Y\bigr)\bigr\|<\eta,\qquad
 \nn{(\zeta I-Y)^{-1}}\le\frac1{\dist(\zeta,U)}
 \quad(\zeta\notin\overline U).
\end{equation}
Moreover \(Y\) is within \(\eta\) of a normal matrix. If \(0<\varrho'<1\)
and \(\abs z>\varrho'\) for all \(z\in U\), then \(Y\) is invertible and
\(\nn{Y^{-1}}<1/\varrho'\).
\item There is a unit vector \(v\in\C^{d(K-1)}\) with
\(\nn{Yv-\lambda v}<\eta\) and
\(\nn{Y^*v-\overline\lambda v}<\eta\).
\item For every \(B\in\Id(\tau)\) there is \(B'\in\Id(S)\) with
\(\nn{B'-\Psi(B)}<\nu\).
\end{enumerate}
\end{lem}

In~(c) and~(d) the new summand carries a matrix \(Y\) which is almost
normal, whose spectrum and numerical behaviour are controlled by the set
\(U\), and which has \(\lambda\) as an approximate eigenvalue, together
with its adjoint.

\begin{proof}
\smallskip\noindent\emph{Step 1. A polynomial which maps the disc into
\(U\).} Since \(U\) is open and connected, there is a continuous path
\(\gamma\colon[0,1]\to U\) from \(1\) to \(\lambda\). Its image is compact,
so it has a positive distance \(3r\) from the complement of \(U\). By the
Weierstrass approximation theorem there is a polynomial \(P_0\) with
complex coefficients such that \(\abs{P_0(t)-\gamma(t)}<r\) for
\(0\le t\le1\). Let
\[
 P(t)=P_0(t)+(1-t)\bigl(1-P_0(0)\bigr)+t\bigl(\lambda-P_0(1)\bigr).
\]
Then
\[
 P(0)=1,\qquad P(1)=\lambda,\qquad
 \dist\bigl(P(t),\C\setminus U\bigr)>r\quad(0\le t\le1).
\]
Write \(P(t)=\sum_kP_kt^k\). Choose \(\kappa_0>0\) so small that \(P\) maps
the closed \(\kappa_0\)-neighbourhood of \([0,1]\) in \(\C\) into \(U\), and
that
\begin{equation}\label{kappa0}
 \kappa_0\sum_kk\abs{P_k}<\frac\eta2 .
\end{equation}
By~\eqref{rho} there is a polynomial \(\varpi(z)=\sum_{k=1}^l\varpi_kz^k\)
with non-negative coefficients and \(\varpi(1)=1\) which maps the closed
unit disc into the open \(\kappa_0\)-neighbourhood of \([0,1]\). The
polynomial \(f=P\circ\varpi\), which we write as
\(f(z)=\sum_kf_kz^k\), satisfies
\begin{equation}\label{fann}
 f(0)=1,\qquad f(1)=\lambda,\qquad
 f(\overline\D)\text{ is a compact subset of }U .
\end{equation}

\smallskip\noindent\emph{Step 2. The new polynomial.} For \(0<\theta<1\) let
\[
 \widetilde h(z)=h(z)+f\Bigl(\frac{z^d}{\theta^d}\Bigr)-1 .
\]
Since \(f(0)=1\), the difference \(\widetilde h-h\) is divisible by \(z^d\),
and since \(\tau^d=0\), we have \(\widetilde h(\tau)=h(\tau)\). This
is~(b). Let \(K\ge2\), let \(M=d(K-1)\), and recall that \(N_M\) is the
nilpotent shift on \(\C^M\). Put
\[
 S_1=\diag(\tau,\theta N_M),\qquad
 Y=\widetilde h(\theta N_M)=f(N_M^d)+\bigl(h(\theta N_M)-I\bigr).
\]
Then \(\widetilde h(S_1)=\diag(h(\tau),Y)\). Write
\(h(z)=1+\sum_{k\ge1}h_kz^k\) and \(\abs h_1=\sum_{k\ge1}\abs{h_k}\). Since
\(\nn{N_M}\le1\),
\begin{equation}\label{kappaH}
 \nn{h(\theta N_M)-I}\le\theta\abs h_1 .
\end{equation}
We have \(Y=g(N_M)\) with the polynomial
\[
 g(z)=f(z^d)+h(\theta z)-1 .
\]
By~\eqref{fann} we can choose \(\theta\) so small that
\(\theta\abs h_1<\eta/4\) and that \(g\) maps the closed unit disc into a compact
subset of \(U\). This condition on \(\theta\) does not depend on \(K\). As
we saw in fact~(2) of Step~5 in the proof of Lemma~\ref{conv},
\(\nn{u(N_M)}\le\sup_{\abs z\le1}\abs{u(z)}\) for every function \(u\)
which is holomorphic near the closed unit disc. We apply this to \(g\)
and, for \(\zeta\notin\overline U\), to \(1/(\zeta-g)\). This gives
\(\nn Y<R'\) and the resolvent estimate in~\eqref{extres}. If
\(\abs z>\varrho'\) on \(U\), we also apply it to \(1/g\) and obtain
\(\nn{Y^{-1}}<1/\varrho'\).

\smallskip\noindent\emph{Step 3. \(Y\) is almost normal.} The matrix
\(T=\varpi(N_M^d)\) is the compression of the multiplication by
\(\varpi(z^d)\) on \(H^2(\D)\) to the space of the polynomials of degree
less than \(M\). In particular it is a contraction. Let
\(\re T=(T+T^*)/2\). For a polynomial \(x\) of degree less than \(M\) and
of norm one in \(H^2(\D)\),
\[
 \ip{(T-\re T)x}{x}=\ii\int_{\mathbb T}
 \operatorname{Im}\varpi(z^d)\,\abs{x(z)}^2\,\frac{\abs{dz}}{2\pi} .
\]
The operator \(-\ii(T-\re T)\) is self-adjoint, so its norm is the
supremum of the moduli of these numbers. Hence
\[
 \nn{T-\re T}\le\sup_{\abs z=1}\abs{\operatorname{Im}\varpi(z)}
 \le\kappa_0 .
\]
Both \(T\) and \(\re T\) are contractions, so
\(\nn{T^k-(\re T)^k}\le k\kappa_0\) for all \(k\), and by~\eqref{kappa0}
\[
 \nn{P(T)-P(\re T)}<\frac\eta2 .
\]
Now \(P(T)=f(N_M^d)\), and by~\eqref{kappaH} the matrix \(Y\) is within
\(\eta\) of \(P(\re T)\), which is normal. These estimates do not depend on
\(K\).

\smallskip\noindent\emph{Step 4. The approximate eigenvector.} Let
\(v=M^{-1/2}(e_0+\cdots+e_{M-1})\). For \(0\le k\le M\) we have
\(\nn{N_M^kv-v}=\nn{(N_M^*)^kv-v}=\sqrt{k/M}\). Let \(l'\) be the degree of
\(f\), and take \(K>l'\), so that \(kd\le M\) for \(0\le k\le l'\).
Therefore
\[
 \nn{f(N_M^d)v-f(1)v}\le\sum_{k=1}^{l'}\abs{f_k}\sqrt{\frac{kd}M},
\]
and \(\nn{f(N_M^d)^*v-\overline{f(1)}v}\) has the same bound. This bound
tends to zero as \(K\to\infty\). Since \(f(1)=\lambda\) and
\(\theta\abs h_1<\eta/4\), we obtain~(d) for all large \(K\).

\smallskip\noindent\emph{Step 5. The choice of \(\theta\), \(K\) and
\(S\).} All the non-zero entries of \(S_1-\Psi(\tau)=\diag(0,\theta N_M)\)
are equal to \(\theta\), and they are on the first diagonal below the main
diagonal. Hence \(\nn{S_1-\Psi(\tau)}\le\theta\) and
\(\DD_s^\omega\bigl(S_1-\Psi(\tau)\bigr)\le\omega(1)\e^s\theta\). We choose
\(\theta\) so small that, in addition to the conditions in Step~2,
\[
 \omega(1)\e^s\theta<\frac\delta2,\qquad
 \theta<\frac\nu{4\Lambda(\tau)},\qquad\theta<\frac14 .
\]
Then we fix \(K\) as in Step~4. The matrix \(S_1\) is nilpotent and has norm
less than \(1/4\), but it is not a block. As in Step~7 of the proof of
Lemma~\ref{conv} there are blocks \(S\) of the same size which are
arbitrarily close to \(S_1\). We choose one with
\[
 \DD_s^\omega(S-S_1)<\frac\delta2,\qquad
 \nn{S-\Psi(\tau)}<\frac\nu{2\Lambda(\tau)},\qquad
 \nn{\widetilde h(S)-\widetilde h(S_1)}<\eta .
\]
This gives~(a) and the first estimate in~\eqref{extres}. Part~(e) follows
from the second inequality, exactly as in the proof of
Lemma~\ref{conv}(c).
\end{proof}

\subsection{The construction}\label{ss:scheme}

Throughout this section we fix \(s_0,\eps>0\) and a weight \(\omega\), for
instance \(s_0=\eps=1\) and \(\omega=1\). The construction depends on the
following data.
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item\label{D1} A compact connected set \(\Sigma\) with
\(1\in\Sigma\subseteq\overline\D\), and a number \(\alpha\in\mathbb T\).
\item\label{D2} A number \(\beta\in(1,\infty]\).
\item\label{D3} For every \(j\ge1\), a compact connected set \(\Sigma_j\)
with \(1\in\Sigma_j\subseteq\overline\D\), every point of which has distance
at most \(1/(8j)\) from \(\Sigma\), and a non-empty finite list of points of
\(\Sigma_j\), the \emph{targets} of the group \(j\). If \(\beta<\infty\),
we require that \(\abs z>1/\beta\) for all \(z\in\Sigma_j\).
\item\label{D4} A \emph{mode}, which is either one-sided or two-sided. In
the two-sided mode we require that \(\beta<\infty\) and that
\(\Sigma_j\subseteq\mathbb T\) for all \(j\).
\end{enumerate}
The construction produces an operator \(A\) whose spectrum is contained in
\(\Sigma\) and contains all the limit points of the targets. The number
\(\beta\) is a bound for the norm of \(A^{-1}\), and \(\beta=\infty\) means
that we do not ask \(A\) to be invertible. In the two-sided mode we also
control negative powers of \(A\). The sets \(\Sigma_j\) are approximations
of \(\Sigma\) which are needed in the proof of Theorem~\ref{mF}; in the
proof of Theorem~\ref{mG} they are equal to \(\Sigma\). The number
\(\alpha\) is used only at the very end, where we pass from \(A\) to
\(\alpha A\).

\smallskip\noindent\emph{The schedule.} The steps with \(n\equiv0\),
\(n\equiv1\) and \(n\equiv2\pmod3\) will be separation, conversion and
extension steps, respectively. For \(n\equiv1\pmod3\) choose polynomials
\(q_n\in\QQ\) and signs \(\varsigma_n\in\{1,-1\}\), where \(\varsigma_n=1\) for all \(n\)
in the one-sided mode, such that every pair \((q,\varsigma)\) which is allowed by
the mode occurs infinitely often. The extension steps are divided into
consecutive finite groups. Group \(j\) contains as many extension steps as
there are targets in the list of~\ref{D3}, and the numbers \(\lambda_n\)
for these steps are the targets, in their order. Let \(n_j\) be the index
of the first extension step in group \(j\). Put
\[
 F_j=\{\zeta\in\C:\abs\zeta\le j,\ \dist(\zeta,\Sigma)\ge1/j\}.
\]
These compact sets exhaust \(\C\setminus\Sigma\). Bounds on an empty set
\(F_j\) are understood to be vacuous.

\smallskip\noindent\emph{The objects.} We construct blocks \(\tau_n\) of
size \(\ell_n\), polynomials \(h_n\) with \(h_n(0)=1\) and, for
\(n\equiv1\pmod3\), exponents \(c_n\in\N\). We start with \(\tau_0=0\) of
size \(1\) and \(h_0(z)=1+z\). As in Section~\ref{limit}, every step also
gives a map \(\Psi_n\), and we use the operators \(\widehat X\) of
Section~\ref{ss:repeated} with the properties~\ref{E1}--\ref{E4}. Put
\[
 A_n=h_n(\widehat\tau_n),\qquad
 \mathcal S_n=\{\varsigma_ic_i:\ i<n,\ i\equiv1\ (\mathrm{mod}\ 3)\},\qquad
 \mathcal C_n=
 \begin{cases}
 \mathcal S_n\cup\{1\}&\text{if }\beta=\infty,\\
 \mathcal S_n\cup\{1,-1\}&\text{if }\beta<\infty .
 \end{cases}
\]
So \(\mathcal S_n\) is the set of the signed exponents which have been
chosen at the conversion steps before stage \(n\). By~\ref{E4}, \(A_n\) is
an orthogonal direct sum of copies of \(h_n(\tau_n)\) and of identity
operators. The only eigenvalue of \(h_n(\tau_n)\) is \(1\), so for all
\(c\in\mathbb Z\)
\begin{equation}\label{geone}
 \nn{A_n^c}=\nn{h_n(\tau_n)^c}\ge1 .
\end{equation}

\smallskip\noindent\emph{The invariants.} At every stage \(n\) we require
that
\begin{equation}\label{stage}
 \nn{A_n}<1+\eps,\qquad\text{and}\qquad\nn{A_n^{-1}}<\beta\quad
 \text{if }\beta<\infty .
\end{equation}
This is true for \(n=0\), since \(A_0=I\). We also keep bounds for the
resolvents. Let \(j\ge1\). The spectrum of \(A_{n_j}\) is \(\{1\}\), and
\(1\in\Sigma\), so the compact set \(F_j\) does not meet this spectrum. At
stage \(n_j\) we choose a number \(M_j>4j\) such that
\begin{equation}\label{stageR}
 \sup_{\zeta\in F_j}\nn{(\zeta I-A_n)^{-1}}<M_j
\end{equation}
holds for \(n=n_j\), and from then on we require~\eqref{stageR} at all
stages \(n\ge n_j\). Note that for \(\zeta\ne1\) the norm of the resolvent
of \(A_n\) at \(\zeta\) is equal to that of \(h_n(\tau_n)\), since the
latter is at least \(\abs{\zeta-1}^{-1}\). So the choice of \(M_j\) depends
only on \(\tau_{n_j}\) and \(h_{n_j}\).

\smallskip\noindent\emph{The tolerances.} Suppose that the construction
has been carried out up to stage \(n\). By Lemma~\ref{local}, applied to
\(\tau_n\) and to the finitely many functions \(h_n^{\,c}\),
\(c\in\mathcal C_n\), and by~\eqref{stage}, there is \(\gamma_n>0\) such
that for every operator \(X\) with \(\nn{X-\widehat\tau_n}<\gamma_n\)
\begin{equation}\label{gamman}
 \nn{h_n(X)^c-A_n^c}\le2^{-n}\ \ (c\in\mathcal C_n),
\end{equation}
and such that \(h_n(X)\) satisfies~\eqref{stage} and the
bounds~\eqref{stageR} for all \(j\) with \(n_j\le n\), in place of \(A_n\).
For the resolvents this follows from the resolvent identity, since the
inequalities~\eqref{stageR} are strict and concern finitely many compact
sets. The lemma applies to every orthogonal direct sum of copies of
\(\tau_n\) and of zero matrices. So \(\gamma_n\) can be chosen at stage
\(n\), although \(\widehat\tau_n\) depends on the later steps. The
tolerances for step \(n\) are
\begin{align*}
 \nu_n&=2^{-n-4}\min\bigl(\{1\}\cup\{\mu_i:\ i<n,\ i\equiv0\ (\mathrm{mod}\
 3)\}\bigr),\\
 \vartheta_n&=\min\Bigl\{\frac{2^{-n}}{\Lambda(\tau_n)},\
 \frac{\e^{-\ell_n^2}}{\ell_n}\Bigr\},\qquad
 \delta_n=2^{-n-4}\min\{1,\eps,\vartheta_0,\ldots,\vartheta_n,
 \gamma_0,\ldots,\gamma_n\}.
\end{align*}

\smallskip\noindent\emph{The steps.} In all three kinds of steps we use
the parameters \(s=s_0+n\), \(\delta=\delta_n\) and \(\nu=\nu_n\), and
\(S\), \(\Psi\) are the objects given by the lemma which is applied.
\begin{itemize}
\item \emph{Separation}, \(n\equiv0\pmod3\). We apply Lemma~\ref{sep} to
\(\tau_n\). We obtain \(\tau_{n+1}=S\), \(\Psi_n=\Psi\) and
\(\mu_n=\mu>0\), and we put \(h_{n+1}=h_n\).
\item \emph{Conversion}, \(n\equiv1\pmod3\). We apply Lemma~\ref{conv} to
\(\tau_n\) with \(q=q_n\), \(\eta=2^{-n}\) and with the germ
\(h=h_n^{\,\varsigma_n}\), that is, \(h=h_n\) if \(\varsigma_n=1\) and \(h=1/h_n\) if
\(\varsigma_n=-1\). We choose the exponent \(c_n\ge c_*\) such that \(c_n\) is
divisible by \(n!\) and larger than all the previous exponents, and such
that
\begin{equation}\label{alphac}
 \abs{\alpha^{c_n}-1}<2^{-n}.
\end{equation}
This is possible, because the powers of \(\alpha^{n!}\) come arbitrarily
close to \(1\) infinitely often. We obtain \(\tau_{n+1}=S\),
\(\Psi_n=\Psi\) and a matrix \(B_n\), namely the matrix \(Y\) of
Lemma~\ref{conv}(b), and we put \(h_{n+1}=h_n\). Thus
\begin{equation}\label{convB}
 \bigl\|h_n(\tau_{n+1})^{\varsigma_nc_n}-\diag\bigl(q_n(\tau_n),B_n\bigr)\bigr\|
 <2^{-n},\qquad\nn{B_n}\le\max\{1,\abs{q_n(0)}\}+2^{-n}.
\end{equation}
\item \emph{Extension}, \(n\equiv2\pmod3\). Let this step belong to
group \(j\). First choose \(R_n\) with
\begin{equation}\label{Rn}
 1<R_n<1+\eps,\qquad R_n^{\,c}\le1+2^{-n}\ \ (c\in\mathcal S_n,\ c>0).
\end{equation}
If \(\beta<\infty\), choose also \(\varrho_n\) with
\begin{equation}\label{rhon}
 \frac1\beta<\varrho_n<\min_{z\in\Sigma_j}\abs z,\qquad
 \varrho_n^{\,c}\le1+2^{-n}\ \ (c\in\mathcal S_n,\ c<0).
\end{equation}
The second condition is empty in the one-sided mode. In the two-sided mode
the minimum is equal to \(1\), and so the second condition can be
satisfied. Let \(U_n\) be the set of all points whose distance from
\(\Sigma_j\) is less than \(w\), where \(w>0\) is so small that
\[
 U_n\subset\{z:\ \abs z<R_n,\ \dist(z,\Sigma)<1/(4j)\},
\]
and \(\abs z>\varrho_n\) for all \(z\in U_n\) if \(\beta<\infty\). The set
\(U_n\) is open, and it is connected, because it is a union of open discs
with centres in the connected set \(\Sigma_j\). In particular we do not
need \(\Sigma_j\) to be path connected. We apply Lemma~\ref{ext} to
\(\tau_n\) with \(h=h_n\), \(R'=R_n\), \(U=U_n\), \(\lambda=\lambda_n\),
with \(\varrho'=\varrho_n\) if \(\beta<\infty\), and with a number
\(\eta=\eta_n\) which is specified below. We obtain \(\tau_{n+1}=S\),
\(\Psi_n=\Psi\), \(h_{n+1}=\widetilde h\), a matrix \(Y_n=Y\) and a unit
vector \(v_n=v\).
\end{itemize}
By~\eqref{Rn}, \eqref{rhon} and Lemma~\ref{ext}(c),
\begin{equation}\label{Ypowers}
 \nn{Y_n^c}\le1+2^{-n}\qquad(c\in\mathcal S_n)
\end{equation}
at every extension step.

\smallskip\noindent\emph{The choice of \(\eta_n\).} Let \(n\) be an
extension step in group \(j\), and consider the matrix
\(Z_n=\diag\bigl(h_n(\tau_n),Y_n\bigr)\). By~\eqref{geone} and
Lemma~\ref{ext}(c),
\[
 \nn{Z_n}\le\max\{\nn{A_n},R_n\}<1+\eps,\qquad
 \nn{Z_n^{-1}}\le\max\{\nn{A_n^{-1}},1/\varrho_n\}<\beta
 \quad\text{if }\beta<\infty .
\]
Let \(l\le j\) and \(\zeta\in F_l\). Every point of \(U_n\) has distance
less than \(1/(4j)\) from \(\Sigma\), and so
\(\dist(\zeta,U_n)\ge1/l-1/(4j)\ge3/(4l)\). By~\eqref{extres}
and~\eqref{stageR},
\[
 \sup_{\zeta\in F_l}\nn{(\zeta I-Z_n)^{-1}}
 \le\max\Bigl\{\sup_{\zeta\in F_l}\nn{(\zeta I-A_n)^{-1}},\frac{4l}3\Bigr\}
 <M_l\qquad(l\le j).
\]
All these bounds are known before the step, and they do not depend on the
matrix \(Y_n\). By the Neumann series for inverses and resolvents, and by
telescoping positive powers, there is a number \(\eta_n\in(0,2^{-n}]\),
which can be chosen before the step, with the following property. Every
matrix \(X\) with \(\nn{X-Z_n}<\eta_n\) satisfies~\eqref{stage} and the
bounds~\eqref{stageR} for \(l\le j\), in place of \(A_n\), and
\begin{equation}\label{etan}
 \nn{X^c-Z_n^c}\le2^{-n}\qquad(c\in\mathcal C_n).
\end{equation}
We also take \(\eta_n\) so small that
\begin{equation}\label{almostnormal}
 \nn{[Y_n^c,Y_n^*]}\le2^{-n}\qquad(c\in\mathcal C_n),
\end{equation}
where \([X,Y]=XY-YX\). This is possible because \(Y_n\) is within
\(\eta_n\) of a normal matrix, by Lemma~\ref{ext}(c). Indeed, for the
finitely many exponents in question the commutators are Lipschitz
functions of the matrix on the set of all matrices \(Y\) with
\(\nn Y\le2+\eps\) and, if \(\beta<\infty\), \(\nn{Y^{-1}}\le2\beta\).
The Lipschitz constants do not depend on the size of the matrices, and the
commutators vanish for normal matrices.

After the first step the size of the blocks is at least \(2\). So by
Lemma~\ref{ext}(b) the coefficient of \(z\) in every polynomial \(h_n\) is
equal to \(1\). In particular \(h_n\) and \(1/h_n\) are not constant, as
is required in Lemma~\ref{conv}.

\smallskip\noindent\emph{Projections.} As before, \(I_n\) is the orthogonal
projection of \(H=\ell^2(\N_0)\) onto \(\C^{\ell_n}\). We shall also use
\[
 D_n=\widehat\tau_n,\qquad P_n=\widehat{\one_{\ell_n}},\qquad
 J_n=P_{n+1}-P_n ,
\]
where \(\one_{\ell_n}\) is the identity matrix of size \(\ell_n\). Thus
\(P_n\) is the orthogonal projection onto the sum of \emph{all} the copies
of the block at level \(n\). It commutes with \(D_n\) and with \(A_n\), and
\(D_n(I-P_n)=0\), \(A_n(I-P_n)=I-P_n\). By~\ref{E1}--\ref{E3},
\(I_n\le P_n\le P_{n+1}\). So \(P_n\to I\) strongly, and the projections
\(J_n\) are mutually orthogonal. At a separation step \(J_n=0\). At a
conversion or an extension step, the range of \(J_n\) is the sum of the new
summands in the copies of the block at level \(n+1\). For a matrix \(B\)
which acts on one such summand we put
\[
 \iota_n(B)=\widehat{\diag(0_{\ell_n},B)},
\]
with the hat taken at level \(n+1\). This operator acts as \(B\) on every
new summand, and it vanishes on the orthogonal complement of \(J_nH\). In
particular \(\iota_n(I)=J_n\).

\begin{lem}\label{Anlemma}
For every \(n\ge0\) the following assertions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(A_{n+1}\) satisfies~\eqref{stage}, and it
satisfies~\eqref{stageR} for every \(j\) with \(n_j\le n\).
\item For every \(c\in\mathcal C_n\),
\begin{equation}\label{layer}
 A_{n+1}^c-A_n^c=
 \begin{cases}
 \iota_n(Y_n^c-I)+E_{n,c}&\text{at an extension step},\\
 E_{n,c}&\text{otherwise},
 \end{cases}
 \qquad\text{where}\quad\nn{E_{n,c}}\le2^{-n}.
\end{equation}
In particular \(\nn{(A_{n+1}^c-A_n^c)P_n}\le2^{-n}\) and
\(\nn{P_n(A_{n+1}^c-A_n^c)}\le2^{-n}\).
\end{enumerate}
\end{lem}
\begin{proof}
Suppose first that step \(n\) is a separation or a conversion step. Then
\(h_{n+1}=h_n\), and
\(\nn{\widehat\tau_{n+1}-\widehat\tau_n}<\delta_n<\gamma_n\)
by~\eqref{hatstep}. Both assertions follow from the choice of
\(\gamma_n\), with \(X=\widehat\tau_{n+1}\).

Now let step \(n\) be an extension step, and let
\(X=h_{n+1}(\tau_{n+1})\). By Lemma~\ref{ext}(c) we have
\(\nn{X-Z_n}<\eta_n\). The operator \(A_{n+1}\) is an orthogonal direct
sum of copies of \(X\) and of identity operators. So~(a) follows from the
choice of \(\eta_n\). On every copy of the block at level \(n+1\) the
operator \(\widehat\tau_n\) acts as \(\diag(\tau_n,0)\). So \(A_n^c\) acts
there as \(\diag(h_n(\tau_n)^c,I)\), while
\(Z_n^c=\diag(h_n(\tau_n)^c,Y_n^c)\). Outside these copies both \(A_n^c\)
and \(A_{n+1}^c\) are the identity. This proves~\eqref{layer}
by~\eqref{etan}. The last assertion holds because \(\iota_n(Y_n^c-I)\)
vanishes on \(P_nH\) and has its range in \(J_nH\).
\end{proof}

\subsection{The limit operator}\label{ss:limitA}

\begin{prop}\label{limA}
For all data~\ref{D1}--\ref{D4} the construction of
Section~\ref{ss:scheme} has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The operators \(\widehat\tau_n\) converge in norm to a quasinilpotent
operator \(Q\) with \(\DD_{s_0}^\omega(Q)<\eps\) and
\(\DD_s^\omega(Q)<\infty\) for all \(s>0\). The operators \(Q\) and
\(Q^*\) are transitive.
\item The operators \(A_n\) converge strongly-\(*\) to an operator \(A\)
which commutes with \(Q\), and \(\nn A\le1+\eps\). If \(\beta<\infty\),
then \(A\) is invertible, \(A_n^{-1}\to A^{-1}\) strongly-\(*\) and
\(\nn{A^{-1}}\le\beta\). Moreover, for all \(n\) and all
\(c\in\mathcal C_n\),
\begin{equation}\label{Pcontrol}
 \nn{(A^c-A_n^c)P_n}\le2^{1-n},\qquad\nn{P_n(A^c-A_n^c)}\le2^{1-n},
 \qquad\nn{h_n(Q)^c-A_n^c}\le2^{-n}.
\end{equation}
\item \(\nn{[P_n,L]}\to0\) for every operator \(L\) in the
\(\mathrm C^*\)-algebra \(\mathrm C^*(I,A,Q)\) generated by \(I\), \(A\)
and \(Q\).
\item \(\sigma(A)\subseteq\Sigma\).
\item Let \(n\) be an extension step, and consider \(v_n\) as a unit vector
in \(\C^{\ell_{n+1}}\) which is orthogonal to \(\C^{\ell_n}\). Then
\(D_nv_n=0\) and
\begin{equation}\label{approxeig}
 \max\bigl\{\nn{Av_n-\lambda_nv_n},
       \nn{A^*v_n-\overline{\lambda_n}v_n}\bigr\}\le2^{2-n}.
\end{equation}
The vectors \(v_n\) are orthonormal. Consequently every limit of a
subsequence of \((\lambda_n)\) belongs to \(\sigma_{\ess}(A)\).
\end{enumerate}
\end{prop}

By~\eqref{Pcontrol} the operators \(h_n(Q)\), which belong to \(\alg(Q)\),
converge strongly-\(*\) to \(A\). They do not converge in norm, unless
\(\sigma(A)=\{1\}\).

\begin{proof}
(a) The relations~\eqref{step}, \eqref{hatstep} and~\eqref{Qdef} hold as
in Section~\ref{limit}. So \(Q=\lim\widehat\tau_n\) exists in norm, and
\(\nn{Q-D_n}\le\Delta_n\). The proof in Section~\ref{ss:decay} gives the
decay and the quasinilpotence. The proof in Section~\ref{ss:transitive}
shows that \(Q\) and \(Q^*\) are transitive. Here the conversion and the
extension steps are the steps which are not separation steps, and we use
Lemma~\ref{conv}(c) and Lemma~\ref{ext}(e).

(b) Let \(c=1\), or \(c=-1\) if \(\beta<\infty\). By~\eqref{stage} the
sequence \((A_n^c)\) is bounded. For \(x\in P_mH\) and \(n\ge m\),
Lemma~\ref{Anlemma}(b) gives \(\nn{(A_{n+1}^c-A_n^c)x}\le2^{-n}\nn x\),
since \(P_m\le P_n\). The same holds for the adjoints. The union of the
subspaces \(P_mH\) is dense. So \((A_n^c)\) converges strongly-\(*\). Let
\(A\) be the limit of \((A_n)\). A product of bounded strongly convergent
sequences converges strongly to the product of the limits. Hence, if
\(\beta<\infty\), the limit of \((A_n^{-1})\) is the inverse of \(A\), and
in all cases \(A_n^c\to A^c\) strongly-\(*\) for every \(c\) in every set
\(\mathcal C_m\). The bounds for the norms follow from~\eqref{stage}. Since
\(A_n\) commutes with \(\widehat\tau_n\), the operator \(A\) commutes with
\(Q\).

Let \(c\in\mathcal C_n\). Then \(c\in\mathcal C_k\) and \(P_n\le P_k\) for
\(k\ge n\). We sum the estimates of Lemma~\ref{Anlemma}(b) over
\(k\ge n\) and obtain the first two estimates in~\eqref{Pcontrol}. For the
third one, note that \(\delta_l\le2^{-l-4}\gamma_n\) for \(l\ge n\), and
therefore \(\nn{Q-\widehat\tau_n}\le\Delta_n<\gamma_n\).
So~\eqref{gamman} applies to \(X=Q\).

(c) The projection \(P_n\) commutes with \(A_n\) and with \(D_n\).
By~\eqref{Pcontrol} with \(c=1\) we have \(\nn{[P_n,A]}\le2^{2-n}\), and
\(\nn{[P_n,Q]}\le2\Delta_n\). Since \(P_n\) is self-adjoint, the same
bounds hold for \(A^*\) and \(Q^*\). The assertion follows for polynomials
in \(A,A^*,Q,Q^*\) by the product rule for commutators, and then by
approximation in norm.

(d) Let \(\zeta\notin\Sigma\), and take \(j\) with \(\zeta\in F_j\).
By~\eqref{stageR}, the operators \(\zeta I-A_n\) and their adjoints are
bounded below by \(1/M_j\) for all \(n\ge n_j\). Both lower bounds pass to
the strong-\(*\) limit. So \(\zeta I-A\) is injective and has closed and
dense range, and \(\zeta\notin\sigma(A)\).

(e) On \(\C^{\ell_{n+1}}\) the operator \(D_n\) acts as
\(\Psi_n(\tau_n)=\diag(\tau_n,0)\), and so \(D_nv_n=0\). The operator
\(A_{n+1}\) acts on \(\C^{\ell_{n+1}}\) as \(X=h_{n+1}(\tau_{n+1})\). By
Lemma~\ref{ext}(c) and~(d) we have \(\nn{X-Z_n}<\eta_n\) and
\(\nn{Z_nv_n-\lambda_nv_n}=\nn{Y_nv_n-\lambda_nv_n}<\eta_n\). Hence
\(\nn{A_{n+1}v_n-\lambda_nv_n}<2\eta_n\le2^{1-n}\). Since
\(v_n\in P_{n+1}H\), \eqref{Pcontrol} at level \(n+1\) gives
\(\nn{Av_n-A_{n+1}v_n}\le2^{-n}\). The adjoints are estimated in the same
way. This proves~\eqref{approxeig}. The vectors \(v_n\) belong to the
mutually orthogonal subspaces \(\C^{\ell_{n+1}}\ominus\C^{\ell_n}\).

Let \(\lambda\) be the limit of a subsequence of \((\lambda_n)\). Along
this subsequence \((A-\lambda I)v_n\to0\). Every compact operator maps the
orthonormal vectors \(v_n\) to a sequence which tends to zero in norm. So
\(A-\lambda I\) has no left inverse modulo the compact operators, and
\(\lambda\in\sigma_{\ess}(A)\).
\end{proof}

Notice that \(A_nv_n=v_n\), because \(D_nv_n=0\). So, if some subsequence
of \((\lambda_n)\) has a limit different from \(1\), then \((A_n)\) does
not converge to \(A\) in norm.

\subsection{Approximation by powers}\label{ss:powersA}

We use the notation \(\nn Y_L=\nn{LY^{(m)}L^{-1}}\) of
Section~\ref{secgraph}.

\begin{prop}\label{powersA}
Let \(q\in\QQ\) and \(\varsigma\in\{1,-1\}\), where \(\varsigma=1\) in the one-sided mode.
Let \(i\) run through the infinitely many conversion steps with
\((q_i,\varsigma_i)=(q,\varsigma)\). Then
\begin{equation}\label{Aq}
 A^{\varsigma c_i}\longrightarrow q(Q)\ \text{ strongly-\(*\)},\qquad
 \nn{Q(A^{\varsigma c_i}-q(Q))}\longrightarrow0 ,
\end{equation}
and for all \(m\ge1\) and all invertible
\(L\in M_m(\mathrm C^*(I,A,Q))\)
\begin{equation}\label{Aopt}
 \lim_{i\to\infty}\nn{A^{\varsigma c_i}}_L=\max\{1,\nn{q(Q)}_L\}.
\end{equation}
\end{prop}

\begin{proof}
Let \(i\) be any conversion step, and let \(c=\varsigma_ic_i\). Then
\(c\in\mathcal S_n\subseteq\mathcal C_n\) for all \(n>i\).

\smallskip\noindent\emph{Step 1. The structure of \(A^c\).} For \(n>i\)
let
\[
 Z_{n,i}=
 \begin{cases}
 \iota_n(Y_n^c)&\text{if \(n\) is an extension step},\\
 J_n&\text{otherwise}.
 \end{cases}
\]
We claim that
\begin{align}
 A^c&=P_iq_i(D_i)P_i+Z_i'+E_i',
 & Z_i'&=\iota_i(B_i)+\sum_{n>i}Z_{n,i},\label{Ablocks}\\
 \nn{E_i'}&\le2^{1-i},
 & 1\le\nn{Z_i'}&\le\max\{1,\abs{q_i(0)}\}+2^{-i} ,\label{Aup}
\end{align}
where the sum converges strongly. Indeed, \(h_{i+1}=h_i\), and so
\(A_{i+1}^c\) is the orthogonal direct sum of copies of
\(h_i(\tau_{i+1})^c\) and of the identity on \((I-P_{i+1})H\).
By~\eqref{convB} and~\ref{E2},
\[
 \bigl\|A_{i+1}^c-P_iq_i(D_i)P_i-\iota_i(B_i)-(I-P_{i+1})\bigr\|<2^{-i}.
\]
Here we have used that the operator which acts as
\(\diag(q_i(\tau_i),0)\) on every copy of the block at level \(i+1\), and
as zero elsewhere, is \(\widehat{q_i(\tau_i)}=P_iq_i(D_i)P_i\). Now
\(I-P_{i+1}\) is the strong sum of the projections \(J_n\), \(n>i\). For
\(n>i\) we add the differences \(A_{n+1}^c-A_n^c\), which are given
by~\eqref{layer}. At an extension step, \(\iota_n(Y_n^c-I)\) replaces
\(J_n=\iota_n(I)\) by \(\iota_n(Y_n^c)\). Since \(A_n^c\to A^c\) strongly,
this proves~\eqref{Ablocks}, with an error of norm at most
\(2^{-i}+\sum_{n>i}2^{-n}=2^{1-i}\). The summands of \(Z_i'\) act on the
mutually orthogonal subspaces \(J_iH\) and \(J_nH\), \(n>i\), and they
vanish on \(P_iH\). So the series converges strongly, and \(\nn{Z_i'}\) is
the supremum of the norms of the summands. The upper bound
in~\eqref{Aup} follows from~\eqref{convB} and~\eqref{Ypowers}. The lower
bound holds because \(Z_{n,i}=J_n\ne0\) at the conversion steps \(n>i\).

\smallskip\noindent\emph{Step 2. Proof of~\eqref{Aq}.} Now let
\((q_i,\varsigma_i)=(q,\varsigma)\) and \(i\to\infty\). We have \(q(D_i)\to q(Q)\) in norm,
and the operators in~\eqref{Ablocks} are bounded. Since \(P_i\to I\)
strongly and \(Z_i'=Z_i'(I-P_i)=(I-P_i)Z_i'\), the operators \(Z_i'\) and
their adjoints tend to zero strongly. This gives the strong-\(*\)
convergence. Moreover \(D_i(I-P_i)=0\). Hence \(D_iZ_i'=0\) and
\(D_iP_iq(D_i)P_i=D_iq(D_i)\), and therefore
\[
 Q\bigl(A^{\varsigma c_i}-q(Q)\bigr)
 =(Q-D_i)\bigl(A^{\varsigma c_i}-E_i'\bigr)+QE_i'+D_iq(D_i)-Qq(Q).
\]
All the terms on the right tend to zero in norm.

\smallskip\noindent\emph{Step 3. \(Z_i'\) almost commutes with
\(\mathrm C^*(I,A,Q)\).} We claim that \(\nn{[Z_i',L]}\to0\) as
\(i\to\infty\), for every \(L\in\mathrm C^*(I,A,Q)\), where \(i\) runs
through all the conversion steps. Since \(D_iZ_i'=Z_i'D_i=0\) and the
same holds for \(D_i^*\), we have \(\nn{[Z_i',Q]}\le2\nn{Z_i'}\Delta_i\),
and likewise for \(Q^*\). Next we apply~\eqref{layer} with \(c=1\) from
step \(i\) onwards. As in Step~1 this gives
\[
 \Bigl\|A-P_iA_iP_i-\sum_{n\ge i}T_n\Bigr\|\le2^{1-i},\qquad
 T_n=
 \begin{cases}
 \iota_n(Y_n)&\text{if \(n\) is an extension step},\\
 J_n&\text{otherwise}.
 \end{cases}
\]
The operator \(P_iA_iP_i+\sum_{n\ge i}T_n\) commutes with \(Z_i'\). Indeed,
\(T_i=J_i\), because step \(i\) is a conversion step, and on each of the
subspaces \(J_nH\), \(n>i\), the two operators are \(\iota_n(Y_n)\) and
\(\iota_n(Y_n^c)\), or both are equal to \(J_n\). The commutator of its
adjoint with \(Z_i'\) is the orthogonal sum of the operators
\(\iota_n([Y_n^*,Y_n^c])\) over the extension steps \(n>i\), and its norm
is at most \(2^{-i}\) by~\eqref{almostnormal}. So \(\nn{[Z_i',A]}\) and
\(\nn{[Z_i',A^*]}\) tend to zero. Since the operators \(Z_i'\) are bounded,
the claim follows as in the proof of Proposition~\ref{limA}(c).

\smallskip\noindent\emph{Step 4. Proof of~\eqref{Aopt}.} Let \(m\ge1\), and
let \(L\in M_m(\mathrm C^*(I,A,Q))\) be invertible. Step~3 and
Proposition~\ref{limA}(c) apply to every entry of \(L\). Write
\(P=P_i^{(m)}\). By~\eqref{Ablocks}, as \(i\to\infty\) with
\((q_i,\varsigma_i)=(q,\varsigma)\),
\[
 L\bigl(A^{\varsigma c_i}\bigr)^{(m)}L^{-1}
 =P\,Lq(Q)^{(m)}L^{-1}P+(Z_i')^{(m)}+o(1)
\]
in norm. The first term on the right vanishes on the range of \(I-P\) and
has its range in the range of \(P\). For the second term it is the other
way round. So the norm of the sum is the maximum of the two norms. The
norms \(\nn{P\,Lq(Q)^{(m)}L^{-1}P}\) are at most \(\nn{q(Q)}_L\), and they
tend to \(\nn{q(Q)}_L\), because \(P\to I\) strongly. Finally
\(\abs{q(0)}\le\nn{q(Q)}_L\) by spectral mapping, since
\(\sigma(q(Q))=\{q(0)\}\). So~\eqref{Aup} gives~\eqref{Aopt}.
\end{proof}

We now pass from the operators \(q(Q)\) to a larger algebra.

\begin{prop}\label{bigalg}
Suppose that \(1\) is the limit of a subsequence of \((\lambda_n)\). Let
\(\mathcal B\) be the norm-closed unital algebra generated by \(A\) and
\(Q\) if \(\beta=\infty\), and by \(A\), \(A^{-1}\) and \(Q\) if
\(\beta<\infty\). Let \(X\in\mathcal B\) and \(\varsigma\in\{1,-1\}\), where
\(\varsigma=1\) in the one-sided mode. There are conversion steps
\(i_1<i_2<\cdots\) with \(\varsigma_{i_j}=\varsigma\) such that the integers
\(k_j=c_{i_j}\) satisfy
\begin{gather}
 A^{\varsigma k_j}\longrightarrow X\ \text{ strongly-\(*\)},\qquad
 \nn{Q(A^{\varsigma k_j}-X)}\longrightarrow0,\label{bigalg1}\\
 \lim_{j\to\infty}\nn{A^{\varsigma k_j}}_L=\max\{1,\nn X_L\}\label{bigalg2}
\end{gather}
for all \(m\ge1\) and all invertible \(L\in M_m(\mathrm C^*(I,A,Q))\).
The integers \(k_j\) increase strictly, and every positive integer divides
\(k_j\) for all large \(j\). The same assertions hold for \(\alpha A\) in
place of \(A\). In particular the operators \((\alpha A)^k\) and their
adjoints are hypertransitive for every \(k\ge1\), and in the two-sided
mode for every non-zero integer \(k\).
\end{prop}

\begin{proof}
\emph{Step 1. A class of operators.} For every \(m\ge1\) the invertible
elements of \(M_m(\mathrm C^*(I,A,Q))\) form a separable metric space. So
there is a sequence \(L_1',L_2',\ldots\) of invertible elements of these
algebras, with \(L_1'=I\) at the level \(m=1\), which contains a dense
subset of the invertible elements at every level. Let \(\mathcal T_\varsigma\) be
the set of all operators \(X\) for which there are conversion steps
\(i_1<i_2<\cdots\) with \(\varsigma_{i_j}=\varsigma\) such that~\eqref{bigalg1} holds,
and~\eqref{bigalg2} holds for every \(L=L_r'\). For such a sequence the
powers \(A^{\varsigma k_j}\) are bounded, since \(L_1'=I\). As \(L'\to L\) the norms
\(\nn Y_{L'}\) tend to \(\nn Y_L\) uniformly for \(Y\) in bounded sets. So
the sequence then satisfies~\eqref{bigalg2} for all invertible \(L\) at
all levels. Every \(k_j=c_{i_j}\) is divisible by \(i_j!\), and the
exponents \(c_i\) increase strictly. By Proposition~\ref{powersA},
\(q(Q)\in\mathcal T_\varsigma\) for every \(q\in\QQ\).

\smallskip\noindent\emph{Step 2. A closure property.} Let
\(X_n\in\mathcal T_\varsigma\), and suppose that
\begin{equation}\label{closure}
 X_n\longrightarrow X\ \text{ strongly-\(*\)},\qquad
 \nn{Q(X_n-X)}\longrightarrow0,\qquad
 \nn{X_n}_{L_r'}\longrightarrow\nn X_{L_r'}\quad(r\ge1).
\end{equation}
Then \(X\in\mathcal T_\varsigma\). Indeed, for \(n=1,2,\ldots\) we choose
successively a conversion step \(i(n)>i(n-1)\) from the sequence which
belongs to \(X_n\), such that the exponent \(k=c_{i(n)}\) satisfies
\begin{gather*}
 \nn{(A^{\varsigma k}-X_n)e_r}+\nn{(A^{\varsigma k}-X_n)^*e_r}<\frac1n\quad(r<n),\qquad
 \nn{Q(A^{\varsigma k}-X_n)}<\frac1n,\\
 \bigl|\nn{A^{\varsigma k}}_{L_r'}-\max\{1,\nn{X_n}_{L_r'}\}\bigr|<\frac1n
 \quad(r\le n).
\end{gather*}
The condition for \(r=1\) shows that these powers are bounded. So they
converge to \(X\) strongly-\(*\), and the other conditions give the rest.
In particular \(\mathcal T_\varsigma\) is closed in the operator norm. By Step~1
it contains \(\alg(Q)\), because the operators \(q(Q)\), \(q\in\QQ\), are
dense in \(\alg(Q)\).

\smallskip\noindent\emph{Step 3. Polynomials in \(A\), \(A^{-1}\) and
\(Q\).} Let \(p(z,w)\) be a polynomial in \(z\) and \(w\) if
\(\beta=\infty\), and a polynomial in \(z\), \(z^{-1}\) and \(w\) if
\(\beta<\infty\). Put
\[
 X=p(A,Q),\qquad X_n=p(h_n(Q),Q).
\]
Then \(X_n\in\alg(Q)\), since \(h_n(Q)^{-1}=(1/h_n)(Q)\). We show
that~\eqref{closure} holds. By the last estimate in~\eqref{Pcontrol}, for
\(c=\pm1\), and by \(\nn{Q-D_n}\to0\) we have
\(\nn{X_n-p(A_n,D_n)}\to0\). The projection \(P_n\) reduces \(A_n\) and
\(D_n\), which act as \(I\) and \(0\) on the range of \(I-P_n\). Hence
\[
 p(A_n,D_n)=P_n\,p(A_n,D_n)P_n+p(1,0)(I-P_n).
\]
On \(P_nH\) we compare \(p(A_n,D_n)\) with \(X\). For a product of factors
\(F_1,\ldots,F_r\) taken from \(A\), \(A^{-1}\) and \(Q\), and the
corresponding factors \(G_1,\ldots,G_r\) taken from \(A_n\), \(A_n^{-1}\)
and \(D_n\), we have
\[
 (F_1\cdots F_r-G_1\cdots G_r)P_n
 =\sum_{k=1}^rF_1\cdots F_{k-1}\,(F_k-G_k)P_n\,G_{k+1}\cdots G_r ,
\]
because \(P_n\) commutes with the \(G_k\). By~\eqref{Pcontrol} and
\(\nn{Q-D_n}\to0\) the norms \(\nn{(F_k-G_k)P_n}\) tend to zero, and all
the factors are bounded. Thus
\begin{equation}\label{Xn}
 X_n=P_nXP_n+p(1,0)(I-P_n)+o(1)
\end{equation}
in operator norm. Since \(P_n\to I\) strongly, \(X_n\to X\)
strongly-\(*\). Moreover \(\nn{Q(I-P_n)}=\nn{(Q-D_n)(I-P_n)}\to0\) and
\(QX=XQ\). So~\eqref{Xn} gives \(\nn{Q(X_n-X)}\to0\).

We claim that \(p(1,0)\in\sigma(X)\). By assumption there is a sequence of
extension steps \(n\) along which \(\lambda_n\to1\).
By~\eqref{approxeig}, \(Av_n-\lambda_nv_n\to0\) and, if \(\beta<\infty\),
\(A^{-1}v_n-\lambda_n^{-1}v_n\to0\). Moreover
\(\nn{Qv_n}=\nn{(Q-D_n)v_n}\to0\). Hence \((X-p(1,0)I)v_n\to0\) along
this sequence, and the claim follows.

Let \(L=L_r'\) at the level \(m\), and write \(P=P_n^{(m)}\).
By~\eqref{Xn} and Proposition~\ref{limA}(c),
\[
 LX_n^{(m)}L^{-1}=P\,LX^{(m)}L^{-1}P+p(1,0)(I-P)+o(1).
\]
The norm of the sum of the first two terms is the maximum of their norms,
and \(\abs{p(1,0)}\le\nn X_L\) by the claim. So
\(\limsup_n\nn{X_n}_L\le\nn X_L\). The reverse inequality for the lower
limit follows from the strong convergence. This proves~\eqref{closure},
and \(X\in\mathcal T_\varsigma\) by Step~2.

\smallskip\noindent\emph{Step 4. Conclusion.} The operators \(p(A,Q)\) of
Step~3 are dense in \(\mathcal B\), and \(\mathcal T_\varsigma\) is norm closed.
So \(\mathcal B\subseteq\mathcal T_\varsigma\). This proves the assertions for
\(A\).

Now consider \(\alpha A\). The algebras \(\mathcal B\) and
\(\mathrm C^*(I,A,Q)\) do not change if \(A\) is replaced by
\(\alpha A\). Let \((k_j)\) be a sequence as above. By~\eqref{alphac},
\[
 \nn{(\alpha A)^{\varsigma k_j}-A^{\varsigma k_j}}=\abs{\alpha^{k_j}-1}\,\nn{A^{\varsigma k_j}}
 \longrightarrow0 ,
\]
since the powers \(A^{\varsigma k_j}\) are bounded. So~\eqref{bigalg1}
and~\eqref{bigalg2} hold for \(\alpha A\) as well.

Finally let \(x\ne0\) and \(k\ge1\). We apply the result to the operators
\(X=p(Q)\), where \(p\) is a polynomial. The exponents \(k_j\) are
multiples of \(k\) for large \(j\). So the closure of the orbit of \(x\)
under \((\alpha A)^{\varsigma k}\) contains the vectors \(p(Q)x\), and these are
dense because \(Q\) is transitive. The closure of the orbit of \(x\) under
the adjoint of \((\alpha A)^{\varsigma k}\) contains the vectors \(p(Q)^*x\), which
are dense because \(Q^*\) is transitive.
\end{proof}

\subsection{Proof of Theorem~\ref{mF}}\label{ss:proofF}

Let \(\varrho\) and \(\Sigma\) be as in Theorem~\ref{mF}. Choose
\(\alpha\in\Sigma\cap\mathbb T\), and let
\(\Sigma'=\overline\alpha\,\Sigma\). This set contains \(1\), and it
satisfies~\eqref{prescribe} as well. We apply the construction of
Section~\ref{ss:scheme} in the one-sided mode to the following data. In
\ref{D1} we take \(\Sigma'\) and \(\alpha\), and in~\ref{D2} we take
\(\beta=1/\varrho\). For~\ref{D3} let
\[
 t_j=\frac{1-\varrho}{16j},\qquad
 \pi_j(z)=\max\{\abs z,\varrho+t_j\}\frac z{\abs z},\qquad
 \Sigma_j=\pi_j(\Sigma').
\]
The map \(\pi_j\) moves the points of the annulus
\(\{\varrho\le\abs z<\varrho+t_j\}\) radially to the circle of radius
\(\varrho+t_j\) and fixes the other points. So \(\Sigma_j\) is a compact
connected subset of \(\overline\D\) which contains \(1\), every point of
\(\Sigma_j\) has distance at most \(t_j<1/(8j)\) from \(\Sigma'\), and
\(\abs z\ge\varrho+t_j>1/\beta\) on \(\Sigma_j\). Choose points
\(\zeta_j\in\Sigma'\) such that every tail of the sequence \((\zeta_j)\)
is dense in \(\Sigma'\). The targets of the group \(j\) are the
\(1+j^2\) points
\begin{equation}\label{targets}
 \pi_j(\zeta_j),\qquad
 (\varrho+t_j)\exp(2\pi\ii k/j^2)\quad(0\le k<j^2).
\end{equation}
They belong to \(\Sigma_j\), because \(\varrho\mathbb T\subseteq\Sigma'\).
The set of the limits of the subsequences of \((\lambda_n)\) is exactly
\(\Sigma'\). The first target in each group suffices for this. The others
will be used in Section~\ref{inversecalc}.

Let \(A\) and \(Q\) be the operators given by the construction. We show
that \(\alpha A\) and \(Q\) have the properties in Theorem~\ref{mF}. The
decay of \(Q\) is Proposition~\ref{limA}(a).

\smallskip\noindent\emph{Part}~(i). By Proposition~\ref{limA}(d)
and~(e),
\(\Sigma'\subseteq\sigma_{\ess}(A)\subseteq\sigma(A)\subseteq\Sigma'\).
Hence \(\sigma(\alpha A)=\sigma_{\ess}(\alpha A)=\Sigma\). By
Proposition~\ref{limA}(b), \(\nn{\alpha A}\le1+\eps\) and
\(\nn{(\alpha A)^{-1}}\le1/\varrho\). The inner circle belongs to the
spectrum, so \(\nn{(\alpha A)^{-1}}\ge r(A^{-1})=1/\varrho\). Let
\(\lambda\in\Sigma\). Then \(\overline\alpha\lambda\) is the limit of a
subsequence of \((\lambda_n)\), and the corresponding vectors \(v_n\)
of~\eqref{approxeig} form the required orthonormal sequence.

\smallskip\noindent\emph{Part}~(ii) is Proposition~\ref{bigalg}, which
applies because \(1\in\Sigma'\) is the limit of a subsequence of
\((\lambda_n)\).

\smallskip\noindent\emph{Part}~(iii). By~(i), the operator
\(C=\varrho(\alpha A)^{-1}\) is a contraction, and its spectrum contains
the unit circle. By the theorem of Brown, Chevreau and
Pearcy~\cite[Corollary~1.2]{BCP}, \(C\) has a non-trivial closed invariant
subspace. This subspace is invariant under all the negative powers of
\(\alpha A\). By~(ii) with \(X=I\) there are integers \(k_j\to\infty\) with
\((\alpha A)^{k_j}\to I\) strongly-\(*\). Since
\(C^{k_j}(\alpha A)^{k_j}=\varrho^{k_j}I\), we have
\[
 \nn{C^{k_j}x}\le\nn{x-(\alpha A)^{k_j}x}+\varrho^{k_j}\nn x
 \longrightarrow0
\]
for every vector \(x\). The sequence \((\nn{C^nx})\) is decreasing, so
\(C^nx\to0\). The same argument applies to \(C^*\). \qed

\medskip
The factorisation in the proof of Proposition~\ref{inverseH} below gives a
second proof of the intransitivity in~(iii), which does not use the theorem
of Brown, Chevreau and Pearcy; see the end of Section~\ref{inversecalc}.

\subsection{Proof of Theorem~\ref{mG}}\label{ss:proofG}

\emph{Necessity.} Let \(A\) be a hypertransitive operator on a Hilbert
space. Its spectral radius is one by~\cite[Theorem~2.1]{JKP}. So
\(\sigma(A)\) is a compact subset of \(\overline\D\) which meets
\(\mathbb T\). That \(\sigma(A)\) meets \(\mathbb T\) also follows from a
classical theorem of Kitai~\cite{Kitai}: every connected component of the
spectrum of a hypercyclic operator meets the unit circle;
see~\cite[Theorem~5.6]{GEP}. If \(\sigma(A)\) were the union of two
disjoint non-empty
closed sets, the range of the corresponding Riesz projection would be a
non-trivial closed invariant subspace of \(A\). Hence \(\sigma(A)\) is
connected. If \(A\) is invertible and \(A^{-1}\) is hypertransitive as
well, then \(r(A^{-1})=1\), and therefore
\(\sigma(A)\subseteq\mathbb T\).

\smallskip\noindent\emph{Sufficiency.} Let \(\Sigma\) be a compact
connected subset of \(\overline\D\) which meets \(\mathbb T\). Choose
\(\alpha\in\Sigma\cap\mathbb T\), let
\(\Sigma'=\overline\alpha\,\Sigma\), and choose points
\(\zeta_j\in\Sigma'\) such that every tail of the sequence \((\zeta_j)\)
is dense in \(\Sigma'\). We apply the construction of
Section~\ref{ss:scheme} to the following data. In~\ref{D1} we take
\(\Sigma'\) and \(\alpha\). In~\ref{D3} we take \(\Sigma_j=\Sigma'\) for
all \(j\), and the group \(j\) has the single target \(\zeta_j\). In
case~(a) we take \(\beta=\infty\) and the one-sided mode. In case~(b),
where \(\Sigma\subseteq\mathbb T\), we take \(\beta=1+\eps\) and the
two-sided mode. The conditions in~\ref{D3} and~\ref{D4} are satisfied.

Let \(A\) and \(Q\) be the operators given by the construction. The set of
the limits of the subsequences of \((\lambda_n)\) is \(\Sigma'\), and it
contains \(1\). As in the proof of Theorem~\ref{mF},
Proposition~\ref{limA} gives
\[
 \sigma(\alpha A)=\sigma_{\ess}(\alpha A)=\Sigma,\qquad
 \nn{\alpha A}\le1+\eps,
\]
and \(\nn{(\alpha A)^{-1}}\le1+\eps\) in case~(b). The assertions about the
powers of \(\alpha A\) are contained in Proposition~\ref{bigalg}, with
\(L=I\). In case~(b) the proposition is applied with \(\varsigma=1\) and with
\(\varsigma=-1\). \qed

\medskip
Proposition~\ref{bigalg} gives more than is stated in Theorem~\ref{mG}:
the sequences \((k_j)\) can be chosen so that
also~\eqref{bigalg1} and~\eqref{bigalg2} hold. In case~(a) the operator
\(A\) is invertible if \(0\notin\Sigma\). If, in addition, \(\Sigma\) is
not contained in \(\mathbb T\), then \(A^{-1}\) is not hypertransitive, by
the necessity part of~(b).

\begin{cor}\label{groups}
Let \(\Sigma\) and \(A\) be as in Theorem~\ref{mG}, and suppose that zero
belongs to the unbounded component of \(\C\setminus\Sigma\). Then there is
an operator \(G\), given by the holomorphic functional calculus of \(A\),
such that \(\e^G=A\), and for every \(t>0\) the operator \(\e^{tG}\) and its
adjoint are hypertransitive. In case~\textup{(b)}, where \(\Sigma\) is a
single point or a proper closed arc of \(\mathbb T\), they are
hypertransitive for every real \(t\ne0\).
\end{cor}

\begin{proof}
The unbounded component of \(\C\setminus\Sigma\) is open and connected, and
it contains zero. So there is a simple arc from zero to infinity in the
Riemann sphere which does not meet \(\Sigma\). The complement of this arc
is a simply connected domain which contains \(\Sigma\) and does not contain
zero. It therefore carries a holomorphic branch of the logarithm. Let
\(G\) be the value of this function at \(A\). Then \(\e^G=A\).

Consider the norm-continuous semigroup \((\e^{tG})_{t\ge0}\). Every non-zero
vector is hypercyclic for this semigroup, because its orbit under
\(\e^G=A\) is dense. By the theorem of Conejero, M\"uller and
Peris~\cite[Theorem~2.3]{CMP}, the same vector is hypercyclic for each
single operator \(\e^{tG}\), \(t>0\). The same argument applies to the
semigroup \((\e^{tG^*})_{t\ge0}\), because \(A^*\) is hypertransitive, and
in case~(b) to the semigroups generated by \(-G\) and \(-G^*\), because
\(A^{-1}\) and its adjoint are hypertransitive.
\end{proof}

In case~(b) let \(\Sigma=\{\e^{\ii u}:u_1\le u\le u_2\}\), where
\(0<u_2-u_1<2\pi\). The logarithm can be chosen such that
\(\sigma(G)=\ii[u_1,u_2]\), and then, by the spectral mapping theorem,
\[
 \sigma(\e^{tG})=\{\e^{\ii tu}:u_1\le u\le u_2\}\qquad(t\in\R).
\]
So \((\e^{tG})_{t\in\R}\) is a norm-continuous group of operators which,
apart from the identity, are all hypertransitive together with their
adjoints, and the spectrum of \(\e^{tG}\) is the whole unit circle as soon
as \(\abs t(u_2-u_1)\ge2\pi\). The semigroup of~\cite[Theorem~E]{KL} is a
norm-continuous contraction semigroup whose generator has the spectrum
\(\ii[-\pi/t_0,\pi/t_0]\). Its operators are transitive for
\(0<t<t_0\) and intransitive for \(t\ge t_0\). There the invariant
subspaces for \(t\ge t_0\) are given by the theorem of Brown, Chevreau and
Pearcy, which applies to contractions only.

\subsection{Complements}

In this subsection \(A\) and \(Q\) are the operators of
Theorem~\ref{mF}, as constructed in Section~\ref{ss:proofF}. So
\(A=\alpha A'\), where \(A'\) is the limit operator of
Section~\ref{ss:scheme}.

\smallskip\noindent\emph{Essential norms.} In the notation of
Proposition~\ref{essential},
\[
 \nn X_{\ess}=\nn X,\qquad \nn{[I_n,X]}\longrightarrow0
 \qquad (X\in\mathrm C^*(I,A,Q)).
\]
It suffices to prove this for \(A'\) in place of \(A\). Let
\(X=p(A',Q)\), where \(p\) is a polynomial in four non-commuting variables,
which stand for the two operators and their adjoints, and let
\(X_n=p(A_n,D_n)\). As in Step~3 of the proof of
Proposition~\ref{bigalg},
\[
 \nn{(X-X_n)P_n}+\nn{P_n(X-X_n)}\longrightarrow0 .
\]
Here one uses both estimates in~\eqref{Pcontrol}, the second one for the
adjoints. The projection \(I_n\le P_n\) commutes with \(X_n\). This proves
the assertion about the commutators. Moreover
\(\nn{X_nI_n}=\nn{X_nP_n}\), because \(X_nP_n\) is an orthogonal direct
sum of copies of the matrix by which \(X_n\) acts on \(\C^{\ell_n}\), and
\(\nn{X_nP_n}\to\nn X\), because \(\nn{(X-X_n)P_n}\to0\) and
\(P_n\to I\) strongly. A unit vector in
\(\C^{\ell_n}\) at which \(X_nI_n\) attains its norm can be placed in
infinitely many mutually orthogonal copies of the block at level \(n\),
because of the later separation steps. Applying \(X\) to this orthonormal
sequence, we see that \(\nn X_{\ess}\ge\nn{X_nI_n}-\nn{(X-X_n)P_n}\). We
let \(n\to\infty\), and then use the density of the operators \(p(A',Q)\).
The same argument works at each matrix level. So the limits of the norms in
Theorem~\ref{mF}(ii) also hold for the essential norms. All this applies to
the operators of Theorem~\ref{mG} as well.

\smallskip\noindent\emph{Algebras of positive powers.} Write
\(\mathcal W(S)\) for the closure of the polynomials in \(S\) in the
weak operator topology. For \(k\ge1\),
\[
 \mathcal W(A^{-1})\subsetneq\mathcal W(A^k)=\mathcal W(Q).
\]
Indeed, by Proposition~\ref{limA}(b) and~\eqref{Pcontrol} the operators
\(h_n(Q)\) and \(h_n(Q)^{-1}\), which belong to \(\alg(Q)\), converge
strongly-\(*\) to \(A'\) and to \(A'^{-1}\). So \(A\) and \(A^{-1}\) belong
to \(\mathcal W(Q)\). Conversely, Theorem~\ref{mF}(ii) with \(X=Q\) and
the divisibility of the exponents by \(k\) show that
\(Q\in\mathcal W(A^k)\). The inclusion is strict, since \(A^{-1}\) is
intransitive and \(A^k\) is transitive. In particular, for every non-zero
integer \(l\) the only closed hyperinvariant subspaces of \(A^l\) are the
trivial ones, since the transitive operator \(Q\) commutes with \(A^l\).

\smallskip\noindent\emph{Invariant subspaces of the inverse.} For a
closed subspace \(\mathcal L\) consider the set of all integers \(j\) with
\(A^{-j}\mathcal L\subseteq\mathcal L\). It is closed under addition and
contains \(0\). By~\cite[Corollary~2.8]{BO3}, which applies because all the
operators \(A^k\), \(k\ge1\), are transitive and \(A^{-1}\) is intransitive,
the sets which are obtained in this way from the non-trivial closed subspaces
\(\mathcal L\) are exactly the subsets of \(\N_0\) which contain \(0\) and are
closed under addition. For instance, there is a closed subspace which is
invariant under \(A^{-2}\) and \(A^{-3}\), but not under \(A^{-1}\).
Writing \(\operatorname{Lat}S\) for the family of the closed invariant
subspaces of \(S\), we obtain for \(i,j\ge1\)
\[
 \operatorname{Lat}A^{-i}\subseteq\operatorname{Lat}A^{-j}
 \quad\Longleftrightarrow\quad i\text{ divides }j .
\]
Indeed, for the necessity one takes a subspace \(\mathcal L\) which belongs to the
set \(i\N_0\), and the sufficiency is clear.

\subsection{The algebra of the inverse}\label{inversecalc}

Let \(A\) be the operator of Theorem~\ref{mF}, as constructed in
Section~\ref{ss:proofF}, and let \(C=\varrho A^{-1}\). We describe the
weakly closed algebra \(\mathcal W(A^{-1})=\mathcal W(C)\). If
\(\Sigma\) is the closed annulus, we can
apply~\cite[Proposition~6.1]{BO3} directly. Indeed, \((C^*)^n\to0\)
strongly, and the orthonormal sequences of Theorem~\ref{mF}(i) give
simultaneous approximate eigenvectors for \(C\) and \(C^*\) at \(\mu\) and
\(\overline\mu\), for every \(\mu\) with \(\varrho<\abs\mu<1\). This open
annulus is a dominating set for \(H^\infty(\D)\), that is, the supremum of
the modulus of every function in \(H^\infty(\D)\) on this set is equal to
the norm of the function. For general \(\Sigma\) the points of
\(\sigma(C)\) in \(\D\) need not form a dominating set. The additional
targets in~\eqref{targets} allow us to use the same idea in the general
case.

\begin{prop}\label{inverseH}
For the operator \(A\) constructed in the proof of Theorem~\ref{mF}, the
map \(h\mapsto h(C)\) is a completely isometric isomorphism of
\(H^\infty(\D)\) onto \(\mathcal W(A^{-1})\). It carries the weak-star
topology onto the weak operator topology. If \(\Gamma\) is an additive
submonoid of \(\N_0\), then the closed linear span of the operators
\(A^{-n}\), \(n\in\Gamma\), in the weak operator topology is the set of
the operators \(h(C)\), where \(h\in H^\infty(\D)\) and the Taylor
coefficients of \(h\) of all orders \(n\notin\Gamma\) vanish.
\end{prop}

\begin{proof}
We adapt the factorisation argument of~\cite[Proposition~6.1]{BO3}. Write
\(H^\infty=H^\infty(\D)\), and let \(H=\ell^2(\N_0)\).

\smallskip\noindent\emph{Step 1. The functional calculus.} Let
\(H^2(\D;H)\) be the Hilbert space of the power series
\(\sum_{n\ge0}z^nx_n\) with coefficients \(x_n\in H\) and
\(\sum_n\nn{x_n}^2<\infty\). Let \(M_z\) be the multiplication by \(z\) on
this space. Its adjoint deletes the coefficient \(x_0\) and moves the
other coefficients one place to the left. Let \(K_C=(I-CC^*)^{1/2}\), and
for \(x\in H\) let
\[
 Vx=\sum_{n\ge0}z^n\,K_C(C^*)^nx .
\]
Since \(\nn{K_Cy}^2=\nn y^2-\nn{C^*y}^2\) for \(y\in H\), we have
\(\sum_{n<N}\nn{K_C(C^*)^nx}^2=\nn x^2-\nn{(C^*)^Nx}^2\) for all \(N\).
Now \((C^*)^n\to0\) strongly. So \(V\) is an isometry of \(H\) into
\(H^2(\D;H)\), and \(M_z^*V=VC^*\). Thus \(C^*\) is unitarily equivalent
to the restriction of \(M_z^*\) to the closed invariant subspace
\(\mathcal K=VH\). Hence \(C\) is unitarily equivalent to the compression
of \(M_z\) to \(\mathcal K\), and the orthogonal complement of
\(\mathcal K\) is invariant under \(M_z\). For \(h\in H^\infty\) let
\(M_h\) be the multiplication by \(h(z)\) on \(H^2(\D;H)\). The operators
\(M_{h_r}\), where \(h_r(z)=h(rz)\), are norm
limits of polynomials in \(M_z\), and they converge strongly to \(M_h\) as
\(r\uparrow1\). Indeed, they converge on the polynomials, and they are
uniformly bounded. Hence \(\mathcal K^\perp\) is invariant under every
\(M_h\). It follows that the compression of \(M_h\) to \(\mathcal K\)
defines a unital homomorphism \(h\mapsto h(C)\) of \(H^\infty\) into the
bounded operators on \(H\), which extends the polynomial calculus. It is
contractive at every matrix level, since the multiplication by a matrix
of functions in \(H^\infty\) has norm at most the supremum of the norms of
the matrices on the disc.

Let \(\mathcal P\) be the usual predual of \(H^\infty\), that is, the
space of the weak-star continuous linear functionals. It is the
norm-closed linear span of the evaluations \(\delta_\mu\), \(\mu\in\D\).
Indeed, these belong to the predual \(L^1(\mathbb T)/H^1_0\) by the Cauchy
formula, and their span is dense by the Hahn--Banach theorem, since only
the zero function vanishes on all of \(\D\). For \(x,y\in H\) the
functional
\[
 F_{x,y}(h)=\ip{h(C)x}{y}
\]
belongs to \(\mathcal P\), and \(\nn{F_{x,y}}\le\nn x\nn y\). To see this,
approximate the images of \(x\) and \(y\) in \(\mathcal K\) by polynomials
in \(z\) with coefficients in \(H\). The matrix coefficients of \(M_h\) between polynomials
are finite linear combinations of Taylor coefficients of \(h\), and the
approximation is uniform on the unit ball of \(H^\infty\).

\smallskip\noindent\emph{Step 2. Approximate evaluations.} For \(j\ge1\)
let \(v_{j,k}\), \(0\le k<j^2\), be the vectors \(v_n\)
of~\eqref{approxeig} which correspond to the last \(j^2\) targets
in~\eqref{targets}. They are orthonormal. Put
\[
 r_j=\frac{\varrho}{\varrho+t_j},\qquad
 \mu_{j,k}=\overline\alpha\,r_j\exp(-2\pi\ii k/j^2)
 \qquad(0\le k<j^2).
\]
In the notation of Section~\ref{ss:proofF} we have \(A=\alpha A'\), where
\(A'\) is the limit operator of the construction, and the vector
\(v_{j,k}\) is an approximate eigenvector of \(A'\) and of its adjoint for
the target \((\varrho+t_j)\exp(2\pi\ii k/j^2)\). Since
\(A^{-1}-\lambda^{-1}I=-\lambda^{-1}A^{-1}(A-\lambda I)\) for
\(\lambda\ne0\), it follows from~\eqref{approxeig} that
\[
 \nn{(C-\mu_{j,k}I)v_{j,k}}+\nn{(C-\mu_{j,k}I)^*v_{j,k}}=O(2^{-n_j}),
\]
uniformly in \(k\). Let \(h\in H^\infty\) with \(\nn h_\infty\le1\), and
let \(\mu\in\D\). The function \(g(z)=(h(z)-h(\mu))/(z-\mu)\) belongs to
\(H^\infty\), and its norm is at most \(2/(1-\abs\mu)\) by the maximum
principle. Since \(h(C)-h(\mu)I=g(C)(C-\mu I)=(C-\mu I)g(C)\) and
\(1/(1-r_j)=O(j)\), we obtain
\begin{equation}\label{gridF}
 \begin{aligned}
 \nn{(h(C)-h(\mu_{j,k})I)v_{j,k}}&\le b_j,\\
 \nn{(h(C)^*-\overline{h(\mu_{j,k})}I)v_{j,k}}&\le b_j,
 \end{aligned}
 \qquad\text{where}\quad b_j=O(j2^{-n_j}).
\end{equation}
For the second estimate we take the adjoint of the factorisation in which
\(g(C)\) stands on the right. On the circle \(\abs z=r_j\) the Cauchy
estimate gives \(\abs{h'(z)}\le1/(1-r_j)=O(j)\). The distance between
neighbouring points \(\mu_{j,k}\) is less than \(2\pi/j^2\). Thus
\begin{equation}\label{gridapprox}
 \min_k\abs{h(z)-h(\mu_{j,k})}=O(1/j)\qquad(\abs z=r_j),
\end{equation}
uniformly on the unit ball of \(H^\infty\).

\smallskip\noindent\emph{Step 3. The map is completely isometric.} Let
\((h_{il})\) be a finite matrix of functions in \(H^\infty\). We
apply~\eqref{gridF} to the vectors \((\xi_lv_{j,k})_l\), where
\(\sum_l\abs{\xi_l}^2=1\). By~\eqref{gridapprox} and the maximum principle
we get
\[
 \nn{(h_{il}(C))}\ge\limsup_{j\to\infty}\max_k\nn{(h_{il}(\mu_{j,k}))}
 =\sup_{\abs z<1}\nn{(h_{il}(z))}.
\]
Together with Step~1 this shows that the map is completely isometric.

\smallskip\noindent\emph{Step 4. Factorisation of functionals.} Fix
\(\Delta\in\mathcal P\). We claim that there are numbers \(a_{j,k}\) with
\begin{equation}\label{quadrature}
 \Bigl\|\Delta-\sum_{k<j^2}a_{j,k}\delta_{\mu_{j,k}}\Bigr\|
 \longrightarrow0\quad(j\to\infty),
 \qquad \sum_{k<j^2}\abs{a_{j,k}}\le\nn\Delta .
\end{equation}
To see this, note first that the functionals
\(h\mapsto\Delta(h(r_j\,\cdot))\) converge to \(\Delta\) in norm. This
holds for the evaluations \(\delta_\mu\) by the Cauchy estimate, and hence
for all elements of \(\mathcal P\), because the dilations are contractions
and the evaluations span a dense subspace. By the Hahn--Banach theorem and
the Riesz representation theorem, the restriction of \(\Delta\) to the disc
algebra is given by a measure on \(\mathbb T\) of total variation at most
\(\nn\Delta\). In the integral of \(h(r_j\,\cdot)\) with respect to this
measure we replace every point of \(r_j\mathbb T\) by a nearest point
\(\mu_{j,k}\). By~\eqref{gridapprox} the error is \(O(\nn\Delta/j)\) on the
unit ball of \(H^\infty\). This proves the claim.

Choose numbers \(a'_k,a''_k\) with
\(a'_k\overline{a''_k}=a_{j,k}\) and
\(\abs{a'_k}=\abs{a''_k}=\abs{a_{j,k}}^{1/2}\), and put
\[
 u_j=\sum_{k<j^2}a'_kv_{j,k},\qquad
 w_j=\sum_{k<j^2}a''_kv_{j,k}.
\]
The norms of \(u_j\) and \(w_j\) are at most \(\nn\Delta^{1/2}\).
By~\eqref{gridF} and the Cauchy--Schwarz inequality, for
\(\nn h_\infty\le1\) the vector \(h(C)u_j\) differs from
\(\sum_ka'_kh(\mu_{j,k})v_{j,k}\) by at most
\(jb_j\nn\Delta^{1/2}\), and \(jb_j=O(j^22^{-n_j})\to0\). The analogous
estimate holds for \(h(C)^*w_j\). Consequently, for fixed \(x,y\in H\),
\begin{equation}\label{factorstep}
 \nn{F_{u_j,w_j}-\Delta}\longrightarrow0,\qquad
 \nn{F_{u_j,y}}+\nn{F_{x,w_j}}\longrightarrow0 .
\end{equation}
For the last two terms we use that the vectors \(u_j\) and \(w_j\) belong
to the span of the vectors \(v_{j,k}\), \(0\le k<j^2\). These spans are
mutually orthogonal for different \(j\), and so the orthogonal projections
of \(x\) and \(y\) onto them tend to zero.

Now let \(\Phi\in\mathcal P\). We start with \(x=y=0\). At each step we
apply~\eqref{factorstep} to \(\Delta=\Phi-F_{x,y}\), and we choose \(j\) so
large that the replacement of \((x,y)\) by \((x+u_j,y+w_j)\) reduces the
norm of \(\Phi-F_{x,y}\) to at most \(\nn\Delta/4\). The norms of the
increments are at most \(2^{-m}\nn\Phi^{1/2}\) at the step \(m\ge0\). In
the limit we obtain
\begin{equation}\label{factor}
 \Phi=F_{x,y},\qquad\nn x\le2\nn\Phi^{1/2},\quad\nn y\le2\nn\Phi^{1/2}.
\end{equation}

\smallskip\noindent\emph{Step 5. The range and the topologies.} Let
\(S\in\mathcal W(C)\). The rule \(F_{x,y}\mapsto\ip{Sx}{y}\) defines a
linear functional on \(\mathcal P\). Indeed, by~\eqref{factor} every
element of \(\mathcal P\) is of the form \(F_{x,y}\), and every finite
linear relation between the functionals \(F_{x,y}\) holds for the
polynomials in \(C\), and hence for \(S\). By~\eqref{factor} this
functional has norm at most \(4\nn S\). So it is given by a function
\(h\in H^\infty\), and \(S=h(C)\). Conversely
\(h(C)\in\mathcal W(C)\) for every \(h\in H^\infty\), because the
operators \(h_r(C)\) are norm limits of polynomials in \(C\) and converge
to \(h(C)\) in the weak operator topology. Clearly
\(\mathcal W(C)=\mathcal W(A^{-1})\). Since the functionals \(F_{x,y}\)
are exactly the elements of \(\mathcal P\), the map \(h\mapsto h(C)\) is a
homeomorphism for the weak-star topology of \(H^\infty\) and the weak
operator topology. Finally, the weak-star closed linear span of the
monomials \(z^n\), \(n\in\Gamma\), consists exactly of the functions whose
Taylor coefficients vanish outside \(\Gamma\). This follows from the
weak-star continuity of the Taylor coefficients and from the weak-star
convergence of the Fej\'er means.
\end{proof}

The factorisation~\eqref{factor} gives a direct proof of the
intransitivity in Theorem~\ref{mF}(iii). Take \(x\) and \(y\) with
\(F_{x,y}=\delta_0\). Then \(\ip xy=1\) and \(\ip{C^nx}{y}=0\) for
\(n\ge1\). The closed linear span of the vectors \(C^nx\), \(n\ge1\), is
invariant under \(A^{-1}\). It is not \(\{0\}\), since \(C\) is injective,
and it is contained in the orthogonal complement of \(y\).

\section*{AI disclosure}
The author used several large language models to study the coupled-block construction, explore its modifications, develop the examples presented here, and assist in preparing the manuscript. The author take full responsibility for all arguments, statements, and conclusions in the paper.

\section*{Acknowledgements}
The author acknowledge the support of
CDP C2EMPI and institutional partners for the R-CDP-24-004-C2EMPI
project, the EU-COST actions.

\end{document}